\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Simultaneous uniformization and rigidity of CAT(0) Cauchy surfaces in flat (2+1)-spacetimes},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{theoremone}{Theorem 1}
\newtheorem*{theoremtwo}{Theorem 2}
\makeatletter
\newcommand{\headlabel}[2]{\phantomsection\def\@currentlabel{#1}\label{#2}}
\makeatother
\theoremstyle{definition}

\newtheorem*{remark*}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dS}{\mathrm{dS}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\OO}{\mathrm{O}}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\Isom}{\mathrm{Isom}}
\newcommand{\Mod}{\mathrm{Mod}}
\newcommand{\Teich}{\mathcal{T}}
\newcommand{\ML}{\mathcal{ML}}
\newcommand{\Haus}{\mathcal{H}}
\newcommand{\Leb}{\mathcal{L}}
\newcommand{\BV}{\mathrm{BV}}
\newcommand{\Lip}{\mathrm{Lip}}
\newcommand{\WP}{\mathrm{WP}}
\newcommand{\Euc}{\mathrm{Euc}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ct}{\mathrm{ct}}
\newcommand{\sys}{\mathrm{sys}}
\newcommand{\len}{\mathrm{len}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\bad}{\mathrm{bad}}
\newcommand{\axis}{\mathrm{axis}}
\newcommand{\diff}{\mathrm{diff}}
\newcommand{\exc}{\mathrm{exc}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Fuch}{\mathrm{Fuch}}
\newcommand{\symp}{\mathrm{symp}}
\newcommand{\ac}{\mathrm{ac}}
\newcommand{\jump}{\mathrm{jump}}
\newcommand{\Cantor}{\mathrm{Cantor}}

\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\ext}{ext}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\cof}{cof}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\graph}{graph}
\DeclareMathOperator{\mesh}{mesh}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\arcsinh}{arcsinh}

\title[CAT(0) Cauchy surfaces in flat (2+1)-spacetimes]{Simultaneous uniformization and rigidity of $\CAT(0)$ Cauchy surfaces in flat $(2+1)$-spacetimes}
\author{Tejasvi Singh Tomar}
\date{}
\subjclass[2020]{Primary 53C50, 53C45; Secondary 30F60, 52A55, 52B10, 26B30}
\keywords{flat globally hyperbolic spacetimes, Minkowski space, Cauchy surfaces, CAT(0) metrics, simultaneous uniformization, Weil--Petersson convexity, functions of bounded variation}

\numberwithin{equation}{section}
\begin{document}

\begin{abstract}
Let $S_g$ be a closed oriented surface of genus $g\ge 2$. We prove realization and global rigidity for arbitrary $\CAT(0)$ length metrics on $S_g$ as future-convex spacelike Cauchy surfaces in maximal flat globally hyperbolic spatially compact $(2+1)$-spacetimes, extending the polyhedral theorems of Fillastre and Prosanov and the smooth negatively curved theorems of Trapani--Valli and Smith. For any fixed linear holonomy in $\SO_0(2,1)$, every $\CAT(0)$ metric on $S_g$ is realized in a unique future-complete flat spacetime by a unique convex Cauchy surface up to marked ambient isometry. For any pair of $\CAT(0)$ metrics on $S_g$, there is a unique holonomy whose paired future- and past-complete flat spacetimes contain unique convex Cauchy surfaces realizing the pair. Uniqueness follows from a divergence identity in Minkowski space for $1$-forms of bounded variation, with flat faces treated by slicing along hyperbolic geodesics. For paired uniformization, existence follows from a compactness argument based on the cosmological time, and we show that the total mean curvature is proper, using a lower bound on hyperbolic collars, and strictly convex along Weil--Petersson geodesics.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Main results}\label{sec:intro-main}
Let $S_g$ be a closed oriented surface of genus $g\ge 2$, let $\Gamma:=\pi_1(S_g)$, and let $\Teich(S_g)$ denote the Teichm\"uller space of marked hyperbolic metrics on $S_g$. Identify Minkowski $3$-space $\R^{2,1}$ with $\R^3$ carrying the inner product $\langle x,y\rangle=\langle x,y\rangle_{2,1}:=-x_0y_0+x_1y_1+x_2y_2$, future unit hyperboloid $\Hy^2:=\{x\in\R^{2,1}:\langle x,x\rangle=-1,\ x_0>0\}$, and unit de Sitter sphere $\dS^2:=\{x\in\R^{2,1}:\langle x,x\rangle=1\}$. Each point $h\in\Teich(S_g)$ corresponds to a conjugacy class of discrete faithful orientation-preserving Fuchsian representations $\rho_h\colon\Gamma\to\SO_0(2,1)$. An affine deformation $(\rho_h,\tau)$ with translation cocycle $\tau\in Z^1(\rho_h)$, satisfying $\tau(\gamma\mu)=\rho_h(\gamma)\tau(\mu)+\tau(\gamma)$, determines a unique maximal future-complete flat globally hyperbolic spatially compact (GHMC) $(2+1)$-spacetime $\Omega^+(\rho_h,\tau)=\widetilde\Omega^+(\rho_h,\tau)/\rho_{h,\tau}(\Gamma)$ together with its paired maximal past-complete flat GHMC spacetime $\Omega^-(\rho_h,\tau)=\widetilde\Omega^-(\rho_h,\tau)/\rho_{h,\tau}(\Gamma)$~\cite{Mes07,Bon05b,ABB07,BF20}. Up to marked ambient isometry preserving orientation and time orientation, this pair depends only on the cohomology class $[\tau]\in H^1(\rho_h)=Z^1(\rho_h)/B^1(\rho_h)\cong T_h\Teich(S_g)$, where $B^1(\rho_h)$ consists of the coboundaries $\tau_v(\gamma):=\rho_h(\gamma)v-v$ ($v\in\R^{2,1}$), and Mess's homeomorphism identifies $T\Teich(S_g)$ with $\Teich(S_g)\times\ML(S_g)$ by sending $(h,[\tau])$ to $(h,\lambda(\rho_h,\tau))$, where $\lambda(\rho_h,\tau)$ is the measured geodesic lamination of the initial singularity.

By a \emph{$\CAT(0)$ metric} $d$ on $S_g$ we mean an intrinsic length metric of non-positive curvature in the sense of Alexandrov; no regularity is assumed; its lift $\tilde d$ to the simply connected cover $\widetilde S$ is globally $\CAT(0)$. Every Cauchy surface $S\subset\Omega^\pm(\rho_h,\tau)$ inherits a marking homotopy equivalence $S_g\to S$ from the holonomy identification $\pi_1(\Omega^\pm(\rho_h,\tau))\cong\Gamma$, and is oriented by its future-directed timelike normal. We say that $S$ is \emph{marked isometric} to $(S_g,d)$ if there is an isometry $(S_g,d)\to(S,d_S)$ in this isotopy class; such an isometry preserves orientation. A \emph{marked ambient isometry} between realizations in $\Omega^\pm(\rho_h,\tau_1)$ and $\Omega^\pm(\rho_h,\tau_2)$ means an element of $\SO_0(2,1)\ltimes\R^{2,1}$ intertwining $\rho_{h,\tau_1}$ and $\rho_{h,\tau_2}$ and carrying one Cauchy surface onto the other in the marking isotopy class.

Prescribing intrinsic metrics on convex spacelike Cauchy surfaces in $\Omega^\pm(\rho,\tau)$ is the flat Lorentzian counterpart of Weyl's isometric embedding problem and Bers's simultaneous uniformization theorem. Previous results address the Fuchsian case, the smooth non-Fuchsian case, and the polyhedral non-Fuchsian case. In Fuchsian spacetimes $I^+(0)/\rho_h$ ($\tau=0$), Labourie and Schlenker~\cite{LS00} treated smooth metrics of negative curvature ($K<0$), Fillastre~\cite{Fil11} treated polyhedral $\CAT(0)$ metrics (flat metrics with cone angles exceeding $2\pi$), Fillastre and Slutskiy~\cite[Theorem~1.3]{FS19} proved existence for all $\CAT(0)$ metrics by polyhedral approximation, and uniqueness for these metrics was proved in~\cite{Tom26}. For non-Fuchsian smooth ($C^\infty$, $K<0$) realizations, existence and uniqueness for fixed linear holonomy correspond to the one-harmonic map theorem of Trapani and Valli~\cite{TV95} (reinterpreted in flat Lorentzian geometry by Bonsante--Seppi~\cite{BS16} and Smith~\cite{Smi22}), and paired simultaneous uniformization for smooth metrics of negative curvature was proved by Smith~\cite[Theorems~1.1.1 and~1.2.1]{Smi22}; smooth metrics with degenerate curvature $K\le 0$ lie outside the scope of~\cite{TV95,Smi22}. For non-Fuchsian polyhedral metrics, Fillastre and Prosanov~\cite[Theorems~$\mathrm{I}$, $\mathrm{I}'$, $\mathrm{II}$, and~$\mathrm{II}'$]{FP25} proved both fixed-holonomy realization and rigidity and paired simultaneous uniformization using balanced geodesic cellulations on $(S_g,h)$ and Weil--Petersson convexity of total mean curvature (building on Lorentzian Brunn--Minkowski theory in~\cite{BBZ11,Fil13,FV16,BF17}). In~\cite[\S1]{FP25}, they suggested a common generalization of~\cite{FP25} and~\cite{Smi22} to $\CAT(0)$ metrics as a direction of further research, noting that uniqueness for induced metrics on the boundary of an arbitrary convex set is a hard problem.

We begin with the case of fixed linear holonomy.

\begin{theoremone}\headlabel{1}{thm:main1}
Let $h\in\Teich(S_g)$ ($g\ge 2$) have linear holonomy $\rho_h\colon\Gamma\to\SO_0(2,1)$, and let $d$ be a $\CAT(0)$ metric on $S_g$. Then there exist a unique cohomology class $[\tau]\in H^1(\rho_h)$ and a unique future-convex spacelike Cauchy surface $S\subset\Omega^+(\rho_h,\tau)$ marked isometric to $(S_g,d)$.
\end{theoremone}

For pairs of metrics we obtain simultaneous uniformization.

\begin{theoremtwo}\headlabel{2}{thm:main2}
Let $d_+$ and $d_-$ be $\CAT(0)$ metrics on $S_g$ ($g\ge 2$). Then there exists a unique pair $(h,[\tau])\in T\Teich(S_g)$ such that $\Omega^+(\rho_h,\tau)$ contains a future-convex spacelike Cauchy surface $S_+$ marked isometric to $(S_g,d_+)$ and $\Omega^-(\rho_h,\tau)$ contains a past-convex spacelike Cauchy surface $S_-$ marked isometric to $(S_g,d_-)$. Both surfaces are unique.
\end{theoremtwo}

In both theorems, uniqueness of the holonomy data, $[\tau]$ and $(h,[\tau])$ respectively, amounts to uniqueness of the corresponding future-complete spacetime, respectively pair of future- and past-complete spacetimes, up to marked ambient isometry.

Theorems~\ref{thm:main1} and~\ref{thm:main2} and their proofs have the following consequences.

\begin{corollary}\label{cor:unmarked}
Let $g\ge 2$. Given unmarked metrics $(h,d)$ (respectively $(d_+,d_-)$) on $S_g$ together with a fixed homotopy class $[f]$ of orientation-preserving homeomorphism $(S_g,d)\to(S_g,h)$ (respectively $(S_g,d_+)\to(S_g,d_-)$), there exists a unique ambient isometry class in $\SO_0(2,1)\ltimes\R^{2,1}$ of future-complete flat GHMC spacetime $\Omega^+$ (respectively paired spacetimes $\Omega^\pm$) realizing the metric(s) by convex spacelike Cauchy surface(s) in the homotopy class $[f]$.

Without fixing $[f]$, oriented unmarked realizations (using orientation-preserving isometries) up to ambient isometry in $\SO_0(2,1)\ltimes\R^{2,1}$ preserving orientation and time orientation correspond bijectively to the double-coset space
\begin{align*}
&\Isom^+(S_g,h)\backslash\Mod^+(S_g)/\Isom^+(S_g,d) \\
&\qquad\bigl(\text{respectively }\Isom^+(S_g,d_-)\backslash\Mod^+(S_g)/\Isom^+(S_g,d_+)\bigr).
\end{align*}
Without orientation restrictions on the metric identifications (allowing arbitrary, possibly orientation-reversing, isometries), unmarked realizations up to time-orientation-preserving ambient isometry in $\OO^+(2,1)\ltimes\R^{2,1}$ correspond bijectively to the double-coset space
\begin{align*}
&\Isom^\pm(S_g,h)\backslash\Mod^\pm(S_g)/\Isom^\pm(S_g,d) \\
&\qquad\bigl(\text{respectively }\Isom^\pm(S_g,d_-)\backslash\Mod^\pm(S_g)/\Isom^\pm(S_g,d_+)\bigr).
\end{align*}
\end{corollary}

\begin{corollary}\label{cor:polyhedral}
For any polyhedral $\CAT(0)$ metric $d$ on $S_g$ ($g\ge 2$) and any $h\in\Teich(S_g)$, the polyhedral realization $P\subset\Omega^+(\rho_h,\tau)$ of~\cite[Theorem~$\mathrm{I}'$]{FP25} is the unique future-convex spacelike Cauchy surface marked isometric to $(S_g,d)$ with linear holonomy $\rho_h$ up to marked ambient isometry; in particular, $(S_g,d)$ admits no distinct non-polyhedral future-convex spacelike Cauchy realization with linear holonomy $\rho_h$.
\end{corollary}

\begin{remark*}
When both surfaces are polyhedral, the proof of Theorem~\ref{thm:main1} reduces to an edge-flux identity on their common polygonal refinement (Section~\ref{sec:corollaries}), which gives a direct proof of polyhedral uniqueness.
\end{remark*}

\begin{corollary}\label{cor:fuchsian}
For every $\CAT(0)$ metric $d$ on $S_g$ ($g\ge 2$) there is a unique $h\in\Teich(S_g)$ such that the Fuchsian spacetime $I^+(0)/\rho_h$ ($\tau=0$) contains a future-convex spacelike Cauchy surface marked isometric to $(S_g,d)$, and this surface is unique.
\end{corollary}

\subsection{Overview of the proof}\label{sec:intro-overview}
Passing from smooth negatively curved or polyhedral metrics to arbitrary $\CAT(0)$ metrics in non-Fuchsian spacetimes ($\tau\neq 0$) raises three difficulties. Rigidity must be proved for non-smooth surfaces without polyhedral strata; properness and Weil--Petersson convexity of the total mean curvature $L_d$ must hold independently of the number of vertices; and compactness must be proved simultaneously although no fixed origin exists in $\R^{2,1}$. The logical order differs slightly from the order of the sections: the properness estimate of Section~\ref{sec:wp-collar} is used in Section~\ref{sec:compact}, the uniqueness proof in Sections~\ref{sec:bv} and~\ref{sec:uniqueness} uses neither compactness nor Section~\ref{sec:wp}, and Section~\ref{sec:wp-reduction} deduces Theorem~\ref{thm:main2} from Theorem~\ref{thm:main1}.

In Section~\ref{sec:compact} we collect the background on flat GHMC spacetimes, multi-valued Gauss maps, support functions, and total mean curvature $M(S)$. We prove a reversed Alexandrov--Fenchel inequality in $\R^{2,1}$: an upper bound for $M(S)^2$ containing the Weil--Petersson norm $\|[\tau]\|_{\mathrm{WP}}^2$ of the translation class, which vanishes in the Fuchsian case (Proposition~\ref{prop:af-bound}). We also show that $(s_\tau,M(S))$ varies continuously under simultaneous convergence. For simultaneous compactness of polyhedral realizations $P_m$ as $(h_m,d_m)\to(h_*,d)$ (Proposition~\ref{prop:compact}), we first trap the surfaces between uniform level sets $L_\alpha\le P_m\le L_\beta$ of the cosmological time and represent their lifts locally as convex graphs over compact balls in $\R^2$. To pass intrinsic distances to the limit, we show that Minkowski spacelike length is lower semicontinuous under graph convergence by boosting locally to a supporting normal and estimating the arc-length Radon measures. Projecting along the cosmological time, which is $C^{1,1}$, gives equivariant maps from the limit surface to the surfaces $P_m$, and Banach's Lipschitz inverse function theorem shows that they are homeomorphisms. We then transfer the convergence to the marked quotient distances by subdividing geodesics into finitely many short pieces, as in the \v{S}varc--Milnor lemma. This proves the existence parts of Theorems~\ref{thm:main1} and~\ref{thm:main2} (Corollary~\ref{cor:existence}).

In Section~\ref{sec:wp} we study the total mean curvature functional $L_d$ on $\Teich(S_g)$ for polyhedral metrics $d$. Using the coarea formula on the hyperbolic collar of a homotopically nontrivial simple closed curve $\gamma$, we establish the lower bound $L_d(h)\ge 2\arcsinh(1/\sinh(\ell_h(\gamma)/2))\,\ell_d(\gamma)$ and properness on $\Teich(S_g)$ (Theorem~\ref{thm:collar}). Combining the Bochner identity $(\Delta_h+4)\|b\|^2=4|\nabla_h\|b\||^2\ge 0$ with the Green's kernel of $-\Delta_h+2$ adds a positive surplus term to Wolf's pointwise bound, and it follows that $L_d$ is strictly convex along Weil--Petersson geodesics, with an explicit lower bound on the second derivative (Theorem~\ref{thm:wp-convex}). This reduces Theorem~\ref{thm:main2} to Theorem~\ref{thm:main1}.

Sections~\ref{sec:bv} and~\ref{sec:uniqueness} prove the uniqueness half of Theorem~\ref{thm:main1}. Given two convex Cauchy surfaces $S_1\subset\Omega^+(\rho,\tau_1)$ and $S_2\subset\Omega^+(\rho,\tau_2)$ with the same linear holonomy $\rho$ and marked metric $d$, we form the $L^\infty$ $1$-forms $\omega_{12}(v)=-\langle d\varphi_1(v),G_2\rangle_{2,1}$ and $\omega_{21}(v)=-\langle d\varphi_2(v),G_1\rangle_{2,1}$. Because each translation $\tau_i(\gamma)$ is constant on $\widetilde S$, differentiation cancels the translation cocycles, so $d\varphi_1,d\varphi_2,G_1,G_2$ all transform by the common linear holonomy $\rho$; since $\rho$ preserves the Minkowski inner product, both $1$-forms are $\Gamma$-invariant and descend to $S_g$. In Section~\ref{sec:bv} we show that their co-differential defines a finite Radon measure $\mu=\mu^\ac+\mu^\jump+\mu^\Cantor$ that does not depend on the chart and satisfies $\mu(S_g)=0$. All three mutually singular parts are non-negative, and we characterize the case of equality (Lemma~\ref{lem:mu-parts}). For the Cantor part we blow the transition map up to a linear isometry and control the error by a BV mollification estimate.

In Section~\ref{sec:uniqueness}, vanishing of $\mu$ implies that the boost axis $e_\axis$ has zero distributional derivative on the open set $\Omega_\bad=\{G_1\cap G_2=\emptyset\}$, so both surfaces are ruled cylinders there. In fact $\Omega_\bad=\emptyset$ (Lemma~\ref{lem:omega-bad}), since every ruling leaves $\Omega_\bad$ after a finite distance and Federer's area formula on the exit set gives a contradiction. From this we deduce $G_1=G_2$ (Lemma~\ref{lem:gauss-eq}), recovering subdifferentials from limits of gradients. Extending~\cite[Lemma~3.17]{FP25} to non-smooth surfaces, we also derive a two-sided comparison between intrinsic distance and Minkowski chord length, valid for all pairs of points. Finally, Lemma~\ref{lem:slicing} shows that $\varphi_1=\varphi_2+v_0$ on $\widetilde S$. Its proof slices along hyperbolic geodesics in $\Hy^2$ and uses elliptic regularity; compact flat faces are handled separately, with Straszewicz's theorem. This completes the proof of Theorem~\ref{thm:main1}. Section~\ref{sec:corollaries} proves Theorem~\ref{thm:main2} and Corollaries~\ref{cor:unmarked}--\ref{cor:fuchsian}.

\section{Flat spacetimes and compactness}\label{sec:compact}

\subsection{Convex Cauchy surfaces and multi-valued Gauss maps}\label{sec:compact-setup}
Throughout the paper, $\|v\|:=\sqrt{v_1^2+v_2^2}$ denotes the Euclidean norm on $\R^2$, and $\|v\|_{2,1}:=\sqrt{\langle v,v\rangle_{2,1}}$ denotes the Minkowski norm of a spacelike vector $v\in\R^{2,1}$. For a Fuchsian representation $\rho\colon\Gamma\to\SO_0(2,1)$ and a translation cocycle $\tau\in Z^1(\rho)$, the affine action $\rho_\tau(\gamma)(x):=\rho(\gamma)x+\tau(\gamma)$ acts freely and properly discontinuously on the maximal open future-convex domain $\widetilde\Omega^+(\rho,\tau)\subset\R^{2,1}$~\cite{Bon05b,ABB07}. Let $\ct=\ct_{\rho,\tau}\colon\Omega^+(\rho,\tau)\to(0,\infty)$ be the $C^{1,1}$ cosmological time function~\cite{Bon05b}, whose level sets $L_a=L_a(\rho,\tau):=\ct^{-1}(a)$ for $a>0$ are $C^{1,1}$ convex spacelike Cauchy surfaces.

A \emph{future-convex spacelike Cauchy surface} $S\subset\Omega^+(\rho,\tau)$ is the boundary $S=\partial C$ of a closed future totally convex subset $C\subset\Omega^+(\rho,\tau)$ with $\inf_C\ct>0$~\cite[Lemma~2.3]{FP25}. Its lift $\widetilde S=\partial\widetilde C\subset\widetilde\Omega^+(\rho,\tau)$ has only spacelike supporting planes and is the graph $x_0=f(x_1,x_2)$ of a convex $1$-Lipschitz function $f\colon\R^2\to\R$~\cite[Lemma~3.11]{Bon05b}, whose subdifferential $\partial f(x)$ lies in the open Euclidean unit disk $B^2:=\{p\in\R^2:\|p\|<1\}$ at every $x\in\R^2$.

Using the Klein-disk map $p\in B^2\mapsto n(p):=(1,p_1,p_2)/\sqrt{1-\|p\|^2}\in\Hy^2$, the \emph{multi-valued future unit timelike Gauss map} $G_S\colon\widetilde S\rightrightarrows\Hy^2$ is defined by
\[
G_S(x):=\{n\in\Hy^2:\langle q-\varphi(x),n\rangle\le 0\text{ for all }q\in\widetilde C\},
\]
where $\varphi\colon(\widetilde S,\tilde d)\to\widetilde S\subset\widetilde\Omega^+(\rho,\tau)$ is the marked $\rho_\tau$-equivariant intrinsic isometry. For every $x\in\widetilde S$, the set $G_S(x)$ is a non-empty compact geodesically convex subset of $\Hy^2$. The map $G_S$ is upper semicontinuous~\cite[Theorem~24.5]{Roc70}, $\rho$-equivariant ($G_S(\gamma x)=\rho(\gamma)G_S(x)$), and surjective onto $\Hy^2$, since $\widetilde S$ lies between $\widetilde L_\alpha$ and $\widetilde L_\beta$ for some $0<\alpha\le\beta<\infty$ and hence every spacelike plane direction supports $\widetilde C$ at a compact face.

\subsection{Total mean curvature and Alexandrov--Fenchel bounds}\label{sec:compact-af}
Following~\cite{FV16,BF17} and~\cite[\S4.3.2]{FP25}, the \emph{support function} $s_S\colon\Hy^2\to\R$ of $\widetilde S=\partial\widetilde C$ is
\begin{equation}\label{eq:support-def}
s_S(y):=\sup\{\langle p,y\rangle:p\in\widetilde C\} \qquad (y\in\Hy^2).
\end{equation}
For the hyperboloid $\widetilde S=r\Hy^2$ ($r>0$), we have $\langle rx,y\rangle=-r\cosh d_{\Hy^2}(x,y)\le -r$, so $s_{r\Hy^2}\equiv -r<0$. If $\widetilde C_1\subset\widetilde C_2$, then $s_{S_1}\le s_{S_2}$. By $\rho_\tau$-invariance of $\widetilde C$, the support function satisfies the equivariance relation~\cite[eq.~(21)]{FP25}
\begin{equation}\label{eq:support-equiv}
s_S(\rho(\gamma)y)=s_S(y)+\langle\rho(\gamma)^{-1}\tau(\gamma),y\rangle \qquad (\gamma\in\Gamma,\ y\in\Hy^2).
\end{equation}
Its $1$-homogeneous extension $F_S(\lambda y):=\lambda s_S(y)$ to the open future cone $I^+(0)$ is convex, so its distributional Hessian restricted to $\Hy^2$, written $A_S:=\nabla^2 s_S-s_S h$, is a $\rho$-invariant symmetric positive-semidefinite $(0,2)$-tensor-valued Radon measure on $(S_g,h)$~\cite[eq.~(23)]{FP25}, and $(\Delta_h-2)s_S=\tr_h(A_S)$ is a non-negative $\rho$-invariant Radon measure on $(S_g,h)$.

By~\cite[Proposition~4.13]{FP25} (see also~\cite{FV16,BS16,BF17}), there is a unique smooth function $s_\tau\colon\Hy^2\to\R$ satisfying~\eqref{eq:support-equiv} whose Codazzi tensor $b_\tau:=\nabla^2 s_\tau-s_\tau h$ is traceless, i.e.\ $(\Delta_h-2)s_\tau=0$. Then $s_S-s_\tau$ is $\rho$-invariant and descends to a continuous function on $S_g$. Pairing $(\Delta_h-2)(s_S-s_\tau)$ with the constant function $1$ on $(S_g,h)$ defines the \emph{total mean curvature}
\begin{equation}\label{eq:M-def}
M(S):=\int_{S_g}(\Delta_h-2)s_S=\int_{S_g}(\Delta_h-2)(s_S-s_\tau)=-2\int_{S_g}(s_S-s_\tau)\,dA_h>0.
\end{equation}
For a polyhedral surface $P=P(h,d)$ with balanced geodesic cellulation $(G,w)$~\cite[eq.~(26)]{FP25}, across each edge $e$ of $G$ with outward normal $N^+$ of the adjacent face $O^+$ we have $\nabla s_P^+-\nabla s_P^-=-w_e N^+$. Green's identity gives $(\Delta_h-2)s_P=\sum_{e\in E(G)} w_e\,\Haus^1_h\llcorner e$, so
\begin{equation}\label{eq:M-poly}
M(P)=\sum_{e\in E(G)} w_e\ell_h(e)=L_d(h).
\end{equation}
Similarly, for the initial singularity $\partial\widetilde\Omega^+(\rho,\tau)$ with support function $s_0$, the measure $(\Delta_h-2)s_0$ equals the transverse measure $\mu_{\lambda(\rho,\tau)}$ of Mess's measured geodesic lamination $\lambda(\rho,\tau)\in\ML(S_g)$~\cite{Bon05b,BF17}, whose total mass is $\ell_h(\lambda(\rho,\tau))$. The inclusion $\widetilde C_S\subset\widetilde\Omega^+(\rho,\tau)$ implies $s_S\le s_0$ on $\Hy^2$; subtracting $s_\tau$ and integrating $-2(s_S-s_\tau)$ yields
\begin{equation}\label{eq:M-lam}
\ell_h(\lambda(\rho,\tau))=-2\int_{S_g}(s_0-s_\tau)\,dA_h\le -2\int_{S_g}(s_S-s_\tau)\,dA_h=M(S).
\end{equation}

\begin{proposition}\label{prop:af-bound}
For every future-convex spacelike Cauchy surface $S\subset\Omega^+(\rho_h,\tau)$ with induced $\CAT(0)$ metric $d$,
\begin{equation}\label{eq:af-nonfuch}
M(S)^2\le 16\pi(g-1)\bigl(\Area(d)+\|[\tau]\|_\WP^2\bigr),
\end{equation}
where $\|[\tau]\|_\WP^2:=\frac{1}{2}\int_{S_g}\|b_\tau\|^2\,dA_h$. In particular, for every Fuchsian ($\tau=0$) convex Cauchy surface $S\subset I^+(0)/\rho_h$ (cf.~\cite[Theorem~5.5]{Fil13}),
\begin{equation}\label{eq:af-fuch}
M(S)\le 4\sqrt{\pi(g-1)\Area(d)},
\end{equation}
with equality if and only if $S$ is a constant-radius hyperboloid $r\Hy^2/\rho_h$.
\end{proposition}

\begin{proof}
By smooth $\rho_\tau$-equivariant approximation of support functions~\cite[Appendix~A]{BF17} and continuity of $M(S)$ and $\Area(S)$ under uniform convergence of support functions~\cite[Lemma~2.12]{BF17}, we first prove~\eqref{eq:af-nonfuch} for smooth strictly convex $S$. Write $s_S=s_\tau-r$, where $r:=-(s_S-s_\tau)\in C^\infty(S_g)$ satisfies $\int_{S_g}r\,dA_h=\frac{1}{2}M(S)$. Then $A_S=b_\tau+A_0$, where $A_0:=-\nabla^2 r+rh$ and $b_\tau$ is symmetric, traceless ($\cof(b_\tau)=-b_\tau$, $\det(b_\tau)=-\frac{1}{2}\|b_\tau\|^2$), and divergence-free~\cite[Lemma~4.11]{FP25}. Expanding $\det(b_\tau+A_0)=\det(b_\tau)+\det(A_0)+\tr_h(A_0\cof(b_\tau))$, we compute the integrated terms:
\begin{enumerate}[label=(\arabic*)]
\item $\int_{S_g}\tr_h(A_0\cof(b_\tau))\,dA_h=\int_{S_g}\tr_h(b_\tau\nabla^2 r)\,dA_h=0$ by~\cite[Lemma~4.12]{FP25}, since $b_\tau$ is traceless and divergence-free on the closed surface $S_g$.
\item Since $K_h=-1$ ($\Ric_h=-h$), we integrate the Bochner identity $2\det(\nabla^2 r)=(\Delta_h r)^2-|\nabla^2 r|^2$ over $S_g$ to find
\[
\int_{S_g}\bigl((\Delta_h r)^2-|\nabla^2 r|^2\bigr)\,dA_h=\int_{S_g}\Ric_h(\nabla r,\nabla r)\,dA_h=-\int_{S_g}|\nabla_h r|^2\,dA_h,
\]
while $-\int_{S_g}r\Delta_h r\,dA_h=\int_{S_g}|\nabla_h r|^2\,dA_h$. Hence
\[
\int_{S_g}\det(A_0)\,dA_h=\int_{S_g}\bigl(\det(\nabla^2 r)-r\Delta_h r+r^2\bigr)\,dA_h=\int_{S_g}\Bigl(r^2+\tfrac{1}{2}|\nabla_h r|^2\Bigr)\,dA_h.
\]
\end{enumerate}
Since $\Area(d)=\int_{S_g}\det(A_S)\,dA_h$~\cite{FV16,BF17} and $\int_{S_g}\det(b_\tau)\,dA_h=-\frac{1}{2}\int_{S_g}\|b_\tau\|^2\,dA_h=-\|[\tau]\|_\WP^2$, combining (1) and (2) gives the exact identity
\[
\Area(d)+\|[\tau]\|_\WP^2=\int_{S_g}\Bigl(r^2+\tfrac{1}{2}|\nabla_h r|^2\Bigr)\,dA_h\ge\int_{S_g}r^2\,dA_h.
\]
Setting $\bar r:=(4\pi(g-1))^{-1}\int_{S_g}r\,dA_h=M(S)/(8\pi(g-1))$ and expanding $\int_{S_g}r^2\,dA_h=4\pi(g-1)\bar r^2+\int_{S_g}(r-\bar r)^2\,dA_h$, we obtain
\[
\int_{S_g}(r-\bar r)^2\,dA_h\le\Area(d)+\|[\tau]\|_\WP^2-\frac{M(S)^2}{16\pi(g-1)}.
\]
This proves~\eqref{eq:af-nonfuch} for smooth $S$, and passing to a uniform limit $S_k\to S$ extends~\eqref{eq:af-nonfuch} to every $S$. For $\tau=0$, this reduces to~\eqref{eq:af-fuch}. If a Fuchsian surface $S$, not necessarily smooth, achieves equality in~\eqref{eq:af-fuch} and $S_k\to S$ are smooth $\rho_h$-equivariant approximations with $r_k:=-s_{S_k}\to r:=-s_S$ uniformly on $S_g$, then
\[
0\le\int_{S_g}(r_k-\bar r_k)^2\,dA_h\le\Area(S_k)-\frac{M(S_k)^2}{16\pi(g-1)}\to 0.
\]
Hence $r\equiv\bar r$ is constant on $S_g$, and $S=\bar r\Hy^2/\rho_h$.
\end{proof}

\begin{lemma}\label{lem:cont-stau}
Suppose $h_m\to h_*$ in $\Teich(S_g)$ with normalized Fuchsian representations $\rho_m\to\rho_*$ in $\SO_0(2,1)$, $\tau_m\to\tau_*$ in $Z^1$ with $\tau_m\in Z^1(\rho_m)$ and $\tau_*\in Z^1(\rho_*)$, and $\widetilde S_m\to\widetilde S_*$ in the Hausdorff topology on compact subsets of $\R^{2,1}$ with $S_m\subset\Omega^+(\rho_m,\tau_m)$ and $S_*\subset\Omega^+(\rho_*,\tau_*)$. Then $s_{S_m}\to s_{S_*}$ uniformly on compact subsets of $\Hy^2$, $s_{\tau_m}\to s_{\tau_*}$ in $C^\infty_{\mathrm{loc}}(\Hy^2)$, and $M(S_m)\to M(S_*)$.
\end{lemma}

\begin{proof}
Pull back $h_m$ by isotopic diffeomorphisms so that $h_m\to h_*$ in $C^\infty(S_g)$, lifting to equivariant diffeomorphisms $\widetilde\phi_m\colon\Hy^2\to\Hy^2$ with $\widetilde\phi_m\circ\rho_*(\gamma)=\rho_m(\gamma)\circ\widetilde\phi_m$ converging to $\id_{\Hy^2}$ in $C^\infty_{\mathrm{loc}}(\Hy^2)$. Fix a finite open disk cover $\{U_j\}$ of $S_g$ with lifts $\widetilde U_j\subset\Hy^2$ and a subordinate smooth partition of unity $\{\chi_j\}$ satisfying $\sum_{\gamma\in\Gamma,j}\chi_j(\rho_*(\gamma)^{-1}x)=1$ on $\Hy^2$. Define
\[
\sigma_m(x):=\sum_{\gamma\in\Gamma,j}\chi_j\bigl(\widetilde\phi_m^{-1}(\rho_m(\gamma)^{-1}x)\bigr)\langle\tau_m(\gamma),x\rangle \qquad (x\in\Hy^2).
\]
This sum is locally finite. With $\gamma=\mu\eta$ and $\tau_m(\mu\eta)=\tau_m(\mu)+\rho_m(\mu)\tau_m(\eta)$,
\begin{align*}
\sigma_m(\rho_m(\mu)x)
&=\sum_{\eta,j}\chi_j\bigl(\widetilde\phi_m^{-1}(\rho_m(\eta)^{-1}x)\bigr)\bigl(\langle\rho_m(\mu)^{-1}\tau_m(\mu),x\rangle+\langle\tau_m(\eta),x\rangle\bigr) \\
&=\sigma_m(x)+\langle\rho_m(\mu)^{-1}\tau_m(\mu),x\rangle,
\end{align*}
so $\sigma_m$ satisfies~\eqref{eq:support-equiv}, and $\sigma_m\to\sigma_*$ in $C^\infty_{\mathrm{loc}}(\Hy^2)$. Since $(\Delta_{\Hy^2}-2)\langle v,x\rangle=0$ on $\Hy^2$ for every constant vector $v\in\R^{2,1}$, the function $(\Delta_{\Hy^2}-2)\sigma_m$ is $\rho_m$-invariant. Then $u_m:=s_{\tau_m}-\sigma_m$ is $\rho_m$-invariant on $\Hy^2$, and its pullback $\hat u_m:=u_m\circ\widetilde\phi_m$ descends to $(S_g,h_m)$, where it solves the uniformly elliptic equation $(-\Delta_{h_m}+2)\hat u_m=((\Delta_{\Hy^2}-2)\sigma_m)\circ\widetilde\phi_m$. By the maximum principle, $\|(-\Delta_{h_m}+2)^{-1}\|_{L^\infty\to L^\infty}\le\frac{1}{2}$, and since the coefficients and right-hand side converge in $C^\infty(S_g)$, Schauder estimates give $\hat u_m\to u_*$ in $C^\infty(S_g)$, hence $u_m=\hat u_m\circ\widetilde\phi_m^{-1}\to u_*$ and $s_{\tau_m}=\sigma_m+u_m\to s_{\tau_*}$ in $C^\infty_{\mathrm{loc}}(\Hy^2)$.

Next, since $S_*\subset\Omega^+(\rho_*,\tau_*)$ is compact, choose $0<2\alpha_*<\inf_{S_*}\ct_*\le\sup_{S_*}\ct_*<\beta_*/2<\infty$. Fix a compact fundamental domain $D_*$ of $\widetilde S_*$ and a precompact open neighborhood $V\Subset\{2\alpha_*<\ct_*<\beta_*/2\}\subset\widetilde\Omega^+(\rho_*,\tau_*)$ of $D_*$, so $\rho_{*,\tau_*}(\Gamma)\cdot V\supset\widetilde S_*$. By compactness of $\widetilde S_*\cap\partial V$, there is a finite subset $F\subset\Gamma$ such that every $x_*\in\widetilde S_*\cap\partial V$ satisfies $\rho_{*,\tau_*}(\gamma)(x_*)\in V$ for some $\gamma\in F$. By~\cite[Lemma~3.27]{BF20} and~\cite[Propositions~6.2 and~6.4]{Bon05b}, we have $\ct_m\to\ct_*$ uniformly on $\overline V$ and $\widetilde L_{\beta_*}(\rho_m,\tau_m)\to\widetilde L_{\beta_*}(\rho_*,\tau_*)$ locally uniformly. By local Hausdorff convergence $\widetilde S_m\to\widetilde S_*$ and $\rho_{m,\tau_m}(\gamma)\to\rho_{*,\tau_*}(\gamma)$ for $\gamma\in F$, for all large $m$ we have $\widetilde S_m\cap V\neq\emptyset$, $\alpha_*\le\ct_m\le\beta_*$ on $\widetilde S_m\cap\overline V$, and every $x\in\widetilde S_m\cap\partial V$ satisfies $\rho_{m,\tau_m}(\gamma)(x)\in V$ for some $\gamma\in F$. Hence $W_m:=\rho_{m,\tau_m}(\Gamma)\cdot(\widetilde S_m\cap V)=\rho_{m,\tau_m}(\Gamma)\cdot(\widetilde S_m\cap\overline V)$ is non-empty and open; by proper discontinuity of $\rho_{m,\tau_m}(\Gamma)$ it is also closed in the connected surface $\widetilde S_m$, so $W_m=\widetilde S_m$ and $\alpha_*\le\ct_m\le\beta_*$ on $\widetilde S_m$.

Now let $K\subset\Hy^2$ be compact. Consider the continuous boundary support functions $r_{\rho,\tau}\colon\partial B^2\to\R$ satisfying $\widetilde\Omega^+(\rho,\tau)=\bigcap_{e\in\partial B^2}\{x:\langle x,(1,e)\rangle<r_{\rho,\tau}(e)\}$. Since $r_{\rho_m,\tau_m}\to r_{\rho_*,\tau_*}$ uniformly on $\partial B^2$~\cite[Proposition~3.7]{BF17} and~\cite[Lemma~4.11]{BF20}, we may fix $T>0$ exceeding $\sup_{m,e}r_{\rho_m,\tau_m}(e)$ and $\sup_e r_{\rho_*,\tau_*}(e)$. With $O=(-T,0,0)$, we have $\langle p,(1,e)\rangle<T=\langle O,(1,e)\rangle$ for all $e\in\partial B^2$, so $\widetilde\Omega^+(\rho_m,\tau_m)\subset I^+(O)$ for all $m$ and $\widetilde\Omega^+(\rho_*,\tau_*)\subset I^+(O)$. Fix $q_*\in\widetilde L_{\beta_*}(\rho_*,\tau_*)\subset\widetilde C_{S_*}$ and points $q_m\in\widetilde L_{\beta_*}(\rho_m,\tau_m)\subset\widetilde C_{S_m}$ with $q_m\to q_*$. Since $K\subset\Hy^2$ is compact, there exist $\eps_K>0$, $Y_K:=\max_{y\in K}y_0<\infty$, and $C_1<\infty$ such that $\|y_h\|/y_0\le 1-\eps_K$ and $\langle q_m,y\rangle\ge -C_1$ for all $y\in K$ and all large $m$ (and likewise $\langle q_*,y\rangle\ge -C_1$). Any contact point $p\in\widetilde S_m$ with normal $y\in K$ satisfies $p-O\in I^+(0)$, hence $\|p_h\|<p_0+T$, and $\langle p,y\rangle=s_{S_m}(y)\ge\langle q_m,y\rangle\ge -C_1$. Since $y_0\ge 1$ and $-\langle p-O,y\rangle=-\langle p,y\rangle+Ty_0$, it follows that
\[
\eps_K(p_0+T)\le\eps_K y_0(p_0+T)\le y_0(p_0+T)-\|y_h\|\|p_h\|\le-\langle p-O,y\rangle\le C_1+TY_K.
\]
Hence $p$ lies in the open Euclidean ball $B_{R/2}(0)\subset\R^3$ for a single $R=R(K)>0$ independent of $m$ and $y\in K$, and the same holds for every contact point of $\widetilde S_*$ with normal in $K$. In particular, for all $y_1,y_2\in K$, choosing a contact point $p_1\in\widetilde S_m\cap B_{R/2}(0)$ for $y_1$, we have $s_{S_m}(y_1)-s_{S_m}(y_2)\le\langle p_1,y_1-y_2\rangle\le\frac{R}{2}\|y_1-y_2\|_{\R^3}$, so the functions $s_{S_m}|_K$ are uniformly Lipschitz. For each $y\in K$, picking a contact point $p_*\in\widetilde S_*\cap B_{R/2}(0)$ realizing $s_{S_*}(y)$ and points $p_m\in\widetilde S_m$ with $p_m\to p_*$ shows $\liminf_m s_{S_m}(y)\ge s_{S_*}(y)$. Conversely, any cluster point of contact points $p_m\in\widetilde S_m\cap B_{R/2}(0)$ lies in $\widetilde S_*\cap\overline B_{R/2}(0)$, so $\limsup_m s_{S_m}(y)\le s_{S_*}(y)$. Pointwise convergence together with uniform Lipschitz equicontinuity on compact $K$ implies uniform convergence $s_{S_m}\to s_{S_*}$ on $K$. Consequently $(s_{S_m}-s_{\tau_m})\circ\widetilde\phi_m\to s_{S_*}-s_{\tau_*}$ uniformly on $S_g$, and $M(S_m)=-2\int_{S_g}((s_{S_m}-s_{\tau_m})\circ\widetilde\phi_m)\,dA_{h_m}\to M(S_*)$.
\end{proof}

\subsection{Simultaneous compactness and existence for \texorpdfstring{$\CAT(0)$}{CAT(0)} metrics}\label{sec:compact-sim}
As in the proof of Lemma~\ref{lem:cont-stau}, when $(\rho_m,\tau_m)\to(\rho_*,\tau_*)$, every $\widetilde\Omega^+(\rho_m,\tau_m)$ lies inside $I^+(O)$ for a single shifted origin $O=(-T,0,0)$. When $\tau_m\neq 0$, however, $\rho_{m,\tau_m}$ does not fix $O$, so radial heights measured from $O$ are unbounded on $\Hy^2$. We instead work with cosmological-time trapping $L_\alpha(\rho_m,\tau_m)\le P_m\le L_\beta(\rho_m,\tau_m)$ and local descriptions of the surfaces as convex graphs $x_0=f_m(x_1,x_2)$ over compact balls $B_R(0)$ of the horizontal plane $\R^2$.

\begin{proposition}\label{prop:compact}
Let $h_m\to h_*$ in $\Teich(S_g)$ with normalized Fuchsian representations $\rho_m\to\rho_*$ in $\SO_0(2,1)$, let $(d_m)$ be a sequence of polyhedral $\CAT(0)$ metrics on $S_g$ converging uniformly on $S_g\times S_g$ to a $\CAT(0)$ metric $d$, and let $P_m\subset\Omega^+(\rho_m,\tau_m)$ be the marked polyhedral realizations of $(h_m,d_m)$~\cite[Theorem~$\mathrm{I}'$]{FP25}. Then, after passing to a subsequence:
\begin{enumerate}[label=(\arabic*)]
\item $[\tau_m]\to[\tau_*]$ in $H^1(\rho_*)$, for cocycle representatives $\tau_m\in Z^1(\rho_m)$ converging to $\tau_*\in Z^1(\rho_*)$;
\item there exist constants $0<\alpha\le\beta<\infty$ independent of $m$ such that $\alpha\le\ct_{\rho_m,\tau_m}\le\beta$ on $P_m$;
\item the lifts $\widetilde P_m$ converge in the Hausdorff topology on compact subsets of $\R^{2,1}$ to a $\rho_{*,\tau_*}$-invariant future-convex spacelike Cauchy surface $\widetilde S\subset\widetilde\Omega^+(\rho_*,\tau_*)$ whose quotient $S:=\widetilde S/\rho_{*,\tau_*}(\Gamma)\subset\Omega^+(\rho_*,\tau_*)$ is marked isometric to $(S_g,d)$, and $L_{d_m}(h_m)=M(P_m)\to M(S)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We divide the proof into five steps.

\emph{Step 1: Uniform bound on $L_{d_m}(h_m)$ and subconvergence of $[\tau_m]$.}
For any polyhedral $\CAT(0)$ metric $d'$ on $S_g$ and any smooth curve $h\colon[0,1]\to\Teich(S_g)$ with tangent symmetric traceless Codazzi tensor $b(t)=h'(t)$,~\cite[Lemma~4.19 and Proposition~4.20]{FP25} give
\[
\frac{d}{dt}L_{d'}(h(t))=\frac{1}{2}\sum_{e\in E_0(t)} w_e\int_e b(t)(U_e,U_e)\,ds_{h(t)}.
\]
Since $w_e>0$ and $|b(t)(U_e,U_e)|\le\|b(t)\|_{L^\infty,\op(S_g,h(t))}$, we have
\[
\Bigl|\frac{d}{dt}L_{d'}(h(t))\Bigr|\le\frac{1}{2}\|b(t)\|_{L^\infty,\op}\sum_{e\in E_0(t)} w_e\ell_{h(t)}(e)=\frac{1}{2}\|b(t)\|_{L^\infty,\op}\,L_{d'}(h(t)),
\]
so $|\frac{d}{dt}\log L_{d'}(h(t))|\le\frac{1}{2}\|b(t)\|_{L^\infty,\op}$. On any closed Euclidean ball $K_1\subset\Teich(S_g)$ in logarithmic Fenchel--Nielsen coordinates $\Teich(S_g)\cong\R^{6g-6}$, any two points $h_1,h_2\in K_1$ are joined by a straight-line segment in $K_1$ of uniformly bounded length and operator norm $\|b(t)\|_{L^\infty,\op}$. Integration along this segment gives the Gr\"onwall inequality
\begin{equation}\label{eq:gronwall}
L_{d'}(h_2)\le L_{d'}(h_1)\exp\bigl(C(K_1)\bigr),
\end{equation}
with $C(K_1)$ depending only on $K_1$.

Let $h_m^{\Fuch}\in\Teich(S_g)$ be the Fuchsian ($\tau=0$) realization of $d_m$~\cite{Fil11} (or the unique minimizer of $L_{d_m}$ in~\cite[\S4.6]{FP25}). By Proposition~\ref{prop:af-bound} (eq.~\eqref{eq:af-fuch}),
\[
L_{d_m}(h_m^{\Fuch})=M(S_m^{\Fuch})\le 4\sqrt{\pi(g-1)\Area(d_m)}\le M_0<\infty.
\]
Here $\Area(d_m)\to\Area(d)<\infty$ by~\cite[Chapter~VIII]{AZ67}. A uniform upper bound can also be obtained directly. Set $r:=\sys(d)/8$ and fix a finite $(r/2)$-net $\{p_1,\dots,p_N\}$ of $(S_g,d)$. For all large $m$ we have $\|d_m-d\|_\infty<r/2$ and $\sys(d_m)>2r$ (by Lemma~\ref{lem:length-conv} below), so the embedded simply connected disks $B_r^{d_m}(p_j)$ cover $S_g$ and each has circumference growth rate at most $2\pi+\omega^-(d_m)=2\pi(2g-1)$, hence $\Area(d_m)\le N(2g-1)\pi r^2$. By Theorem~\ref{thm:collar} and Lemma~\ref{lem:length-conv} (proved in Section~\ref{sec:wp}), the uniform upper bound $L_{d_m}(h_m^{\Fuch})\le M_0$ keeps $(h_m^{\Fuch})$ inside a compact subset $K_0\subset\Teich(S_g)$. Choose a closed Euclidean ball $K_1\subset\Teich(S_g)$ in logarithmic Fenchel--Nielsen coordinates containing $K_0\cup\{h_m\}\cup\{h_*\}$. By~\eqref{eq:gronwall},
\[
L_{d_m}(h_m)\le M_0\exp(C(K_1))=:M_1<\infty \qquad \text{for all }m.
\]
By~\eqref{eq:M-lam}, we have $\ell_{h_m}(\lambda(\rho_m,\tau_m))\le M(P_m)=L_{d_m}(h_m)\le M_1$. Since Mess's homeomorphism $T\Teich(S_g)\to\Teich(S_g)\times\ML(S_g)$, $(h,[\tau])\mapsto(h,\lambda(h,[\tau]))$~\cite{Mes07,Bon05b,ABB07}, is positively $1$-homogeneous in $[\tau]$ and vanishes only at $[\tau]=0$, the continuous function $(h,[\tau])\mapsto\ell_h(\lambda(h,[\tau]))$ attains a positive minimum $c_0(K_1)>0$ on the compact unit-sphere bundle $\{(h,[\tau]):h\in K_1,\ \|[\tau]\|=1\}$. Thus $\|[\tau_m]\|\le M_1/c_0(K_1)<\infty$ for all $m$. Passing to a subsequence and choosing representatives in a continuous transverse section $W(\rho)\oplus B^1(\rho)=Z^1(\rho)$ along $\rho_m\to\rho_*$, we obtain $\tau_m\to\tau_*\in Z^1(\rho_*)$.

\emph{Step 2: Uniform cosmological-time bounds $0<\alpha\le\ct_m\le\beta<\infty$.}
First, for every $a>0$, the level set $L_a(\rho_m,\tau_m)$ is isometric to $(S_g,a^2 h_m)$ grafted along $\lambda(\rho_m,\tau_m)$, so $\Area(L_a(\rho_m,\tau_m))=4\pi(g-1)a^2+a\ell_{h_m}(\lambda(\rho_m,\tau_m))\ge 4\pi(g-1)a^2$~\cite[Lemma~7.4]{Bon05b}. By area monotonicity of convex Cauchy surfaces under inclusion~\cite[Lemma~3.24]{BF17}, we have $4\pi(g-1)(\inf_{P_m}\ct_m)^2\le\Area(P_m)=\Area(d_m)$, so $\inf_{P_m}\ct_m\le\sqrt{\Area(d_m)/(4\pi(g-1))}\le\alpha_1<\infty$.

Next, suppose for contradiction that $\sup_{P_m}\ct_m\to\infty$. As in the proof of Lemma~\ref{lem:cont-stau}, we have $\widetilde\Omega^+(\rho_m,\tau_m)\to\widetilde\Omega^+(\rho_*,\tau_*)$, $\widetilde L_a(\rho_m,\tau_m)\to\widetilde L_a(\rho_*,\tau_*)$ for every $a>0$, and $\ct_m(\tilde p_m)\to\ct_*(\tilde p)$ whenever $\tilde p_m\to\tilde p\in\widetilde\Omega^+(\rho_*,\tau_*)$. For all large $m$, we have $\inf_{P_m}\ct_m\le\alpha_1<\sup_{P_m}\ct_m$, so by connectedness of $P_m$ and the intermediate value theorem, $P_m\cap L_{\alpha_1}(\rho_m,\tau_m)\neq\emptyset$. Fix a precompact open neighborhood $U_1\Subset\widetilde\Omega^+(\rho_*,\tau_*)$ of a compact fundamental domain of $\widetilde L_{\alpha_1}(\rho_*,\tau_*)$. By the covering argument in Lemma~\ref{lem:cont-stau} applied to $\widetilde L_{\alpha_1}(\rho_m,\tau_m)\to\widetilde L_{\alpha_1}(\rho_*,\tau_*)$, we have $\rho_{m,\tau_m}(\Gamma)\cdot(\widetilde L_{\alpha_1}(\rho_m,\tau_m)\cap U_1)=\widetilde L_{\alpha_1}(\rho_m,\tau_m)$ for all large $m$. Thus we may pick $\tilde p_m\in\widetilde P_m\cap\widetilde L_{\alpha_1}(\rho_m,\tau_m)\cap U_1$; passing to a subsequence, $\tilde p_m\to\tilde p_*\in\widetilde L_{\alpha_1}(\rho_*,\tau_*)$. Set $\widetilde Q_m:=\conv(\rho_{m,\tau_m}(\Gamma)\cdot\tilde p_m)$ and $\widetilde Q_*:=\conv(\rho_{*,\tau_*}(\Gamma)\cdot\tilde p_*)$. By~\cite[Lemma~2.2]{FP25}, $\partial\widetilde Q_*$ projects compactly into $\Omega^+(\rho_*,\tau_*)$, so $\beta_*:=\sup_{\partial\widetilde Q_*}\ct_*<\infty$ and $\widetilde L_{\beta_*+1}(\rho_*,\tau_*)\subset\Int(\widetilde Q_*)$. By compactness of a fundamental domain $D_*$ of $\widetilde L_{\beta_*+1}(\rho_*,\tau_*)$ and Carath\'eodory's theorem, there is a finite subset $F\subset\Gamma$ such that $D_*\subset\Int\conv\{\rho_{*,\tau_*}(\gamma)\tilde p_*:\gamma\in F\}$. Choose a precompact open neighborhood $U_2\Subset\Int\conv\{\rho_{*,\tau_*}(\gamma)\tilde p_*:\gamma\in F\}\cap\widetilde\Omega^+(\rho_*,\tau_*)$ of $D_*$. Since $\rho_{m,\tau_m}(\gamma)\tilde p_m\to\rho_{*,\tau_*}(\gamma)\tilde p_*$ for $\gamma\in F$, the finite convex hulls converge in the Hausdorff metric, so $\overline U_2\subset\Int\conv\{\rho_{m,\tau_m}(\gamma)\tilde p_m:\gamma\in F\}\subset\widetilde Q_m$ for all large $m$. By the same covering argument for $\widetilde L_{\beta_*+1}(\rho_m,\tau_m)\to\widetilde L_{\beta_*+1}(\rho_*,\tau_*)$, it follows that $\rho_{m,\tau_m}(\Gamma)\cdot(\widetilde L_{\beta_*+1}(\rho_m,\tau_m)\cap\overline U_2)=\widetilde L_{\beta_*+1}(\rho_m,\tau_m)$ for all large $m$. By $\rho_{m,\tau_m}$-invariance, $\widetilde L_{\beta_*+1}(\rho_m,\tau_m)\subset\widetilde Q_m\subset\widetilde C_{P_m}$, so $\sup_{P_m}\ct_m\le\sup_{\partial\widetilde Q_m}\ct_m\le\beta_*+1$, a contradiction. Thus $\sup_{P_m}\ct_m\le\beta<\infty$.

For the lower bound on $\inf_{P_m}\ct_m$, rescale $\R^{2,1}$ by $1/\beta$, replacing $P_m$ by $P_m':=\beta^{-1}P_m\subset\Omega^+(\rho_m,\tau_m/\beta)$ with $\sup_{P_m'}\ct_m'\le 1$ ($\ct_m':=\ct_m/\beta$). Set $\eps:=\frac{1}{2}\inf_m\sys(d_m)>0$ (by Lemma~\ref{lem:length-conv}) and $\eps':=\eps/\beta>0$, so that $\sys(P_m')\ge 2\eps'$. Also set $\delta:=\sup_m\diam(S_g,h_m)<\infty$ and
\[
A':=\sup_m\Area\bigl(L_1(\rho_m,\tau_m/\beta)\bigr)=\sup_m\bigl(4\pi(g-1)+\beta^{-1}\ell_{h_m}(\lambda(\rho_m,\tau_m))\bigr)<\infty.
\]
If $[\tau_m]\neq 0$ (equivalently $\tau_m\neq 0$, since $\tau_m\in W(\rho_m)$) and $p\in P_m'$ lies in a thin block of $\Omega^+(\rho_m,\tau_m/\beta)$ with $\xi^t$-projection $p'\in L_1(\rho_m,\tau_m/\beta)$ along the simple geodesic $\psi'$, applying~\cite[Lemma~3.20]{FP25} (see~\cite[Lemma~3.1]{AB06}) to $p',\psi',\eps'/2$ produces a homotopically nontrivial closed curve $\chi'=\chi_1'*\chi_2'*\chi_3'\subset L_1$ with $\len(\chi_1'),\len(\chi_3')\le 2A'/\eps'$ and $\len(\chi_2')\le\eps'/2$. Its $\xi^t$-projection $\chi=\chi_1*\chi_2*\chi_3\subset P_m'$ satisfies $\len(\chi_2)\le\len(\chi_2')\le\eps'/2$~\cite[Lemma~3.21]{FP25} (see~\cite[Proposition~6.1]{BBZ11}) and $\len(\chi)\ge\sys(P_m')\ge 2\eps'$, so $\len(\chi_1)+\len(\chi_3)\ge\frac{3}{2}\eps'$ and at least one of $\chi_1,\chi_3$ has length at least $\eps'/2$. By~\cite[Lemma~3.22]{FP25} (see~\cite[Proposition~6.2]{BBZ11}), we obtain $\ct_m'(p)\ge(\eps')^2/(4A'\exp(2A'/\eps'))$. If $p\in P_m'$ lies in a solid block, connecting $p'\in L_1$ by an arc of length at most $\delta$ in that solid block to a point $q'\in L_1$ in a thin block and applying~\cite[Lemma~3.22]{FP25}, we find $\ct_m'(p)\ge\exp(-\delta)(\eps')^2/(4A'\exp(2A'/\eps'))$, hence $\inf_{P_m}\ct_m\ge\beta\exp(-\delta)(\eps')^2/(4A'\exp(2A'/\eps'))$. If instead $[\tau_m]=0$, then $\tau_m=0$ and $L_1(\rho_m,0)=\Hy^2/\rho_m$ is a single solid block; every $p'\in L_1$ is the basepoint of a homotopically nontrivial geodesic loop $\chi'$ on $(S_g,h_m)$ of length at most $2\diam(S_g,h_m)\le 2\delta$, obtained by joining a lift $\tilde p'$ to $\rho_m(\gamma)\tilde p'$ across the boundary of its Dirichlet domain. Its $\xi^t$-projection $\chi$ onto $P_m'$ lies in that solid block and satisfies $\len(\chi)\ge\sys(P_m')\ge 2\eps'$, so~\cite[Lemma~3.22]{FP25} implies $2\eps'\le\len(\chi)\le 2\delta\exp(2\delta)\ct_m'(p)$, hence $\inf_{P_m}\ct_m\ge\eps/(\delta\exp(2\delta))$. Setting
\[
\alpha:=\min\biggl(\frac{\beta\exp(-\delta)(\eps')^2}{4A'\exp(2A'/\eps')},\ \frac{\eps}{\delta\exp(2\delta)}\biggr)>0
\]
gives $\alpha\le\ct_m\le\beta$ on $P_m$ for all $m$.

\emph{Step 3: Convergence as convex graphs.}
We also obtain a uniform bound on spacelikeness. Write $\widetilde P_m=\graph(f_m)$ with convex $1$-Lipschitz functions $f_m\colon\R^2\to\R$, trapped between the converging convex graphs $g_m^\alpha\le f_m\le g_m^\beta$ of $\widetilde L_\alpha(\rho_m,\tau_m)$ and $\widetilde L_\beta(\rho_m,\tau_m)$. By Arzel\`a--Ascoli, a subsequence satisfies $f_m\to f$ uniformly on compact subsets of $\R^2$. The limit $\widetilde S:=\graph(f)$ is $\rho_{*,\tau_*}$-invariant and trapped between $\widetilde L_\alpha(\rho_*,\tau_*)$ and $\widetilde L_\beta(\rho_*,\tau_*)$, so $S:=\widetilde S/\rho_{*,\tau_*}(\Gamma)\subset\Omega^+(\rho_*,\tau_*)$ is a future-convex spacelike Cauchy surface~\cite[Lemma~2.3]{FP25}.

On each compact ball $B_R(0)\subset\R^2$, there exists $\eps_R>0$ such that $\|p\|\le 1-\eps_R$ for every $m$, every $x\in B_R(0)$, and every $p\in\partial f_m(x)\cup\partial f(x)$: otherwise a sequence $x_m\in B_R(0)$ ($x_m\to x_*$) with $p_m\in\partial f_m(x_m)$ and $p_m\to e\in S^1$ would give supporting planes $\{x_0-f_m(x_m)=p_m\cdot(x-x_m)\}$ to $\widetilde C_{P_m}$ converging to a lightlike supporting plane $\{x_0-f(x_*)=e\cdot(x-x_*)\}$ to $\widetilde C_S$ at $(f(x_*),x_*)$, contradicting~\cite[Lemma~2.3]{FP25}. On every ball $B_R(0)$, the horizontal length functionals $L_{f_m}(c):=\int\sqrt{\|c'(t)\|^2-((f_m\circ c)'(t))^2}\,dt$ and $L_f(c)$ are therefore uniformly bi-Lipschitz to Euclidean length:
\begin{equation}\label{eq:bilip-len}
\sqrt{2\eps_R-\eps_R^2}\,\len_\Euc(c)\le L_{f_m}(c)\le\len_\Euc(c).
\end{equation}

\emph{Step 4: Local uniform convergence of intrinsic distances $d_{f_m}\to d_f$ on $\R^2\times\R^2$.}
Fix $R>0$ and $x,y\in B_R(0)$. Set $p_m:=(f_m(x),x)$ and $q_m:=(f_m(y),y)$, and pick $n_m\in G_{\widetilde P_m}(p_m)$. By Step~3, $(n_m)$ stays in a compact subset of $\Hy^2$, so boosts $B_m\in\SO_0(2,1)$ sending $n_m\mapsto(1,0,0)$ stay in a compact subset of $\SO_0(2,1)$. In the boosted coordinates $B_m(\cdot-p_m)$, the point $p_m$ maps to the origin and $\{x_0=0\}$ supports $\widetilde P_m$. Applying~\cite[Lemma~3.17]{FP25} to the polyhedron $\widetilde P_m$, along the $d_{f_m}$-geodesic $c_m$ from $p_m$ to $q_m$ both the boosted height $(B_m(c_m(t)-p_m))_0$ and the boosted horizontal radius $\|(B_m(c_m(t)-p_m))_h\|$ are non-decreasing, hence uniformly bounded by a constant $C(R)$. By compactness of $(B_m^{-1})$, there is $R'=R'(R)$ such that the horizontal projections $c_{h,m}$ of all $d_{f_m}$-geodesics between points of $B_R(0)$ stay inside $B_{R'}(0)$.

For any fixed Lipschitz curve $c\colon[a,b]\to\R^2$, its compact image lies inside some ball $B_{R''}(0)$. At almost every $t\in[a,b]$ where $c'(t)\neq 0$, $(f\circ c)'(t)$ exists, and every $(f_m\circ c)'(t)$ exists, the $1$-Lipschitz property of $f_m,f$ gives
\[
\frac{f_m(c(t+s))-f_m(c(t))}{s}=\frac{f_m(c(t)+sc'(t))-f_m(c(t))}{s}+o(1) \qquad (s\to 0).
\]
The convex functions $g_m(s):=f_m(c(t)+sc'(t))$ converge pointwise to $g(s):=f(c(t)+sc'(t))$, which is differentiable at $0$. By monotonicity of convex difference quotients, $g_m'(0)\to g'(0)$, so $(f_m\circ c)'(t)\to(f\circ c)'(t)$ for almost every $t$. By dominated convergence, $L_{f_m}(c)\to L_f(c)$. For any Lipschitz curve $c\colon[0,1]\to\R^2$ from $x$ to $y$ with $L_f(c)\le d_f(x,y)+\eps$, it follows that $\limsup_{m\to\infty} d_{f_m}(x,y)\le\lim_{m\to\infty} L_{f_m}(c)=L_f(c)\le d_f(x,y)+\eps$, and hence $\limsup_m d_{f_m}(x,y)\le d_f(x,y)$.

For the reverse inequality, pass to a subsequence achieving $\liminf_m d_{f_m}(x,y)$ along which the constant-speed parametrizations $c_{h,m}\colon[0,1]\to B_{R'}(0)$ converge uniformly (by~\eqref{eq:bilip-len} and Arzel\`a--Ascoli) to a Lipschitz curve $c_\infty\colon[0,1]\to B_{R'}(0)$ from $x$ to $y$, and the positive Radon measures $d\nu_m(t):=\sqrt{\|c_{h,m}'(t)\|^2-((f_m\circ c_{h,m})'(t))^2}\,dt$ on $[0,1]$ converge weakly-* to a finite Radon measure $\nu=g_\nu(t)\,dt+\nu^s$ ($\nu^s\ge 0$) with $\nu([0,1])=\liminf_m d_{f_m}(x,y)$. Set $\gamma_m(t):=(f_m(c_{h,m}(t)),c_{h,m}(t))\to\gamma_\infty(t):=(f(c_\infty(t)),c_\infty(t))$ uniformly. By~\cite[Theorem~2.22]{AFP00}, $\Leb^1$-almost every $t_0\in(0,1)$ is a Lebesgue point of $\nu$ with $\lim_{\delta_0\downarrow 0}\nu([t_0-\delta_0,t_0+\delta_0])/(2\delta_0)=g_\nu(t_0)$ and a differentiability point of both $c_\infty$ and $f\circ c_\infty$; fix such a $t_0$, and set $v:=c_\infty'(t_0)$ and $a:=(f\circ c_\infty)'(t_0)$. If $v=0$, then $\sqrt{\|v\|^2-a^2}=0\le g_\nu(t_0)$. Assume $v\neq 0$. For every $p\in\partial f(c_\infty(t_0))$, convexity of $f$ implies $f(c_\infty(t_0+s))-f(c_\infty(t_0))\ge p\cdot(c_\infty(t_0+s)-c_\infty(t_0))$; dividing by $s>0$ and $s<0$, we see that $p\cdot v=a$ for every $p\in\partial f(c_\infty(t_0))$. Pick $p_0\in\partial f(c_\infty(t_0))$ and apply an ambient Lorentz isometry $B(\cdot-P_0)$ with $P_0:=\gamma_\infty(t_0)$ sending $n(p_0)\mapsto(1,0,0)$ and $B(a,v)=(0,0,\|w\|)$, where $\|w\|:=\sqrt{\|v\|^2-a^2}>0$. In these boosted coordinates, $B(\widetilde P_m-P_0)$ and $B(\widetilde S-P_0)$ are convex graphs $\tilde f_m\to\tilde f$ uniformly near $(0,0)$ with $\|\partial\tilde f_m\|\le 1-\tilde\eps<1$, and for every $p\in\partial f(c_\infty(t_0))$,
\[
\langle Bn(p),(0,0,\|w\|)\rangle_{2,1}=\langle n(p),(a,v)\rangle_{2,1}=\frac{-a+p\cdot v}{\sqrt{1-\|p\|^2}}=0,
\]
so $q_2=0$ for every $q=(q_1,q_2)\in\partial\tilde f(0,0)$. By upper semicontinuity of subdifferentials under uniform convergence $\tilde f_m\to\tilde f$, for any $\eta\in(0,\sqrt{2\tilde\eps-\tilde\eps^2})$ there exist $r>0$ and $M$ such that $|q_2|\le\eta$ and $\|q\|\le 1-\tilde\eps$ for all $m\ge M$, $z\in B_r(0)$, and $q\in\partial\tilde f_m(z)$. Let $\tilde c_m(t):=(B(\gamma_m(t)-P_0))_h\to\tilde c_\infty(t):=(B(\gamma_\infty(t)-P_0))_h$, so $\tilde c_\infty'(t_0)=(0,\|w\|)$. For small $\delta_0>0$ and large $m$, we have $\tilde c_m([t_0-\delta_0,t_0+\delta_0])\subset B_r(0)$. At almost every $t\in[t_0-\delta_0,t_0+\delta_0]$, writing $\tilde c_m'(t)=(u_1,u_2)$ and using $(\tilde f_m\circ\tilde c_m)'(t)=q_1 u_1+q_2 u_2$ for any $q\in\partial\tilde f_m(\tilde c_m(t))$, we complete the square in $u_1$ to get
\begin{align*}
\|\gamma_m'(t)\|_{2,1}^2 &= u_1^2+u_2^2-(q_1 u_1+q_2 u_2)^2 \\
&= (1-q_1^2)\Bigl(u_1-\frac{q_1 q_2 u_2}{1-q_1^2}\Bigr)^2+\Bigl(1-\frac{q_2^2}{1-q_1^2}\Bigr)u_2^2
\ge\Bigl(1-\frac{\eta^2}{2\tilde\eps-\tilde\eps^2}\Bigr)u_2^2.
\end{align*}
Integration of the square root over $[t_0-\delta_0,t_0+\delta_0]$ gives
\[
\nu_m([t_0-\delta_0,t_0+\delta_0])\ge\sqrt{1-\frac{\eta^2}{2\tilde\eps-\tilde\eps^2}}\,\bigl|(\tilde c_m(t_0+\delta_0))_2-(\tilde c_m(t_0-\delta_0))_2\bigr|.
\]
By weak-* upper semicontinuity on the compact interval $[t_0-\delta_0,t_0+\delta_0]$,
\[
\nu([t_0-\delta_0,t_0+\delta_0])\ge\limsup_{m\to\infty}\nu_m([t_0-\delta_0,t_0+\delta_0])\ge\sqrt{1-\frac{\eta^2}{2\tilde\eps-\tilde\eps^2}}\,\bigl|(\tilde c_\infty(t_0+\delta_0))_2-(\tilde c_\infty(t_0-\delta_0))_2\bigr|.
\]
Dividing by $2\delta_0$, letting $\delta_0\downarrow 0$, and then letting $\eta\downarrow 0$ shows that for $\Leb^1$-a.e. $t_0\in(0,1)$,
\[
g_\nu(t_0)\ge\|w\|=\sqrt{\|c_\infty'(t_0)\|^2-((f\circ c_\infty)'(t_0))^2}.
\]
Integration over $[0,1]$ therefore yields
\[
d_f(x,y)\le L_f(c_\infty)\le\int_0^1 g_\nu(t)\,dt\le\nu([0,1])=\liminf_{m\to\infty} d_{f_m}(x,y).
\]
Thus $d_{f_m}\to d_f$ pointwise on $B_R(0)\times B_R(0)$, hence uniformly on $B_R(0)\times B_R(0)$ by equicontinuity ($d_{f_m}\le d_\Euc$).

\emph{Step 5: Equivariant homeomorphisms $\widetilde\Psi_m\colon\widetilde S\to\widetilde P_m$ and marked quotient convergence.}
Fix a finite disk cover $\{W_j\}$ of $L_\beta(\rho_*,\tau_*)\cong S_g$ with lifts $\widetilde W_j\subset\widetilde L_\beta(\rho_*,\tau_*)$ and a subordinate $C^1$ partition of unity $\{\chi_j\}$ satisfying $\sum_{\gamma\in\Gamma,j}\chi_j(\rho_{*,\tau_*}(\gamma)^{-1}z)=1$. Define $\widetilde\Theta_m\colon\widetilde L_\beta(\rho_*,\tau_*)\to\R^{2,1}$ by
\[
\widetilde\Theta_m(z):=\sum_{\gamma\in\Gamma,j}\chi_j\bigl(\rho_{*,\tau_*}(\gamma)^{-1}z\bigr)\,\rho_{m,\tau_m}(\gamma)\bigl(\rho_{*,\tau_*}(\gamma)^{-1}z\bigr).
\]
Since each $\rho_{m,\tau_m}(\mu)$ is affine on $\R^{2,1}$ and $\sum\chi_j=1$, we have $\widetilde\Theta_m\circ\rho_{*,\tau_*}(\mu)=\rho_{m,\tau_m}(\mu)\circ\widetilde\Theta_m$, and $\widetilde\Theta_m\to\id$ in $C^1_{\mathrm{loc}}(\widetilde L_\beta(\rho_*,\tau_*))$. For all large $m$, $\widetilde\Theta_m(z)$ lies in $\{\ct_m>\beta/2\}\subset\widetilde\Omega^+(\rho_m,\tau_m)$. Let $\pi_{L_\beta,m}(x):=x+(\beta-\ct_m(x))N_m(x)$ be the $\rho_{m,\tau_m}$-equivariant cosmological-time projection onto $\widetilde L_\beta(\rho_m,\tau_m)$, where $N_m:=-\nabla\ct_m$ is the future unit normal field. On $\{\ct_m\ge\beta/2\}$, the principal curvatures of the $C^{1,1}$ convex level sets $L_a(\rho_m,\tau_m)$ lie in $[0,1/a]\subset[0,2/\beta]$~\cite{Bon05b}, so $N_m$ is uniformly locally Lipschitz on compact subsets of $\{\ct_*>\beta/2\}$. Hence $N_m\circ\widetilde\Theta_m$ is uniformly locally Lipschitz on every compact $K\subset\widetilde L_\beta(\rho_*,\tau_*)$, with $\|D(N_m\circ\widetilde\Theta_m)\|_{L^\infty(K)}\le C(K)$ independent of $m$. Writing $\pi_{L_\beta,m}(\widetilde\Theta_m(z))=\widetilde\Theta_m(z)+R_m(z)$ with $R_m(z):=(\beta-\ct_m(\widetilde\Theta_m(z)))N_m(\widetilde\Theta_m(z))$, at almost every $z\in\widetilde L_\beta(\rho_*,\tau_*)$ and every $v\in T_z\widetilde L_\beta(\rho_*,\tau_*)$ we have
\[
DR_m(z)(v)=\langle N_m(\widetilde\Theta_m(z)),D\widetilde\Theta_m(z)(v)\rangle N_m(\widetilde\Theta_m(z))+\bigl(\beta-\ct_m(\widetilde\Theta_m(z))\bigr)D(N_m\circ\widetilde\Theta_m)(z)(v).
\]
On every compact $K\subset\widetilde L_\beta(\rho_*,\tau_*)$, both terms tend to $0$ in $L^\infty(K)$ as $m\to\infty$, since $\ct_m(\widetilde\Theta_m(z))\to\beta$, $D\widetilde\Theta_m\to I$, $N_m(\widetilde\Theta_m(z))\to N_*(z)$, and $\langle N_*(z),v\rangle=0$ for $v\in T_z\widetilde L_\beta(\rho_*,\tau_*)$. In the coordinates given by horizontal projection, $\pi_{L_\beta,m}\circ\widetilde\Theta_m$ becomes a map $F_m\colon\R^2\to\R^2$ with $\Lip(F_m-\id)\to 0$ uniformly on compact subsets of $\R^2$. By Banach's Lipschitz Inverse Function Theorem ($\Lip(F_m-\id)<1/2$), $\pi_{L_\beta,m}\circ\widetilde\Theta_m$ is a local bi-Lipschitz homeomorphism for large $m$. Since it intertwines $\rho_{*,\tau_*}(\gamma)$ with $\rho_{m,\tau_m}(\gamma)$ for every $\gamma\in\Gamma$, it descends to a covering map $L_\beta(\rho_*,\tau_*)\to L_\beta(\rho_m,\tau_m)$ inducing the identity isomorphism on $\pi_1\cong\Gamma$, hence a degree-$1$ covering map and therefore a bi-Lipschitz homeomorphism of $L_\beta(\rho_*,\tau_*)$ onto $L_\beta(\rho_m,\tau_m)$. Composition with the cosmological-time flow homeomorphisms $\widetilde S\to\widetilde L_\beta(\rho_*,\tau_*)\to\widetilde L_\beta(\rho_m,\tau_m)\to\widetilde P_m$ produces equivariant homeomorphisms $\widetilde\Psi_m\colon\widetilde S\to\widetilde P_m$ ($\widetilde\Psi_m\circ\rho_{*,\tau_*}(\gamma)=\rho_{m,\tau_m}(\gamma)\circ\widetilde\Psi_m$) converging uniformly on compact sets to $\id_{\widetilde S}$.

Choose a compact subset $C\subset\widetilde S$ projecting onto $S$ such that every pair $p,q\in S$ has lifts $x,y\in C$ realizing $d_S(p,q)=\tilde d_S(x,y)\le D_0:=\diam(S_g,d_S)+1$. Pick $R>0$ so that $\widetilde\Psi_m(C)$ projects horizontally into $B_R(0)$ for all large $m$. By~\eqref{eq:bilip-len} on $B_{R+1}(0)$, set $\delta_1:=\frac{1}{2}\sqrt{2\eps_{R+1}-\eps_{R+1}^2}>0$: any curve on $\widetilde P_m$ starting in $\widetilde\Psi_m(C)$ of $\tilde d_{P_m}$-length at most $\delta_1$ has horizontal Euclidean length at most $1/2$, hence stays inside $\R\times B_{R+1}(0)$. By Step~3, there are fixed compact sets $H_1,H_2\subset\Hy^2$ containing $G_{\widetilde P_m}(\widetilde\Psi_m(C))$ and $G_{\widetilde P_m}(\widetilde P_m\cap(\R\times B_{R+1}(0)))$ for all large $m$. Using the equivariant diffeomorphisms $\widetilde\phi_m\to\id_{\Hy^2}$ from Lemma~\ref{lem:cont-stau}, for all $m\ge m_0$ we have $\widetilde\phi_m^{-1}(H_i)\subset\overline B_1(H_i)$ ($i=1,2$), so $\rho_m(\mu)(H_1)\cap H_2\neq\emptyset$ implies $\rho_*(\mu)(\overline B_1(H_1))\cap\overline B_1(H_2)\neq\emptyset$. By proper discontinuity of $\rho_*(\Gamma)$, the set $F_1^*:=\{\mu\in\Gamma:\exists\,m\ge m_0,\ \rho_m(\mu)(H_1)\cap H_2\neq\emptyset\}$ is finite.

For any $x,y\in C$ and $\gamma\in\Gamma$ with $\tilde d_{P_m}(\widetilde\Psi_m(x),\rho_{m,\tau_m}(\gamma)\widetilde\Psi_m(y))\le 2D_0$, subdivide the $\tilde d_{P_m}$-geodesic from $w_0:=\widetilde\Psi_m(x)$ to $w_N:=\rho_{m,\tau_m}(\gamma)\widetilde\Psi_m(y)$ into $N:=\lceil 2D_0/\delta_1\rceil$ subsegments of length at most $\delta_1$ with nodes $w_0,w_1,\dots,w_N$. Inductively, $w_k=\rho_{m,\tau_m}(\mu_1\cdots\mu_k)u_k$ with $u_k\in\widetilde\Psi_m(C)$ and $\mu_j\in F_1^*$: applying the isometry $\rho_{m,\tau_m}(\mu_1\cdots\mu_k)^{-1}$ moves $w_k$ to $u_k\in\widetilde\Psi_m(C)$ and $w_{k+1}$ to a point at $\tilde d_{P_m}$-distance at most $\delta_1$, hence in $\R\times B_{R+1}(0)$, which equals $\rho_{m,\tau_m}(\mu_{k+1})u_{k+1}$ for some $u_{k+1}\in\widetilde\Psi_m(C)$ and $\mu_{k+1}\in F_1^*$ because $\rho_m(\mu_{k+1})(H_1)\cap H_2\neq\emptyset$. At $k=N$, we have $\rho_{m,\tau_m}(\mu_1\cdots\mu_N)^{-1}\rho_{m,\tau_m}(\gamma)\widetilde\Psi_m(y)=u_N\in\widetilde\Psi_m(C)\subset\R\times B_{R+1}(0)$, so $(\mu_1\cdots\mu_N)^{-1}\gamma\in F_1^*$ and $\gamma$ belongs to the fixed finite set $F_0:=(F_1^*)^{N+1}$ independent of $m$. Moreover, for large $m$, $d_{P_m}(\Psi_m(p),\Psi_m(q))\le\tilde d_{P_m}(\widetilde\Psi_m(x),\widetilde\Psi_m(y))\to\tilde d_S(x,y)\le D_0<2D_0$, so the minimizing $\gamma$ always lies in $F_0$. On the compact set $C\times C\times F_0$, Step~4 gives uniform convergence $\tilde d_{P_m}(\widetilde\Psi_m(x),\rho_{m,\tau_m}(\gamma)\widetilde\Psi_m(y))\to\tilde d_S(x,\rho_{*,\tau_*}(\gamma)y)$, hence $d_{P_m}\circ(\Psi_m\times\Psi_m)\to d_S$ uniformly on $S_g\times S_g$.

Finally, let $\iota_m\colon(S_g,d_m)\to(S_g,d_{P_m})$ be the marked isometries (isotopic to $\id_{S_g}$), and set $\kappa_m:=\Psi_m^{-1}\circ\iota_m\colon S_g\to S_g$. Then $\kappa_m$ is isotopic to $\id_{S_g}$ and $|d_S(\kappa_m(p),\kappa_m(q))-d_m(p,q)|\le\|d_{P_m}\circ(\Psi_m\times\Psi_m)-d_S\|_\infty\to 0$. By Arzel\`a--Ascoli, $(\kappa_m)$ and $(\kappa_m^{-1})$ subconverge uniformly to a homeomorphism $\kappa\colon(S_g,d)\to(S_g,d_S)$ that is an isometry and homotopic, hence isotopic by Baer--Epstein~\cite{FM12}, to $\id_{S_g}$. Thus $S$ is marked isometric to $(S_g,d)$, and Lemma~\ref{lem:cont-stau} gives $L_{d_m}(h_m)=M(P_m)\to M(S)$.
\end{proof}

\begin{corollary}\label{cor:existence}
Let $g\ge 2$.
\begin{enumerate}[label=(\arabic*)]
\item Given $h\in\Teich(S_g)$ and any $\CAT(0)$ metric $d$ on $S_g$, there exist $[\tau]\in H^1(\rho_h)$ and a future-convex spacelike Cauchy surface $S\subset\Omega^+(\rho_h,\tau)$ marked isometric to $(S_g,d)$.
\item Given any two $\CAT(0)$ metrics $d_+,d_-$ on $S_g$, there exist $(h_*,[\tau_*])\in T\Teich(S_g)$ and future- and past-convex spacelike Cauchy surfaces $S_\pm\subset\Omega^\pm(\rho_{h_*},\tau_*)$ marked isometric to $(S_g,d_\pm)$, respectively.
\end{enumerate}
\end{corollary}

\begin{proof}
For (1), choose polyhedral $\CAT(0)$ metrics $d_m\to d$ uniformly on $S_g\times S_g$~\cite{AZ67} (see~\cite[Corollary~2.21]{FS19}), and apply Proposition~\ref{prop:compact} to the constant sequence $h_m=h$.

For (2), choose polyhedral $\CAT(0)$ approximations $d_{+,m}\to d_+$ and $d_{-,m}\to d_-$ uniformly, and let $(h_m,[\tau_m])$ be the paired realizations from~\cite[Theorem~$\mathrm{II}'$]{FP25}, where $h_m$ is the unique minimizer of $L_{d_{+,m}}+L_{d_{-,m}}$ on $\Teich(S_g)$. Fixing a basepoint $h_0\in\Teich(S_g)$, Step~1 of Proposition~\ref{prop:compact} gives $L_{d_{+,m}}(h_0)+L_{d_{-,m}}(h_0)\le M_1<\infty$, so $L_{d_{+,m}}(h_m)+L_{d_{-,m}}(h_m)\le M_1$. By Theorem~\ref{thm:collar} and Lemma~\ref{lem:length-conv} below, $(h_m)$ stays in a compact subset $K\subset\Teich(S_g)$. Passing to a subsequence $h_m\to h_*\in K$ and applying Proposition~\ref{prop:compact} to $P_{+,m}\subset\Omega^+(\rho_{h_m},\tau_m)$ and $-P_{-,m}\subset\Omega^+(\rho_{h_m},-\tau_m)$, we obtain $[\tau_*]\in H^1(\rho_{h_*})$ and convex Cauchy surfaces $S_\pm\subset\Omega^\pm(\rho_{h_*},\tau_*)$ marked isometric to $(S_g,d_\pm)$.
\end{proof}
\section{Uniform properness and strict Weil--Petersson convexity of \texorpdfstring{$L_d$}{L\_d}}\label{sec:wp}

\subsection{Collar duality and uniform properness on \texorpdfstring{$\Teich(S_g)$}{T(S\_g)}}\label{sec:wp-collar}
For any polyhedral $\CAT(0)$ metric $d$ on $S_g$ ($g\ge 2$) and $h\in\Teich(S_g)$, let $L_d(h)=M(P(h,d))$ denote the total mean curvature~\eqref{eq:M-poly} of the polyhedral realization $P(h,d)$ from~\cite[Theorem~$\mathrm{I}'$]{FP25}.

\begin{theorem}\label{thm:collar}
For every polyhedral $\CAT(0)$ metric $d$ on $S_g$ ($g\ge 2$), every $h\in\Teich(S_g)$, and every homotopically nontrivial simple closed curve $\gamma$ on $S_g$ (represented by its $h$-geodesic of length $\ell_h(\gamma)$),
\begin{equation}\label{eq:collar-lb}
L_d(h)\ge 2\arcsinh\biggl(\frac{1}{\sinh(\ell_h(\gamma)/2)}\biggr)\,\ell_d(\gamma).
\end{equation}
In particular, taking $\gamma$ to be a systole of $(S_g,h)$,
\begin{equation}\label{eq:collar-sys}
L_d(h)\ge 2\arcsinh\biggl(\frac{1}{\sinh(\sys(h)/2)}\biggr)\,\sys(d)
\ge 2\arcsinh\biggl(\frac{1}{2\sqrt{g(g-1)}}\biggr)\,\sys(d)>0.
\end{equation}
Moreover, $L_d$ is proper on $\Teich(S_g)$.
\end{theorem}

\begin{proof}
Let $(G,w)$ be the balanced geodesic cellulation of $(S_g,h)$ dual to $d$, so $L_d(h)=\sum_{e\in E(G)} w_e\ell_h(e)$. By the Collar Lemma~\cite[Theorem~4.1.1]{Bus92}, the open collar $C(\gamma)=\{x\in S_g:d_h(x,\gamma)<w_\gamma\}$ of half-width $w_\gamma:=\arcsinh(1/\sinh(\ell_h(\gamma)/2))$ is embedded and isometric to $(-w_\gamma,w_\gamma)\times(\R/\ell_h(\gamma)\Z)$ with metric $dr^2+\cosh^2(r)\,ds^2$. Let $\gamma_r:=\{r\}\times(\R/\ell_h(\gamma)\Z)$ denote the equidistant curve at signed distance $r\in(-w_\gamma,w_\gamma)$.

For each geodesic edge $e\in E(G)$, either $e\subset\gamma_0$, in which case $r(e)=\{0\}$ has measure $0$, or $r|_e$ is real-analytic and non-constant on each connected component of $e\cap C(\gamma)$ because $\gamma_r$ has geodesic curvature $|\tanh r|>0$ for $r\neq 0$; in the second case $r|_e$ has finitely many critical values. Adjoining the finite set $\{r(v):v\in V(G)\cap C(\gamma)\}$, we obtain a finite exceptional set $E_\exc\subset(-w_\gamma,w_\gamma)$ such that for every $r\in(-w_\gamma,w_\gamma)\setminus E_\exc$, the curve $\gamma_r$ avoids $V(G)$ and intersects every edge of $G$ transversely at finitely many cyclic points $p_1\in e_1,\dots,p_m\in e_m$.

Lift $\gamma_r$ to a path $\tilde\gamma_r\colon[0,1]\to\Hy^2$ from a point $\tilde q$ in a lifted face $\widetilde F_0$ of $\widetilde G$ to $\rho(\gamma)\tilde q\in\rho(\gamma)\widetilde F_0$, where $\gamma\in\Gamma$ represents the free homotopy class $[\gamma]$. By Gauss-map duality~\cite[\S\S1.1, 4.2.1, 4.3.2]{FP25}, each lifted face $\widetilde F_j$ of $\widetilde G$ equals $G_{\widetilde P}(\tilde v_j)$ for a unique vertex $\tilde v_j$ of $\widetilde P=\varphi(\widetilde S)$. Consecutive faces $\widetilde F_{j-1},\widetilde F_j$ across $\tilde e_j$ correspond to vertices $\tilde v_{j-1},\tilde v_j$ joined by the dual geodesic edge $\tilde e_j^*$ of $\tilde d$-length $w_{e_j}$, and $G_{\widetilde P}(\gamma\tilde v_0)=\rho(\gamma)\widetilde F_0$ implies $\tilde v_m=\gamma\tilde v_0$. Hence $\tilde e_1^*\cup\dots\cup\tilde e_m^*$ joins $\tilde v_0$ to $\gamma\tilde v_0$ in $(\widetilde S,\tilde d)$, so its projection $e_1^*\cup\dots\cup e_m^*$ is a closed curve on $(S_g,d)$ in the free homotopy class $[\gamma]$. Consequently $\sum_{j=1}^m w_{e_j}\ge\ell_d(\gamma)$.

Since $|dr/ds_e|=|\sin\theta_e|\le 1$ along each geodesic edge $e$, we have $ds_e\ge|dr|$. The one-dimensional coarea formula on $C(\gamma)$ gives
\begin{align*}
L_d(h)=\sum_{e\in E(G)} w_e\ell_h(e) &\ge \sum_{e\in E(G)} w_e\ell_h(e\cap C(\gamma))
\ge \sum_{e\in E(G)} w_e\int_{-w_\gamma}^{w_\gamma}\#(e\cap\gamma_r)\,dr \\
&= \int_{(-w_\gamma,w_\gamma)\setminus E_\exc}\biggl(\sum_{p\in\gamma_r\cap G} w_{e(p)}\biggr)\,dr
\ge \int_{-w_\gamma}^{w_\gamma}\ell_d(\gamma)\,dr = 2w_\gamma\ell_d(\gamma),
\end{align*}
which proves~\eqref{eq:collar-lb}. For a systole $\gamma$ of $(S_g,h)$, an embedded hyperbolic disk of radius $\sys(h)/2$ satisfies $\Area_h(B_{\sys(h)/2})=4\pi\sinh^2(\sys(h)/4)\le 4\pi(g-1)$, so $\sinh(\sys(h)/4)\le\sqrt{g-1}$, $\cosh(\sys(h)/4)\le\sqrt{g}$, and $\sinh(\sys(h)/2)\le 2\sqrt{g(g-1)}$. Inequality~\eqref{eq:collar-sys} then follows from~\eqref{eq:collar-lb}.

To verify properness, let $h_k\to\partial\Teich(S_g)$. If $\sys(h_k)\to 0$ along a subsequence, then~\eqref{eq:collar-sys} implies $L_d(h_k)\to+\infty$. Assume instead that $\sys(h_k)\ge\delta_0>0$ for all $k$. By Bers's theorem~\cite[Theorem~5.1.2]{Bus92}, each $(S_g,h_k)$ admits a pants decomposition $\{\alpha_1^{(k)},\dots,\alpha_{3g-3}^{(k)}\}$ with $\ell_{h_k}(\alpha_j^{(k)})\le B_g$, together with transverse simple closed geodesics $\{\beta_1^{(k)},\dots,\beta_{3g-3}^{(k)}\}$ (each intersecting $\alpha_j^{(k)}$ minimally and disjoint from $\alpha_i^{(k)}$ for $i\neq j$) satisfying $\ell_{h_k}(\beta_j^{(k)})\le B'(g,\delta_0)$. Every curve $\gamma$ in this $6g-6$ marking has collar half-width at least $W_0(g,\delta_0):=\arcsinh(1/\sinh(\max(B_g,B')/2))>0$. If $\max_j(\ell_d(\alpha_j^{(k)}),\ell_d(\beta_j^{(k)}))\le M$ along a subsequence, then by proper discontinuity of $\Gamma$ on $(\widetilde S,\tilde d)$ there are only finitely many free homotopy classes of $d$-length at most $M$. Passing to a further subsequence makes all $6g-6$ marking classes constant; in Fenchel--Nielsen coordinates, cuff lengths in $[\delta_0,B_g]$ and transverse lengths at most $B'$ bound all twist parameters, so $(h_k)$ remains in a compact subset of $\Teich(S_g)$, contradicting $h_k\to\partial\Teich(S_g)$. Hence $\max_j(\ell_d(\alpha_j^{(k)}),\ell_d(\beta_j^{(k)}))\to+\infty$, and~\eqref{eq:collar-lb} implies $L_d(h_k)\to+\infty$.
\end{proof}

\begin{lemma}\label{lem:length-conv}
Suppose $d_m\to d$ uniformly on $S_g\times S_g$, where $d_m$ and $d$ are $\CAT(0)$ metrics on $S_g$. For every $m$ with $\eps:=\|d_m-d\|_\infty\le\sys(d)/40$ and every homotopically nontrivial closed curve $\gamma$ on $S_g$,
\[
\ell_d(\gamma)\le\Bigl(1+\frac{40\eps}{\sys(d)}\Bigr)\ell_{d_m}(\gamma)\le 2\ell_{d_m}(\gamma).
\]
Moreover, $\ell_{d_m}(\gamma)/\ell_d(\gamma)\to 1$ uniformly over all nontrivial free homotopy classes $[\gamma]$, and $\sys(d_m)\to\sys(d)>0$. Consequently, if the metrics $d_m$ are polyhedral and $\sup_m L_{d_m}(h_m)<\infty$, then $(h_m)$ is precompact in $\Teich(S_g)$.
\end{lemma}

\begin{proof}
Set $r:=\sys(d)/10$ and assume $\eps:=\|d_m-d\|_\infty\le r/4=\sys(d)/40$. Let $\gamma_m$ be any $d_m$-geodesic loop of length $L:=\ell_{d_m}(\gamma)$ based at $p_0\in\gamma_m$. We claim $L\ge r/2$: if $L<r/2$, then every $x\in\gamma_m$ satisfies $d_m(p_0,x)\le L/2<r/4$, so $d(p_0,x)\le d_m(p_0,x)+\eps<r/2<\sys(d)/2$. Thus $\gamma_m$ lies inside the contractible $d$-ball $B_{\sys(d)/2}(p_0)$, contradicting nontriviality of $[\gamma]$. Hence $\sys(d_m)\ge r/2$.

For any nontrivial $[\gamma]$, we have $L\ge r/2$; subdivide $\gamma_m$ into $N:=\lceil 2L/r\rceil$ equal subarcs $c_0,\dots,c_{N-1}$ of $d_m$-length $s:=L/N\in(r/4,r/2]$ with endpoints $p_0,\dots,p_N=p_0$. For each $k$, let $\sigma_k$ be the unique short $d$-geodesic from $p_k$ to $p_{k+1}$. Every point $x\in c_k$ satisfies $d(p_k,x)\le s+\eps\le 3r/4<\sys(d)/2$, and $d(p_k,p_{k+1})\le s+\eps\le 3r/4<\sys(d)/2$, so $c_k\cup\sigma_k$ lies inside the contractible $d$-ball $B_{\sys(d)/2}(p_k)$ on the $\CAT(0)$ surface $(S_g,d)$. Thus $c_k$ is homotopic rel endpoints to $\sigma_k$, and $\sigma_0*\dots*\sigma_{N-1}$ represents the free homotopy class $[\gamma]$. Since $s>r/4$,
\[
d(p_k,p_{k+1})\le s+\eps=\Bigl(1+\frac{\eps}{s}\Bigr)s\le\Bigl(1+\frac{4\eps}{r}\Bigr)s=\Bigl(1+\frac{40\eps}{\sys(d)}\Bigr)s\le 2s.
\]
Summation over $k=0,\dots,N-1$ yields $\ell_d(\gamma)\le(1+40\eps/\sys(d))\ell_{d_m}(\gamma)\le 2\ell_{d_m}(\gamma)$. Taking the infimum over nontrivial $[\gamma]$ shows $\liminf_m\sys(d_m)\ge\sys(d)$, so $\sys(d_m)\ge\sys(d)/2$ for all large $m$. By symmetry between $d$ and $d_m$, using $r_m:=\sys(d_m)/10\ge\sys(d)/20$ (for $\eps\le\sys(d)/80$), we obtain $\ell_{d_m}(\gamma)\le(1+80\eps/\sys(d))\ell_d(\gamma)$; this shows uniform ratio convergence $\ell_{d_m}(\gamma)/\ell_d(\gamma)\to 1$ and $\sys(d_m)\to\sys(d)>0$. Substituting $\ell_{d_m}(\gamma)\ge\frac{1}{2}\ell_d(\gamma)$ into~\eqref{eq:collar-lb} runs both properness branches of Theorem~\ref{thm:collar} uniformly in $m$, so $\sup_m L_{d_m}(h_m)<\infty$ keeps $(h_m)$ in a compact subset of $\Teich(S_g)$.
\end{proof}

\subsection{Strict Weil--Petersson convexity from the Green's kernel}\label{sec:wp-convex}
Let $h(t)$ be a Weil--Petersson geodesic in $\Teich(S_g)$ with $h(0)=h$ and nonzero tangent symmetric traceless Codazzi tensor $b=h'(0)$, where $\|b\|^2:=\tr_h(bb)$ and $\|b\|_\WP^2=\frac{1}{2}\int_{S_g}\|b\|^2\,dA_h$~\cite[eq.~(28)]{FP25}.

\begin{lemma}\label{lem:bochner-green}
Let $h\in\Teich(S_g)$ ($g\ge 2$) and let $b$ be a symmetric traceless Codazzi tensor on $(S_g,h)$.
\begin{enumerate}[label=(\arabic*)]
\item The function $\|b\|^2$ belongs to $C^\infty(S_g)$ and satisfies, at every point of $S_g$,
\begin{equation}\label{eq:bochner}
(\Delta_h+4)\|b\|^2=4|\nabla_h\|b\||^2\ge 0, \qquad \int_{S_g}\Delta_h\|b\|^2\,dA_h=0.
\end{equation}
\item Define $G_{\Hy^2}(r):=\frac{1}{2\pi}Q_1(\cosh r)=\frac{1}{2\pi}\bigl(\frac{\cosh r}{2}\ln\frac{\cosh r+1}{\cosh r-1}-1\bigr)$ for $r>0$. Then $G_{\Hy^2}(r)>0$ is strictly decreasing, $G_{\Hy^2}(r)\le(6\pi\sinh^2 r)^{-1}=O(e^{-2r})$, and the Poincar\'e series
\[
G_h(x,y):=\sum_{\gamma\in\Gamma} G_{\Hy^2}\bigl(d_{\Hy^2}(\tilde x,\rho_h(\gamma)\tilde y)\bigr)
\]
converges in $C^\infty$ off the diagonal $\{x=y\}$, is the Green's kernel of $-\Delta_h+2$ on $(S_g,h)$, and satisfies
\begin{equation}\label{eq:green-lb}
c_\Gr(h):=\min_{x,y\in S_g} G_h(x,y)\ge G_{\Hy^2}\bigl(\diam(S_g,h)\bigr)>0.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), work in local isothermal coordinates $z=x+iy$ with $h=\chi(z)(dx^2+dy^2)$, where $\Delta_h=\chi^{-1}(\partial_x^2+\partial_y^2)=4\chi^{-1}\partial_z\partial_{\bar z}$ and $K_h=-\frac{1}{2}\Delta_h\log\chi=-1$, so $\Delta_h\log\chi=2$. The symmetric traceless divergence-free tensor $b$ corresponds to the holomorphic quadratic differential $Q=q(z)\,dz^2$ with $q=b_{11}-ib_{12}$ ($b=\operatorname{Re}Q$), and $\|b\|^2=2|q(z)|^2/\chi(z)^2$~\cite[\S4.3.3]{FP25}. Since $|q|^2$ and $\chi>0$ are smooth, we have $\|b\|^2\in C^\infty(S_g)$, and the divergence theorem on the closed surface $S_g$ implies $\int_{S_g}\Delta_h\|b\|^2\,dA_h=0$. Away from the finite zero set $Z(q)$ of $q$, we have $\Delta_h\log|q|^2=0$, so $\Delta_h\log\|b\|^2=-2\Delta_h\log\chi=-4$. For $u:=\|b\|^2>0$,
\[
\Delta_h u+4u=u(\Delta_h\log u+4)+\frac{|\nabla_h u|^2}{u}=\frac{|2\sqrt{u}\,\nabla_h\sqrt{u}|^2}{u}=4|\nabla_h\|b\||^2\ge 0.
\]
At a zero $z_0$ of $q$ of order $k\ge 1$, writing $q(z)=(z-z_0)^k g(z)$ with $g(z_0)\neq 0$, we have $|\nabla_h\|b\||^2=O(|z-z_0|^{2k-2})$, which extends continuously across $z_0$ to $2|g(z_0)|^2/\chi(z_0)^3>0$ if $k=1$ and to $0$ if $k\ge 2$. Since $(\Delta_h+4)\|b\|^2\in C^\infty(S_g)$, equality in~\eqref{eq:bochner} extends by continuity to every point of $S_g$.

For (2), set $u=\cosh r>1$. Direct differentiation of $Q_1(u)=\frac{u}{2}\ln\frac{u+1}{u-1}-1$ gives $Q_1'(u)=\frac{1}{2}\ln\frac{u+1}{u-1}-\frac{u}{u^2-1}$ and $Q_1''(u)=\frac{2}{(u^2-1)^2}$, so $(u^2-1)Q_1''+2uQ_1'-2Q_1=0$. Equivalently, $(-\Delta_{\Hy^2}+2)G_{\Hy^2}(r)=0$ for $r>0$. From the series $\ln\frac{u+1}{u-1}=2\sum_{j=0}^\infty\frac{u^{-(2j+1)}}{2j+1}$, it follows that $Q_1(u)=\sum_{k=1}^\infty\frac{u^{-2k}}{2k+1}>0$ is strictly decreasing in $u$ and satisfies
\[
0<Q_1(u)\le\frac{1}{3}\sum_{k=1}^\infty u^{-2k}=\frac{1}{3(u^2-1)}=\frac{1}{3\sinh^2 r}.
\]
As $r\to 0^+$, we have $G_{\Hy^2}(r)=-\frac{1}{2\pi}\ln r+O(1)$ and $-\int_{\partial B_\eps}\partial_r G_{\Hy^2}(\eps)\,d\Haus^1_h=2\pi\sinh(\eps)((2\pi\eps)^{-1}+O(\eps\ln\eps^{-1}))\to 1$, so $(-\Delta_{\Hy^2}+2)G_{\Hy^2}(d_{\Hy^2}(\cdot,\tilde y))=\delta_{\tilde y}$ in $\mathcal{D}'(\Hy^2)$.

For the cocompact Fuchsian group $\rho_h(\Gamma)$ with injectivity radius $r_0:=\sys(h)/2>0$, disjoint balls $B_{r_0}(\rho_h(\gamma)\tilde y)$ bound the annulus orbit count
\[
N_k:=\#\{\gamma\in\Gamma:k\le d_{\Hy^2}(\tilde x,\rho_h(\gamma)\tilde y)<k+1\}\le\frac{\Area(B_{k+1+r_0})}{\Area(B_{r_0})}\le C(r_0)e^k.
\]
Since $G_{\Hy^2}(k)\le C'e^{-2k}$, the series $\sum_{k\ge 1} N_k G_{\Hy^2}(k)\le C''\sum e^{-k}$ converges, so the Poincar\'e series converges uniformly on compact subsets of $\{x\neq y\}$. Standard elliptic estimates for $-\Delta_h+2$ give $C^\infty$ convergence off the diagonal, showing that $G_h$ is the unique Green's kernel of $-\Delta_h+2$ on $(S_g,h)$. Choosing lifts $\tilde x,\tilde y$ realizing $d_{\Hy^2}(\tilde x,\tilde y)=d_h(x,y)\le\diam(S_g,h)$ and keeping only the positive $\gamma=1$ term, we obtain~\eqref{eq:green-lb}.
\end{proof}

\begin{theorem}\label{thm:wp-convex}
For every polyhedral $\CAT(0)$ metric $d$ on $S_g$ ($g\ge 2$) and every Weil--Petersson geodesic $h(t)$ with $h(0)=h$ and $h'(0)=b\neq 0$,
\begin{align}
L_d''(0) &\ge \frac{4}{3}C+\frac{1}{3}c_\Gr(h)\,L_d(h)\,\|b\|_\WP^2 \nonumber \\
&\ge \frac{2}{3}c_\Gr(h)\arcsinh\biggl(\frac{1}{\sinh(\sys(h)/2)}\biggr)\sys(d)\,\|b\|_\WP^2 \label{eq:wp-conv} \\
&\ge \frac{2}{3}c_\Gr(h)\arcsinh\biggl(\frac{1}{2\sqrt{g(g-1)}}\biggr)\sys(d)\,\|b\|_\WP^2>0, \nonumber
\end{align}
where $C\ge 0$ is the non-negative functional in~\cite[eq.~(60)]{FP25}. The positive coefficient depends only on $h\in\Teich(S_g)$ and $\sys(d)$.
\end{theorem}

\begin{proof}
Define the surplus $\psi:=(-\Delta_h+2)^{-1}\|b\|^2-\frac{1}{6}\|b\|^2\in C^\infty(S_g)$. By Lemma~\ref{lem:bochner-green}(1),
\[
(-\Delta_h+2)\psi=\|b\|^2-\frac{1}{6}(-\Delta_h+2)\|b\|^2=\frac{1}{6}(\Delta_h+4)\|b\|^2=\frac{2}{3}|\nabla_h\|b\||^2\ge 0,
\]
with total integral
\[
\int_{S_g}\frac{1}{6}(\Delta_h+4)\|b\|^2\,dA_h=\frac{2}{3}\int_{S_g}\|b\|^2\,dA_h=\frac{4}{3}\|b\|_\WP^2.
\]
By Lemma~\ref{lem:bochner-green}(2), at every point $x\in S_g$,
\[
\psi(x)=\int_{S_g} G_h(x,y)\,\frac{1}{6}(\Delta_h+4)\|b\|^2(y)\,dA_h(y)\ge\frac{4}{3}c_\Gr(h)\|b\|_\WP^2.
\]
This sharpens Wolf's pointwise bound~\cite[eq.~(42)]{FP25}:
\begin{align*}
-\frac{1}{4}(\Delta_h-2)^{-1}\|b\|^2(x)
&=\frac{1}{4}(-\Delta_h+2)^{-1}\|b\|^2(x) \\
&=\frac{1}{24}\|b\|^2(x)+\frac{1}{4}\psi(x)
\ge\frac{1}{24}\|b\|^2(x)+\frac{1}{3}c_\Gr(h)\|b\|_\WP^2.
\end{align*}
Following~\cite[Proposition~4.24]{FP25}, we write $L_d''(0)=X-Y$ with $X=\sum_{e\in E_0}w_e\ell_e X_e$, where $X_e=\int_0^1(-\frac{1}{4}(\Delta_h-2)^{-1}\|b\|^2+\beta^2)\,ds$ by~\cite[eq.~(41)]{FP25} and $\|b\|^2=8\alpha^2+8\beta^2$ by~\cite[eq.~(40)]{FP25}, and set $A:=\sum_{e\in E_0}w_e\ell_e\int_0^1\alpha^2\,ds$ and $B:=\sum_{e\in E_0}w_e\ell_e\int_0^1\beta^2\,ds$. Substituting the sharpened bound above into $X_e$ and summing over visible edges $e\in E_0$ with weights $w_e\ell_e$ ($\sum_{e\in E_0}w_e\ell_e=L_d(h)$), we find
\[
X\ge\frac{1}{3}A+\frac{4}{3}B+\frac{1}{3}c_\Gr(h)\,L_d(h)\,\|b\|_\WP^2.
\]
Together with~\cite[eqs.~(58) and~(61)]{FP25} (inside~\cite[Proposition~4.24]{FP25}), which state $-Y\ge-\frac{1}{3}A-\frac{4}{3}B+\frac{4}{3}C$ for every balanced cellulation, this yields $L_d''(0)=X-Y\ge\frac{4}{3}C+\frac{1}{3}c_\Gr(h)L_d(h)\|b\|_\WP^2$. Equation~\eqref{eq:collar-sys} from Theorem~\ref{thm:collar} then implies~\eqref{eq:wp-conv}.
\end{proof}

\subsection{Reduction of Theorem~\ref{thm:main2} to Theorem~\ref{thm:main1}}\label{sec:wp-reduction}
Assuming Theorem~\ref{thm:main1}, the uniform estimates of Theorems~\ref{thm:collar} and~\ref{thm:wp-convex} pass to arbitrary $\CAT(0)$ metrics and determine the paired holonomy uniquely.

\begin{proposition}\label{prop:reduction}
Theorem~\ref{thm:main1} implies Theorem~\ref{thm:main2}.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:main1}, for any $\CAT(0)$ metric $d$ on $S_g$ and every $h\in\Teich(S_g)$, there exist a unique cohomology class $X_d(h)\in H^1(\rho_h)\cong T_h\Teich(S_g)$ and a unique convex Cauchy surface $S(h,d)\subset\Omega^+(\rho_h,X_d(h))$ marked isometric to $(S_g,d)$. Set $L_d(h):=M(S(h,d))$, and choose a sequence of polyhedral $\CAT(0)$ metrics $d_m\to d$ uniformly on $S_g\times S_g$~\cite[Corollary~2.21]{FS19}.

\emph{Step 1: Continuity and compact uniform convergence of $(X_d,L_d)$.}
Fix a compact subset $K\subset\Teich(S_g)$. For any sequence $h_m\in K$ converging to $h_*\in K$, Proposition~\ref{prop:compact} shows that every subsequence of $(X_{d_m}(h_m),P_m)$ has a further subsequence converging to a realization $(\tau_*,S_*)$ of $(h_*,d)$ with $L_{d_m}(h_m)=M(P_m)\to M(S_*)$. By Theorem~\ref{thm:main1}, $\tau_*=X_d(h_*)$ and $S_*=S(h_*,d)$, so $M(S_*)=L_d(h_*)$. Hence $(X_{d_m}(h_m),L_{d_m}(h_m))\to(X_d(h_*),L_d(h_*))$ whenever $h_m\to h_*$ in $K$; taking $h_m\equiv h$, we have pointwise convergence $X_{d_m}(h)\to X_d(h)$ and $L_{d_m}(h)\to L_d(h)$.

Fix any background metric $\dist$ on $T\Teich(S_g)\times\R$ over $K$. Continuous convergence implies both continuity of $(X_d,L_d)$ and uniform convergence on $K$. Given $h_k\to h_*$ in $K$, choose $m_k\uparrow\infty$ with $\dist((X_{d_{m_k}}(h_k),L_{d_{m_k}}(h_k)),(X_d(h_k),L_d(h_k)))<1/k$ by pointwise convergence; continuous convergence along the subsequence $(d_{m_k})$ gives $(X_{d_{m_k}}(h_k),L_{d_{m_k}}(h_k))\to(X_d(h_*),L_d(h_*))$, so $(X_d(h_k),L_d(h_k))\to(X_d(h_*),L_d(h_*))$. Moreover, if $(X_{d_m},L_{d_m})$ failed to converge uniformly on $K$, there would be $\eps>0$ and a subsequence $h_{m_k}\to h_*\in K$ with $\dist((X_{d_{m_k}}(h_{m_k}),L_{d_{m_k}}(h_{m_k})),(X_d(h_{m_k}),L_d(h_{m_k})))\ge\eps$, contradicting convergence of both pairs to $(X_d(h_*),L_d(h_*))$.

\emph{Step 2: Regularity and convexity of $L_d$.}
By~\cite[Proposition~4.20]{FP25}, we have $dL_{d_m}=-\omega_\WP(\cdot,X_{d_m})$ on $\Teich(S_g)$. Since $L_{d_m}\to L_d$ and $dL_{d_m}\to-\omega_\WP(\cdot,X_d)$ uniformly on compact subsets, $L_d\in C^1(\Teich(S_g))$ with $dL_d=-\omega_\WP(\cdot,X_d)$, i.e., $\nabla^\WP_\symp L_d=-X_d$. Let $m\to\infty$ in~\eqref{eq:collar-lb}; since $L_{d_m}(h)\to L_d(h)$ and $\ell_{d_m}(\gamma)\to\ell_d(\gamma)$ (Lemma~\ref{lem:length-conv}), it follows that $L_d(h)\ge 2\arcsinh(1/\sinh(\ell_h(\gamma)/2))\,\ell_d(\gamma)$ for every homotopically nontrivial simple closed curve $\gamma$, so $L_d$ is proper on $\Teich(S_g)$ by the proof of Theorem~\ref{thm:collar}.

By Wolpert~\cite{Wol87}, any two points $h_1,h_2\in\Teich(S_g)$ are joined by a unique unit-speed Weil--Petersson geodesic $h\colon[0,T]\to\Teich(S_g)$ ($\|h'(t)\|_\WP=1$). On the compact segment $h([0,T])$, Theorem~\ref{thm:wp-convex} and~\eqref{eq:green-lb} give $(L_{d_m}\circ h)''(t)\ge\lambda_m:=\frac{1}{3}\min_{t\in[0,T]}\bigl(G_{\Hy^2}(\diam(S_g,h(t)))\,L_{d_m}(h(t))\bigr)$, so $t\mapsto L_{d_m}(h(t))-\frac{1}{2}\lambda_m t^2$ is convex on $[0,T]$. Since $t\mapsto G_{\Hy^2}(\diam(S_g,h(t)))$ is continuous and positive on $[0,T]$ and $L_{d_m}\circ h\to L_d\circ h$ uniformly, we have $\lambda_m\to\lambda_*:=\frac{1}{3}\min_{t\in[0,T]}\bigl(G_{\Hy^2}(\diam(S_g,h(t)))\,L_d(h(t))\bigr)>0$, and hence the uniform limit $t\mapsto L_d(h(t))-\frac{1}{2}\lambda_* t^2$ is convex on $[0,T]$.

\emph{Step 3: Unique paired solution $(h_*,[\tau_*])$.}
The antipodal time-reversal $-I\colon\R^{2,1}\to\R^{2,1}$ preserves the orientation of $S_g$ (since $\det(-I|_{\R^2})=+1$) and satisfies $-(\rho(\gamma)x+\tau(\gamma))=\rho(\gamma)(-x)+(-\tau(\gamma))$, so $-\Omega^-(\rho_h,\tau)=\Omega^+(\rho_h,-\tau)$. Thus a pair $(h,[\tau])$ admits convex Cauchy surfaces $S_\pm\subset\Omega^\pm(\rho_h,\tau)$ marked isometric to $(d_+,d_-)$ if and only if $[\tau]=X_{d_+}(h)$ and $[-\tau]=X_{d_-}(h)$. Equivalently, $X_{d_+}(h)+X_{d_-}(h)=0$, or $d(L_{d_+}+L_{d_-})(h)=0$. Since $F:=L_{d_+}+L_{d_-}$ is $C^1$ and proper on $\Teich(S_g)$, it attains a global minimum $h_*\in\Teich(S_g)$ where $dF(h_*)=0$. If $h_1\neq h_2$ were two critical points joined by a unit-speed Weil--Petersson geodesic $h\colon[0,T]\to\Teich(S_g)$ ($T>0$), then $g(t):=F(h(t))$ would be $C^1$ with $g'(0)=g'(T)=0$ and $g(t)-\frac{1}{2}\lambda t^2$ convex for some $\lambda>0$, so $g'(t)-\lambda t$ would be non-decreasing and $-\lambda T=g'(T)-\lambda T\ge g'(0)=0$, a contradiction. Therefore $h_*$ is unique, $[\tau_*]=X_{d_+}(h_*)=-X_{d_-}(h_*)$ is unique, and by Theorem~\ref{thm:main1} the Cauchy surfaces $S_+\subset\Omega^+(\rho_{h_*},\tau_*)$ and $S_-\subset\Omega^-(\rho_{h_*},\tau_*)$ are unique up to marked ambient isometry.
\end{proof}
\section{The Minkowski BV divergence identity}\label{sec:bv}

Throughout Sections~\ref{sec:bv} and~\ref{sec:uniqueness}, let $S_1\subset\Omega^+(\rho,\tau_1)$ and $S_2\subset\Omega^+(\rho,\tau_2)$ be two $\CAT(0)$ future-convex spacelike Cauchy surfaces with the same linear holonomy $\rho\colon\Gamma\to\SO_0(2,1)$ (with arbitrary cocycles $\tau_1,\tau_2\in Z^1(\rho)$) and the same marked induced $\CAT(0)$ metric $(S_g,d)$. Let $\varphi_1,\varphi_2\colon(\widetilde S,\tilde d)\to\R^{2,1}$ denote the marked $\rho_{\tau_i}$-equivariant isometric embeddings ($\varphi_i(\gamma x)=\rho(\gamma)\varphi_i(x)+\tau_i(\gamma)$) and $G_1,G_2\colon\widetilde S\rightrightarrows\Hy^2$ their multi-valued Gauss maps.

\subsection{The BV \texorpdfstring{$1$}{1}-current and vanishing total mass}\label{sec:bv-current}
At $\Haus^2_d$-almost every $x\in\widetilde S$, where $\varphi_1,\varphi_2$ and $G_1,G_2$ are single-valued and differentiable, define the $L^\infty$ $1$-forms
\begin{equation}\label{eq:omega-def}
\omega_{12}(v):=-\langle d\varphi_1(v),G_2(x)\rangle_{2,1},
\qquad
\omega_{21}(v):=-\langle d\varphi_2(v),G_1(x)\rangle_{2,1}.
\end{equation}
Since each translation $\tau_i(\gamma)$ is constant on $\widetilde S$, we have $d\varphi_i(\gamma_*v)=\rho(\gamma)d\varphi_i(v)$ and $G_j(\gamma x)=\rho(\gamma)G_j(x)$. The cocycles $\tau_1,\tau_2$ therefore cancel under differentiation, and both $\omega_{12}$ and $\omega_{21}$ are $\Gamma$-invariant on $S_g$.

Work in a local chart $D\subset\R^2$ of $\widetilde S_1$ given by horizontal projection ($\varphi_1(x_1,x_2)=(f_1(x_1,x_2),x_1,x_2)$ with $f_1$ convex and $\|\partial f_1\|\le 1-\eps_0<1$ on $D$) and $E\subset\R^2$ for $\widetilde S_2$ ($\varphi_2(y_1,y_2)=(f_2(y_1,y_2),y_1,y_2)$ with $f_2$ convex and $\|\partial f_2\|\le 1-\eps_0<1$ on $E$). The transition map $\psi:=(\pi_2\circ\varphi_2)\circ(\pi_1\circ\varphi_1)^{-1}\colon D\to E$ is an orientation-preserving intrinsic isometry. Both horizontal projections are uniformly bi-Lipschitz to $\tilde d$, so $\psi$ is bi-Lipschitz with $\Lip(\psi),\Lip(\psi^{-1})\le L_\psi$.

Set $p=(p_1,p_2):=\nabla f_1\in\BV_{\mathrm{loc}}(D,\R^2)\cap L^\infty$ and $w(p):=\sqrt{1-p_1^2-p_2^2}\ge\sqrt{2\eps_0-\eps_0^2}>0$. The induced metric on $D$ is $(g_1)_{ab}=\delta_{ab}-p_a p_b$, with $\sqrt{\det g_1}=w$, $(g_1^{-1})^{ab}=\delta_{ab}+p_a p_b/w^2$, and $G_1(p)=w^{-1}(1,p_1,p_2)$. The coordinate vector density dual to $*_d\omega_{12}=X_{12}^1\,dx_2-X_{12}^2\,dx_1=\iota_{X_{12}}(dx_1\wedge dx_2)$ is
\[
X_{12}^a:=\sqrt{\det g_1}\,(g_1^{-1})^{ab}(\omega_{12})_b=-\langle W_1^a(p),G_2\rangle_{2,1} \qquad (a=1,2),
\]
where $W_1^a(p):=\sqrt{\det g_1}\,(g_1^{-1})^{ab}\partial_b\varphi_1$ is smooth on $\overline B_{1-\eps_0}(0)$ and given by
\begin{equation}\label{eq:W-explicit}
W_1^1(p)=\Bigl(\frac{p_1}{w},\ w+\frac{p_1^2}{w},\ \frac{p_1 p_2}{w}\Bigr),
\qquad
W_1^2(p)=\Bigl(\frac{p_2}{w},\ \frac{p_1 p_2}{w},\ w+\frac{p_2^2}{w}\Bigr).
\end{equation}
Extending $W_1^a$ outside $\overline B_{1-\eps_0/2}(0)$ to a $C^\infty_c$ (hence globally Lipschitz) map on $\R^2$, Vol'pert's chain rule~\cite[Theorem~3.96]{AFP00} implies $W_1^a(p)\in\BV_{\mathrm{loc}}(D,\R^{2,1})\cap L^\infty$. Similarly, setting $q=(q_1,q_2):=\nabla f_2\in\BV_{\mathrm{loc}}(E,\R^2)\cap L^\infty$ and $w_2(q):=\sqrt{1-q_1^2-q_2^2}$, the map $\widetilde G_2(q)=w_2(q)^{-1}(1,q_1,q_2)$ belongs to $\BV_{\mathrm{loc}}(E,\R^{2,1})\cap L^\infty$, and bi-Lipschitz invariance of $\BV$~\cite[Theorem~3.16]{AFP00} gives $G_2:=\widetilde G_2\circ\psi\in\BV_{\mathrm{loc}}(D,\R^{2,1})\cap L^\infty$. Since $\BV\cap L^\infty$ is an algebra~\cite[Theorem~3.96]{AFP00}, we have $X_{12}^a\in\BV_{\mathrm{loc}}(D)\cap L^\infty$, so its distributional divergence $\mu_{12}:=\partial_1 X_{12}^1+\partial_2 X_{12}^2$ is a finite signed Radon measure on every compactly contained $U\Subset D$.

\begin{lemma}\label{lem:div-W}
Let $\widetilde D=D^\ac+D^c$ denote the diffuse part of the distributional derivative, and let $J_1:=J_{\nabla f_1}$ be the countably $1$-rectifiable jump set of $p=\nabla f_1$, with intrinsic $1$-dimensional Hausdorff measure $d\Haus^1_d=\lambda_J\,d\Haus^1_E$, exterior hyperbolic dihedral angle $\theta_1=d_{\Hy^2}(n_1^+,n_1^-)>0$, and midpoint normal $\bar n_1=(n_1^++n_1^-)/(2\cosh(\theta_1/2))$.
\begin{enumerate}[label=(\arabic*)]
\item As $\R^{2,1}$-valued Radon measures on $D$,
\begin{equation}\label{eq:div-W}
\partial_1 W_1^1(p)+\partial_2 W_1^2(p)=G_1(p)\,H_1^\diff+2\sinh\Bigl(\frac{\theta_1}{2}\Bigr)\bar n_1\,d\Haus^1_d\llcorner J_1,
\end{equation}
where $H_1^\diff:=w(p)(\tilde\partial_1(p_1/w)+\tilde\partial_2(p_2/w))=\tr(g_1^{-1}\widetilde D^2 f_1)\ge 0$ is a non-negative diffuse Radon measure. Equivalently, under smooth mollification $f_1^\eps=f_1*\eta_\eps\to f_1$, the densities $w(p^\eps)G_1(p^\eps)\Div(p^\eps/w(p^\eps))$ converge weakly-* to the right-hand side of~\eqref{eq:div-W}.
\item The measures $\mu_{12}$ and $\mu_{21}$ are chart-independent finite signed Radon measures on $S_g$, and $\mu:=\mu_{12}+\mu_{21}$ satisfies
\begin{equation}\label{eq:mu-zero}
\mu_{12}(S_g)=0, \qquad \mu_{21}(S_g)=0, \qquad \mu(S_g)=0.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), set $r_a:=p_a/w$. If $f_1$ is smooth, then $\partial_1 p_2=\partial_2 p_1$ and $\partial_b w=-r_1\partial_b p_1-r_2\partial_b p_2$. From~\eqref{eq:W-explicit}, the components of $\partial_1 W_1^1+\partial_2 W_1^2$ are:
\begin{itemize}
\item $0$-th component: $\partial_1 r_1+\partial_2 r_2=\Div(p/w)$;
\item $1$-st component: $\partial_1(w+p_1 r_1)+\partial_2(p_1 r_2)=p_1\Div(p/w)+r_2(\partial_2 p_1-\partial_1 p_2)=p_1\Div(p/w)$;
\item $2$-nd component: $\partial_1(p_2 r_1)+\partial_2(w+p_2 r_2)=p_2\Div(p/w)+r_1(\partial_1 p_2-\partial_2 p_1)=p_2\Div(p/w)$.
\end{itemize}
Therefore, for smooth $f_1$, we have $\partial_1 W_1^1+\partial_2 W_1^2=(1,p_1,p_2)\Div(p/w)=wG_1\Div(p/w)$. Since $\partial(p_a/w)/\partial p_b=w^{-1}(\delta_{ab}+p_a p_b/w^2)=w^{-1}(g_1^{-1})^{ab}$, we obtain $w\Div(p/w)=\tr(g_1^{-1}D^2 f_1)\ge 0$.

For general convex $f_1$, the gradient $p=\nabla f_1$ has vanishing distributional curl $\partial_1 p_2-\partial_2 p_1=0$. By uniqueness of the $\ac+\Cantor+\jump$ decomposition, $\widetilde Dp=\widetilde D^2 f_1$ is a symmetric positive-semidefinite matrix-valued Radon measure ($\tilde\partial_1 p_2=\tilde\partial_2 p_1$). By Vol'pert's chain rule~\cite[Theorem~3.96]{AFP00} applied to $p\mapsto W_1^a(p)$ on the diffuse part $\widetilde D=D^\ac+D^c$, we have $\tilde\partial_1 W_1^1+\tilde\partial_2 W_1^2=w(p)G_1(p)\widetilde\Div(p/w)=G_1(p)\tr(g_1^{-1}\widetilde D^2 f_1)$ with $H_1^\diff:=\tr(g_1^{-1}\widetilde D^2 f_1)\ge 0$.

On the jump set $J_1$, rotate $(x_1,x_2)$ at $x\in J_1$ so that the unit Euclidean normal to $J_1$ pointing from the $-$ side to the $+$ side is $\nu_J=(1,0)$. Continuity of $f_1$ across $J_1$ implies $p_2^+=p_2^-=:c$, with intrinsic length factor $\lambda_J=\sqrt{1-c^2}$ ($d\Haus^1_d=\lambda_J\,d\Haus^1_E$). Since $(p_1^\pm)^2+c^2<1$, write $p_1^\pm=\lambda_J\tanh\alpha_\pm$ with $\alpha_+>\alpha_-$ by convexity of $f_1$, $\theta_1=\alpha_+-\alpha_->0$, and $\bar\alpha=(\alpha_++\alpha_-)/2$. Then $w_\pm=\lambda_J/\cosh\alpha_\pm$, $p_1^\pm/w_\pm=\sinh\alpha_\pm$, and $w_\pm+(p_1^\pm)^2/w_\pm=\lambda_J^2/w_\pm=\lambda_J\cosh\alpha_\pm$, so
\begin{equation}\label{eq:jump-coords}
\begin{aligned}
G_1(p^\pm) &= \Bigl(\frac{\cosh\alpha_\pm}{\lambda_J},\ \sinh\alpha_\pm,\ \frac{c\cosh\alpha_\pm}{\lambda_J}\Bigr), \\
\bar n_1 &= \Bigl(\frac{\cosh\bar\alpha}{\lambda_J},\ \sinh\bar\alpha,\ \frac{c\cosh\bar\alpha}{\lambda_J}\Bigr), \\
W_1^1(p^\pm) &= \bigl(\sinh\alpha_\pm,\ \lambda_J\cosh\alpha_\pm,\ c\sinh\alpha_\pm\bigr).
\end{aligned}
\end{equation}
Subtracting $W_1^1(p^+)-W_1^1(p^-)$ by hyperbolic angle-sum identities, we obtain
\[
\bigl(W_1^1(p^+)-W_1^1(p^-)\bigr)\,d\Haus^1_E\llcorner J_1=2\lambda_J\sinh\Bigl(\frac{\theta_1}{2}\Bigr)\bar n_1\,d\Haus^1_E\llcorner J_1=2\sinh\Bigl(\frac{\theta_1}{2}\Bigr)\bar n_1\,d\Haus^1_d\llcorner J_1,
\]
which proves~\eqref{eq:div-W}. Under smooth mollification $f_1^\eps=f_1*\eta_\eps$, we have $p^\eps=\nabla f_1^\eps\to p$ in $L^1_{\mathrm{loc}}(D)$ with $\|p^\eps\|\le 1-\eps_0$, so $W_1^a(p^\eps)\to W_1^a(p)$ in $L^1_{\mathrm{loc}}(D)$ and hence $w(p^\eps)G_1(p^\eps)\Div(p^\eps/w(p^\eps))=\partial_1 W_1^1(p^\eps)+\partial_2 W_1^2(p^\eps)\rightharpoonup^*\partial_1 W_1^1(p)+\partial_2 W_1^2(p)$ weakly-*.

For (2), take any $\eta\in\Lip_c(D)$ and $X\in\BV_{\mathrm{loc}}(D,\R^2)\cap L^\infty$. By mollification of $\eta$, $\int_D\eta\,d(\Div X)=-\int_D\langle\nabla\eta,X\rangle_{\R^2}\,dx_1\,dx_2$. At $\Leb^2$-a.e. $x\in D$, we have $\langle\nabla\eta,X_{12}\rangle\,dx_1\,dx_2=g_1(\nabla_{g_1}\eta,\omega_{12}^\sharp)\,dA_d$. On the overlap $U$ of two charts $D,D'$ of this kind, the transition map $\Phi\colon(D_U,g_1)\to(D'_U,g'_1)$ is a bi-Lipschitz isometry. By Rademacher's theorem and the Area Formula, $\Phi^*g'_1=g_1$ and $\Jac_\Phi=\sqrt{\det g_1}/\sqrt{\det g'_1}$ almost everywhere, so $\int_U\eta\,d\mu_{12}$ agrees in $D$ and $D'$ for every $\eta\in\Lip_c(U)$. By density of $\Lip_c(U)$ in $C^0_c(U)$, both $\mu_{12}$ and $\mu_{21}$ are chart-independent. Cover compact $(S_g,d)$ by finitely many such charts $\{U_k\}$, shrink to an open cover $\{V_k\}$ with $\overline V_k\subset U_k$, and form the $d$-Lipschitz partition of unity $\chi_k:=d(\cdot,S_g\setminus V_k)/\sum_j d(\cdot,S_g\setminus V_j)\in\Lip_c(U_k)$ ($\sum_k\chi_k=1$). Then
\begin{align*}
\mu_{12}(S_g) &= \sum_k\int_{U_k}\chi_k\,d\mu_{12}
=-\sum_k\int_{U_k}g_1(\nabla_{g_1}\chi_k,\omega_{12}^\sharp)\,dA_d \\
&= -\int_{S_g}g_1\Bigl(\nabla_{g_1}\Bigl(\sum_k\chi_k\Bigr),\omega_{12}^\sharp\Bigr)\,dA_d=0,
\end{align*}
and symmetrically $\mu_{21}(S_g)=0$. This proves~\eqref{eq:mu-zero}.
\end{proof}

\subsection{Positivity of \texorpdfstring{$\mu$}{mu} and the equality case}\label{sec:bv-parts}
By the Lebesgue--Radon--Nikodym decomposition and Vol'pert's BV product rule~\cite[Theorem~3.96]{AFP00}, the Radon measure $\mu=\mu_{12}+\mu_{21}$ decomposes into three mutually singular parts $\mu=\mu^\ac+\mu^\jump+\mu^\Cantor$. Define the Minkowski cross product $\times_{2,1}$ on $\R^{2,1}$ by $\langle a\times_{2,1} b,c\rangle_{2,1}=\det[a,b,c]$.

\begin{lemma}\label{lem:mu-parts}
All three mutually singular parts of $\mu=\mu_{12}+\mu_{21}$ are non-negative Radon measures on $S_g$:
\[
\mu^\ac\ge 0, \qquad \mu^\jump\ge 0, \qquad \mu^\Cantor\ge 0.
\]
Combined with~\eqref{eq:mu-zero}, this implies $\mu^\ac=\mu^\jump=\mu^\Cantor=0$ on $S_g$. Moreover, on the set $\Omega_\bad:=\{x\in\widetilde S:G_1(x)\cap G_2(x)=\emptyset\}$ (where $\delta:=d_{\Hy^2}(G_1,G_2)>0$ and $e_\axis:=(G_1\times_{2,1} G_2)/\sinh\delta$), vanishing of $\mu$ implies:
\begin{enumerate}[label=(\arabic*)]
\item at $\Leb^2$-a.e. $x\in\Omega_\bad$, $\im(dG_1(x)),\im(dG_2(x))\subset\Span(G_1(x),G_2(x))$, and wherever $dG_1(x)\neq 0$ or $dG_2(x)\neq 0$, we have $d\varphi_1(x)^{-1}(e_\axis)=d\varphi_2(x)^{-1}(e_\axis)$ (and not its negative);
\item at $\Haus^1_d$-a.e. $x\in J:=J_1\cup J_2$ (for both $\bar\delta>0$ and $\bar\delta=0$), $t_1(x)=t_2(x)$, where $t_i:=d^J\varphi_i(T_J)$ is the unit tangent vector along $J$ in $\widetilde S_i$;
\item at $|D^c G_i|$-a.e. $x\in\Omega_\bad$ ($i=1,2$), $\im(d(D^c G_i)/d|D^c G_i|(x))\subset\Span(G_1(x),G_2(x))$, and every blow-up linear isometry $L$ of $\psi$ at $x$ along a doubling sequence of radii $r_k\to 0$ (in particular $L=d\psi(x)$ wherever $\psi$ is differentiable) satisfies $L(d\varphi_1(x)^{-1}(e_\axis))=d\varphi_2(\psi(x))^{-1}(e_\axis)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We analyze the three parts in turn.

\emph{Part 1: Absolutely continuous part ($\mu^\ac\ge 0$).}
At $\Leb^2$-a.e. $x\in D$, $f_1$ at $x$ and $f_2$ at $y=\psi(x)$ are twice differentiable by Alexandrov's theorem, and $\psi$ is differentiable by Rademacher's theorem. By Lemma~\ref{lem:div-W}(1) and Vol'pert's product rule,
\[
\frac{d\mu_{12}^\ac}{dA_d}=H_1\cosh\delta-\tr_d\langle d\varphi_1,dG_2\rangle,
\qquad
\frac{d\mu_{21}^\ac}{dA_d}=H_2\cosh\delta-\tr_d\langle d\varphi_2,dG_1\rangle,
\]
where $\delta=d_{\Hy^2}(G_1,G_2)$. Pair $H_2\cosh\delta-\tr_d\langle d\varphi_1,dG_2\rangle$ in an oriented $d$-orthonormal principal curvature frame $(e_1,e_2)$ of $S_2$ at $x$, so $dG_2(e_i)=\kappa_{2,i}v_i$ with $\kappa_{2,i}\ge 0$ ($H_2=\kappa_{2,1}+\kappa_{2,2}$), and $u_i:=d\varphi_1(e_i)\in G_1^\perp$ and $v_i:=d\varphi_2(e_i)\in G_2^\perp$ are positively oriented orthonormal frames.

If $\delta=0$ ($G_1=G_2=:n$), then $\langle u_i,v_i\rangle=\cos\theta\le 1=\cosh 0$ for the in-plane rotation angle $\theta$, so $H_2-\tr_d\langle d\varphi_1,dG_2\rangle=(\kappa_{2,1}+\kappa_{2,2})(1-\cos\theta)\ge 0$.

If $\delta>0$, choose positively oriented orthonormal frames $(e_a,e_b)$ of $G_1^\perp$ and $(f_a,f_b)$ of $G_2^\perp$ with $e_b=f_b=e_\axis=(G_1\times_{2,1} G_2)/\sinh\delta$ and $e_a,f_a\in\Span(G_1,G_2)$ oriented along the hyperbolic geodesic from $G_1$ to $G_2$. Then $\langle e_a,f_a\rangle=\cosh\delta$, $\langle e_a,f_b\rangle=\langle e_b,f_a\rangle=0$, and $\langle e_b,f_b\rangle=1$. Write $u_1=\cos\alpha\,e_a+\sin\alpha\,e_b$, $u_2=-\sin\alpha\,e_a+\cos\alpha\,e_b$, $v_1=\cos\beta\,f_a+\sin\beta\,f_b$, and $v_2=-\sin\beta\,f_a+\cos\beta\,f_b$. Then $\langle u_1,v_1\rangle=\cosh\delta\cos\alpha\cos\beta+\sin\alpha\sin\beta$ and $\langle u_2,v_2\rangle=\cosh\delta\sin\alpha\sin\beta+\cos\alpha\cos\beta$, which gives
\begin{equation}\label{eq:mu-ac}
\begin{aligned}
H_2\cosh\delta-\tr_d\langle d\varphi_1,dG_2\rangle
&= (\cosh\delta-1)\bigl[\kappa_{2,1}(1-\cos\alpha\cos\beta)+\kappa_{2,2}(1-\sin\alpha\sin\beta)\bigr] \\
&\quad +(\kappa_{2,1}+\kappa_{2,2})\bigl(1-\cos(\alpha-\beta)\bigr)\ge 0.
\end{aligned}
\end{equation}
Adding the symmetric term for $S_1$ shows $\mu^\ac\ge 0$. When $\delta>0$ and~\eqref{eq:mu-ac} vanishes with $\kappa_{2,1}+\kappa_{2,2}>0$, we have $\cos(\alpha-\beta)=1$ ($\alpha\equiv\beta\pmod{2\pi}$) and $\kappa_{2,1}\sin^2\alpha+\kappa_{2,2}\cos^2\alpha=0$. Thus one principal curvature vanishes, the nonzero principal direction satisfies $v_i=\pm f_a\in\Span(G_1,G_2)$ and $u_i=\pm e_a$ with matching signs, and the perpendicular ruling direction satisfies $u_j=v_j=\pm e_\axis$; hence $d\varphi_1(x)^{-1}(e_\axis)=d\varphi_2(x)^{-1}(e_\axis)$ and $\im(dG_2(x))\subset\Span(G_1(x),G_2(x))$. The symmetric statement holds for $dG_1$. This proves (1).

\emph{Part 2: Jump part ($\mu^\jump\ge 0$).}
Let $J:=J_1\cup J_2$, where $J_2:=\psi^{-1}(J_{\nabla f_2})$ is countably $1$-rectifiable because $\psi$ is bi-Lipschitz. At $\Haus^1_d$-a.e. $x\in J$, rotate $(x_1,x_2)$ so the unit Euclidean normal to $J$ from $-$ to $+$ is $\nu_J=(1,0)$. In the coordinates $(\alpha_\pm,\bar\alpha,c,\lambda_J)$ of~\eqref{eq:jump-coords}, define the unit spacelike vector $\bar u_\perp:=(\sinh\bar\alpha/\lambda_J,\cosh\bar\alpha,c\sinh\bar\alpha/\lambda_J)$, which is orthogonal to both $\bar n_1$ and the unit tangent $t_1=(c,0,1)/\lambda_J=d^J\varphi_1(T_J)$. We have $\det[\bar n_1,\bar u_\perp,t_1]=1$, and~\eqref{eq:jump-coords} becomes
\[
W_1^1(p^\pm)=\lambda_J\Bigl(\pm\sinh\frac{\theta_1}{2}\,\bar n_1+\cosh\frac{\theta_1}{2}\,\bar u_\perp\Bigr),
\qquad
n_1^\pm=\cosh\frac{\theta_1}{2}\,\bar n_1\pm\sinh\frac{\theta_1}{2}\,\bar u_\perp.
\]
Since $\psi$ is an orientation-preserving intrinsic isometry sending the $+$ side of $J$ to the $+$ side of $\psi(J)$, the same formulas hold on $\widetilde S_2$ with $(\bar n_2,\bar v_\perp,t_2,\theta_2)$, where $\det[\bar n_2,\bar v_\perp,t_2]=1$, $n_2^\pm=\cosh(\theta_2/2)\bar n_2\pm\sinh(\theta_2/2)\bar v_\perp$, $\theta_2\ge 0$, and $\theta_1+\theta_2>0$ on $J$. By the BV jump formula~\cite[Theorem~3.77]{AFP00} and $d\Haus^1_d=\lambda_J\,d\Haus^1_E$,
\begin{align*}
\frac{d\mu_{12}^j}{d\Haus^1_d\llcorner J}
&=\lambda_J^{-1}\bigl(X_{12}^1(x^+)-X_{12}^1(x^-)\bigr) \\
&=-\Bigl\langle\sinh\frac{\theta_1}{2}\bar n_1+\cosh\frac{\theta_1}{2}\bar u_\perp,\ \cosh\frac{\theta_2}{2}\bar n_2+\sinh\frac{\theta_2}{2}\bar v_\perp\Bigr\rangle \\
&\quad +\Bigl\langle-\sinh\frac{\theta_1}{2}\bar n_1+\cosh\frac{\theta_1}{2}\bar u_\perp,\ \cosh\frac{\theta_2}{2}\bar n_2-\sinh\frac{\theta_2}{2}\bar v_\perp\Bigr\rangle.
\end{align*}
The cross-terms $\mp\sinh(\theta_1/2)\sinh(\theta_2/2)\langle\bar n_1,\bar v_\perp\rangle$ and $\mp\cosh(\theta_1/2)\cosh(\theta_2/2)\langle\bar u_\perp,\bar n_2\rangle$ cancel, leaving
\[
\frac{d\mu_{12}^j}{d\Haus^1_d\llcorner J}=2\sinh\frac{\theta_1}{2}\cosh\frac{\theta_2}{2}\cosh\bar\delta-2\cosh\frac{\theta_1}{2}\sinh\frac{\theta_2}{2}\langle\bar u_\perp,\bar v_\perp\rangle,
\]
where $\bar\delta:=d_{\Hy^2}(\bar n_1,\bar n_2)$. Adding the symmetric formula for $d\mu_{21}^j/d\Haus^1_d\llcorner J$ and applying $\sinh(a)\cosh(b)+\cosh(a)\sinh(b)=\sinh(a+b)$, we obtain
\begin{equation}\label{eq:mu-jump}
\frac{d\mu^j}{d\Haus^1_d\llcorner J}=2\sinh\Bigl(\frac{\theta_1+\theta_2}{2}\Bigr)\bigl(\cosh\bar\delta-\langle\bar u_\perp,\bar v_\perp\rangle_{2,1}\bigr)\ge 0.
\end{equation}
In the frames $(e_a,e_b)$ and $(f_a,f_b)$ for $\bar n_1,\bar n_2$ from Part~1, $\cosh\bar\delta-\langle\bar u_\perp,\bar v_\perp\rangle=(\cosh\bar\delta-1)(1-\cos\alpha\cos\beta)+(1-\cos(\alpha-\beta))\ge 0$. Since $\theta_1+\theta_2>0$ on $J$, vanishing of~\eqref{eq:mu-jump} requires $\langle\bar u_\perp,\bar v_\perp\rangle=\cosh\bar\delta$. If $\bar\delta>0$, then $\cos\alpha\cos\beta=1$ and $\cos(\alpha-\beta)=1$, so $\bar u_\perp=\pm e_a$ and $\bar v_\perp=\pm f_a$ with the same sign; since $\det[\bar n_1,\bar u_\perp,t_1]=\det[\bar n_2,\bar v_\perp,t_2]=1$, we get $t_1=\bar n_1\times_{2,1}\bar u_\perp=\pm e_b=\bar n_2\times_{2,1}\bar v_\perp=t_2$. If $\bar\delta=0$ ($\bar n_1=\bar n_2=:\bar n$), then $1-\langle\bar u_\perp,\bar v_\perp\rangle=0$ in the Euclidean plane $\bar n^\perp$ implies $\bar u_\perp=\bar v_\perp$, so $t_1=\bar n\times_{2,1}\bar u_\perp=\bar n\times_{2,1}\bar v_\perp=t_2$. This proves (2).

\emph{Part 3: Cantor part ($\mu^\Cantor\ge 0$).}
By Lemma~\ref{lem:div-W}(1) and Vol'pert's product rule, on $D$ we have $\mu^c=\mu_{12}^c+\mu_{21}^c=\nu_{12}^c+\psi^{-1}_*\nu_{21}^c$, where
\[
\nu_{12}^c:=(\cosh\delta)\psi^{-1}_* H_2^c-\sum_{a=1}^2\langle W_1^a(p),\partial_a^c G_2\rangle_{2,1}
\]
and $\nu_{21}^c$ is the symmetric measure on $E$. By symmetry, it suffices to prove $\nu_{12}^c\ge 0$ and characterize $\nu_{12}^c=0$ on $\Omega_\bad$.

\emph{Step 3.1: Uniform bound $|D^c G_2|\le C_2\sigma$ and good points.}
Differentiation of $\widetilde G_2(q)=w_2^{-1}(1,q_1,q_2)$ yields $\partial\widetilde G_2/\partial q_d=w_2^{-1}\sum_{c=1}^2(g_2^{-1})^{cd}\partial_c\varphi_2$. By Vol'pert's chain rule on $E$,
\begin{equation}\label{eq:Dc-G2}
\tilde\partial_b\widetilde G_2=\frac{1}{w_2}\sum_{c,d=1}^2(g_2^{-1})^{cd}(\partial_c\varphi_2)(\tilde\partial_b q_d).
\end{equation}
Since $H_2^c=\tr(g_2^{-1}D^c q)$ with $D^c q\ge 0$ symmetric positive-semidefinite and $g_2^{-1}$ uniformly positive-definite on $E$, there is $C_0>0$ such that $|D^c\widetilde G_2|\le C_0 H_2^c$ (and $H_2^c\ll|D^c\widetilde G_2|$). Set $\sigma:=\psi^{-1}_* H_2^c$. Picking an $\Leb^2$-null Borel set $B_c\subset D\setminus S_{G_2}$ carrying $|D^c G_2|$, bi-Lipschitz change of variables~\cite[Theorem~3.16]{AFP00} (using the Euclidean operator norm, where $\|D\psi\|_\op\cdot|\det D\psi^{-1}|=\|(D\psi)^{-1}\|_\op\le L_\psi$) gives, for every Borel set $B\subset D$,
\begin{align*}
|D^c G_2|(B) &= |DG_2|(B\cap B_c)\le L_\psi|D\widetilde G_2|(\psi(B\cap B_c)) \\
&= L_\psi|D^c\widetilde G_2|(\psi(B\cap B_c))\le L_\psi C_0\sigma(B)=:C_2\sigma(B).
\end{align*}
Thus $|D^c G_2|\le C_2\sigma$, and $|D^c G_2|$ and $\sigma$ are mutually absolutely continuous.

Let $N_1\subset D$ and $N_2\subset E$ be the non-differentiability sets of $f_1,f_2$. By Zaj\'i\v{c}ek's theorem~\cite{Zaj79} (see also~\cite{Alb94}), $N_1$ and $N_2$ are $\Haus^1$-$\sigma$-finite, so $N_1\cup\psi^{-1}(N_2)$ is $\Haus^1$-$\sigma$-finite. Since Cantor measures vanish on $\Haus^1$-$\sigma$-finite sets~\cite[Proposition~3.92(c)]{AFP00}, we have $\sigma(N_1\cup\psi^{-1}(N_2))=0$. By Besicovitch differentiation and Lebesgue-point theorems~\cite[Theorem~2.22 and Corollary~2.23]{AFP00} together with~\cite[Theorem~25.5]{Roc70}, at $\sigma$-a.e. $x_0\in D$ (setting $y_0:=\psi(x_0)$, $p_0:=p(x_0)$, $q_0:=q(y_0)$):
\begin{enumerate}[label=(\alph*)]
\item $f_1$ is differentiable at $x_0$ and $f_2$ is differentiable at $y_0$, so $p,W_1^a,G_1$ are continuous at $x_0$ and $q,\widetilde G_2$ are continuous at $y_0$;
\item $x_0$ is a $\sigma$-Lebesgue point of both $d\nu_{12}^c/d\sigma\in L^1_{\mathrm{loc}}(\sigma)$ and $M_{G_2}:=d(D^c G_2)/d\sigma\in L^1_{\mathrm{loc}}(\sigma;\R^{3\times 2})$;
\item $\lim_{r\to 0}|D^\ac G_2+D^j G_2|(B_r(x_0))/\sigma(B_r(x_0))=0$;
\item $\lim_{r\to 0}\sigma(B_r(x_0))/r^2=+\infty$, because $\sigma\perp\Leb^2$.
\end{enumerate}
From (d), there exists a sequence of doubling radii $r_k\to 0^+$ with $\sigma(B_{8r_k}(x_0))\le 65\sigma(B_{r_k}(x_0))$: otherwise $\sigma(B_{8r}(x_0))>65\sigma(B_r(x_0))$ for all $r\in(0,r_0]$ would give $\sigma(B_{8^{-k}r_0})/(8^{-k}r_0)^2<(64/65)^k\sigma(B_{r_0})/r_0^2\to 0$, contradicting (d). Replacing $r_k$ by $2r_k$, we have $\sigma(B_{4r_k}(x_0))\le 65\sigma(B_{r_k/2}(x_0))$. More generally, along any doubling sequence $r_k\to 0^+$ with $\sigma(B_{4r_k}(x_0))\le C_d\sigma(B_{r_k/2}(x_0))$ for a constant $C_d\ge 1$, property~(c) implies
\[
\frac{|D^\ac G_2+D^j G_2|(B_{4r_k}(x_0))}{\sigma(B_{r_k/2}(x_0))}\to 0.
\]

\emph{Step 3.2: Blow-up to a linear isometry $L\colon(\R^2,g_1(x_0))\to(\R^2,g_2(y_0))$.}
By continuity of $\partial f_1$ at $x_0$, $\|\nabla f_1(x)-p_0\|\to 0$ as $x\to x_0$, so $\tilde d_1(x_0+rv,x_0+rv')/r\to\|v'-v\|_{g_1(x_0)}$ uniformly on $\overline B_4(0)^2$, and $\tilde d_2(y_0+rw,y_0+rw')/r\to\|w'-w\|_{g_2(y_0)}$ uniformly on $\overline B_{4L_\psi}(0)^2$. Along any doubling sequence $r_k\to 0^+$ as above, the uniformly $L_\psi$-bi-Lipschitz rescalings $\psi_k(v):=(\psi(x_0+r_k v)-y_0)/r_k$ ($\psi_k(0)=0$) subconverge uniformly on $\overline B_4(0)$ to a map $L$ with $L(0)=0$ and $\|L(v')-L(v)\|_{g_2(y_0)}=\|v'-v\|_{g_1(x_0)}$. By polarization of inner products, $L\colon(\R^2,g_1(x_0))\to(\R^2,g_2(y_0))$ is a linear isometry ($L^T g_2(y_0)L=g_1(x_0)$). Since $\psi$ preserves orientation, Brouwer degree invariance implies $\det(L)>0$, and taking determinants yields
\begin{equation}\label{eq:det-L}
\det(L)=\frac{\sqrt{\det g_1(x_0)}}{\sqrt{\det g_2(y_0)}}=\frac{w_1(x_0)}{w_2(y_0)}>0.
\end{equation}

\emph{Step 3.3: BV mollification replacement $\psi_k\to L$.}
Fix a smooth radial cutoff $\zeta\in C^\infty_c(B_1(0))$ with $0\le\zeta\le 1$ and $\zeta=1$ on $B_{1/2}(0)$, and set $\zeta_k(x):=\zeta((x-x_0)/r_k)$. Define $h_k(v):=\widetilde G_2(y_0+r_k Lv)$ and $\Phi_k(v):=L^{-1}(\psi_k(v))$ on $B_2(0)$, so $h_k(\Phi_k(v))=G_2(x_0+r_k v)$, $\delta_k:=\sup_{B_2(0)}\|\Phi_k(v)-v\|\to 0$, and $\Phi_k,\Phi_k^{-1}$ are uniformly $L_\Phi$-Lipschitz.

If $\delta_k=0$, then $\Phi_k=\id$ on $B_2(0)$ and $G_2(x_0+r_k v)=h_k(v)$ on $B_1(0)$. For $\delta_k\in(0,1/8)$, let $\eta\in C^\infty_c(B_1(0))$ be a standard mollifier ($\eta\ge 0$, $\int\eta=1$), $\eta_{\delta_k}(z):=\delta_k^{-2}\eta(z/\delta_k)$ ($\|\eta_{\delta_k}\|_\infty=\|\eta\|_\infty/\delta_k^2$), and $h_{k,\delta_k}:=h_k*\eta_{\delta_k}$. For smooth $u$, $|u(v-\delta_k z)-u(v)|\le\delta_k\int_0^1|\nabla u(v-t\delta_k z)|\,dt$, so integrating against $\eta(z)\,dz$ over $B_1\times B_1$, we have $\int_{B_1}|u*\eta_{\delta_k}-u|\,dv\le\delta_k\int_{B_{1+\delta_k}}|\nabla u|\,dv$. By strict smooth approximation in $\BV$~\cite[Theorem~3.9]{AFP00}, $\int_{B_1}|h_{k,\delta_k}-h_k|\,dv\le\delta_k|Dh_k|(B_{1+\delta_k})$. The change of variables $w=\Phi_k(v)$ ($|\det D(\Phi_k^{-1})|\le L_\Phi^2$, $\Phi_k(B_1)\subset B_{1+\delta_k}$) yields $\int_{B_1}|h_{k,\delta_k}\circ\Phi_k-h_k\circ\Phi_k|\,dv\le L_\Phi^2\delta_k|Dh_k|(B_{1+2\delta_k})$. Moreover, $\nabla h_{k,\delta_k}=(Dh_k)*\eta_{\delta_k}$ satisfies $|\nabla h_{k,\delta_k}(z')|\le\|\eta_{\delta_k}\|_\infty|Dh_k|(B_{\delta_k}(z'))\le(\|\eta\|_\infty/\delta_k^2)|Dh_k|(B_{2\delta_k}(v))$ for every $z'\in B_{\delta_k}(v)$, so $|h_{k,\delta_k}(\Phi_k(v))-h_{k,\delta_k}(v)|\le(\|\eta\|_\infty/\delta_k)|Dh_k|(B_{2\delta_k}(v))$. By Tonelli's theorem,
\begin{align*}
\int_{B_1}|h_{k,\delta_k}(\Phi_k(v))-h_{k,\delta_k}(v)|\,dv
&\le\frac{\|\eta\|_\infty}{\delta_k}\int_{B_{1+2\delta_k}}\Leb^2(B_{2\delta_k}(z))\,d|Dh_k|(z) \\
&=4\pi\|\eta\|_\infty\delta_k|Dh_k|(B_{1+2\delta_k}).
\end{align*}
These estimates imply, for every $k$ with $\delta_k<1/8$,
\begin{equation}\label{eq:moll-L1}
\int_{B_1}|G_2(x_0+r_k v)-h_k(v)|\,dv\le(1+L_\Phi^2+4\pi\|\eta\|_\infty)\,\delta_k\,|Dh_k|(B_{3/2}(0)).
\end{equation}
Since $h_k(v)=G_2(x_0+r_k\Phi_k^{-1}(v))$ with $\Phi_k^{-1}(B_{3/2}(0))\subset B_2(0)$,~\cite[Theorem~3.16]{AFP00} and linear rescaling give $|Dh_k|(B_{3/2}(0))\le L_\Phi r_k^{-1}|DG_2|(B_{2r_k}(x_0))$. Set ($a=1,2$)
\begin{align*}
V_{k,a} &:= \int_{B_{r_k}(x_0)}\zeta_k\,d(\partial_a G_2)=-r_k\int_{B_1(0)}(\partial_a\zeta)(v)G_2(x_0+r_k v)\,dv, \\
W_{k,a} &:= -r_k\int_{B_1(0)}(\partial_a\zeta)(v)h_k(v)\,dv,
\end{align*}
and define $I_k:=-\sum_{a=1}^2\langle W_1^a(p_0),V_{k,a}\rangle_{2,1}$ and $\widetilde I_k:=-\sum_{a=1}^2\langle W_1^a(p_0),W_{k,a}\rangle_{2,1}$. By~\eqref{eq:moll-L1}, $|V_{k,a}-W_{k,a}|\le C\|\nabla\zeta\|_\infty\delta_k|DG_2|(B_{2r_k}(x_0))$. Since $|DG_2|(B_{2r_k}(x_0))\le C_2\sigma(B_{2r_k}(x_0))+|D^\ac G_2+D^j G_2|(B_{2r_k}(x_0))$ and $\sigma(B_{2r_k}(x_0))\le C_d\sigma(B_{r_k/2}(x_0))\le C_d\int\zeta_k\,d\sigma$, we obtain
\[
\frac{|V_{k,a}-W_{k,a}|}{\int\zeta_k\,d\sigma}=O(\delta_k)\to 0,
\qquad
\frac{|I_k-\widetilde I_k|}{\int\zeta_k\,d\sigma}=O(\delta_k)\to 0.
\]

\emph{Step 3.4: Positivity.}
Changing variables $y=y_0+r_k Lv$ ($dy=r_k^2\det(L)\,dv$, $\partial_{v_a}=r_k\sum_b L_{ba}\partial_{y_b}$) with $\tilde\zeta_k(y):=\zeta(r_k^{-1}L^{-1}(y-y_0))$ and $E_k:=y_0+r_k L(B_1(0))\subset\psi(B_{2r_k}(x_0))$, we obtain
\[
W_{k,a}=(\det L)^{-1}\sum_{b=1}^2 L_{ba}\int_{E_k}\tilde\zeta_k(y)\,d(\partial_{y_b}\widetilde G_2)(y).
\]
Choose a Borel set $A_0\subset E$ with $H_2^c(A_0)=0$ carrying $|D^\ac\widetilde G_2+D^j\widetilde G_2|$. Then $\sigma(\psi^{-1}(A_0))=0$, so $|D^c G_2|(\psi^{-1}(A_0))=0$. Hence~\cite[Theorem~3.16]{AFP00} applied to $\widetilde G_2=G_2\circ\psi^{-1}$, together with $E_k\subset\psi(B_{2r_k}(x_0))$, yields
\begin{align*}
|D^\ac\widetilde G_2+D^j\widetilde G_2|(E_k) &= |D\widetilde G_2|(E_k\cap A_0)\le L_\psi|DG_2|\bigl(\psi^{-1}(E_k\cap A_0)\bigr) \\
&\le L_\psi|D^\ac G_2+D^j G_2|(B_{2r_k}(x_0))=o\bigl(\sigma(B_{2r_k}(x_0))\bigr)=o\Bigl(\int\zeta_k\,d\sigma\Bigr)
\end{align*}
by Step~3.1(c).

Choose an oriented $g_1(x_0)$-orthonormal basis $(e_1,e_2)$ of $\R^2$ with dual basis $(e_i^*)_a:=(g_1(x_0))_{ac}(e_i)^c$. Then $f_i:=Le_i$ ($i=1,2$) is an oriented $g_2(y_0)$-orthonormal basis of $\R^2$ with $L_{ba}=\sum_{i=1}^2(f_i)^b(e_i^*)_a$, and $u_i:=d\varphi_1(x_0)(e_i)\in G_1(x_0)^\perp$ and $v_i:=d\varphi_2(y_0)(f_i)\in G_2(y_0)^\perp$ are oriented orthonormal frames in $\R^{2,1}$. On $D^c\widetilde G_2$, substituting~\eqref{eq:Dc-G2}, freezing $q(y)$ at $q_0$ (with error $o(1)|D^c q|(E_k)=o(\int\zeta_k\,d\sigma)$ by continuity of $q$ at $y_0$), using $\sum_c(g_2(y_0)^{-1})^{cd}\partial_c\varphi_2(y_0)=\sum_{j=1}^2(f_j)^d v_j$, and applying $(\det L)^{-1}=w_2(y_0)/w_1(x_0)$ from~\eqref{eq:det-L}, we obtain
\[
W_{k,a}=\frac{1}{w_1(x_0)}\sum_{i,j=1}^2(e_i^*)_a(A_k)_{ij}v_j+o\Bigl(\int\zeta_k\,d\sigma\Bigr),
\]
where $A_k:=\int_{E_k}\tilde\zeta_k(y)\,dM_2^c(y)$ is the symmetric positive-semidefinite $2\times 2$ matrix built from $(M_2^c)_{ij}:=\sum_{b,d}(f_i)^b(f_j)^d\partial_b^c q_d\ge 0$. Contracting with $-W_1^a(p_0)=-w_1(x_0)\sum_{r=1}^2(e_r)^a u_r$ cancels $w_1(x_0)$, so
\[
\widetilde I_k=-\sum_{i,j=1}^2(A_k)_{ij}\langle u_i,v_j\rangle_{2,1}+o\Bigl(\int\zeta_k\,d\sigma\Bigr).
\]
Its trace is $\tr(A_k)=\sum_{b,d}(g_2(y_0)^{-1})^{bd}\int_{E_k}\tilde\zeta_k\,d(\partial_b^c q_d)=(1+o(1))\int_{E_k}\tilde\zeta_k\,dH_2^c$. Moreover, for every $y=\psi(x_0+r_k v)\in\psi(B_{2r_k}(x_0))$, we have $|\zeta_k(\psi^{-1}(y))-\tilde\zeta_k(y)|=|\zeta(v)-\zeta(\Phi_k(v))|\le\|\nabla\zeta\|_\infty\delta_k$, so $\int_{E_k}\tilde\zeta_k\,dH_2^c=(1+O(\delta_k))\int_{B_{r_k}(x_0)}\zeta_k\,d\sigma$.

Rotate $(e_1,e_2)$ and $(f_1,f_2)$ by the same angle to diagonalize $A_k\ge 0$ into $(e'_{1,k},e'_{2,k})$ and $(f'_{1,k},f'_{2,k})$ (frames $(u'_{1,k},u'_{2,k})$ and $(v'_{1,k},v'_{2,k})$) with eigenvalues $\lambda_{1,k}\ge\lambda_{2,k}\ge 0$ ($\lambda_{1,k}+\lambda_{2,k}=\tr(A_k)$). Freezing $W_1^a(p)$ and $\delta$ at $x_0$ inside $\int\zeta_k\,d\nu_{12}^c$: if $\delta(x_0)=0$, then $\langle u'_{i,k},v'_{i,k}\rangle=\cos\theta_k$, so $(\int\zeta_k\,d\nu_{12}^c)/(\int\zeta_k\,d\sigma)=(1-\cos\theta_k)+o(1)\ge o(1)$. If $\delta(x_0)>0$, then in the frames $(e_a,e_b)$ and $(f_a,f_b)$ of Part~1 for $(u'_{1,k},u'_{2,k})$ and $(v'_{1,k},v'_{2,k})$,
\begin{equation}\label{eq:cantor-pos}
\begin{aligned}
\frac{\int\zeta_k\,d\nu_{12}^c}{\int\zeta_k\,d\sigma}
&=\frac{1}{\tr(A_k)}\Bigl[(\cosh\delta(x_0)-1)\bigl(\lambda_{1,k}(1-\cos\alpha_k\cos\beta_k)+\lambda_{2,k}(1-\sin\alpha_k\sin\beta_k)\bigr) \\
&\qquad\qquad\quad +(\lambda_{1,k}+\lambda_{2,k})\bigl(1-\cos(\alpha_k-\beta_k)\bigr)\Bigr]+o(1)\ge o(1).
\end{aligned}
\end{equation}
Since $x_0$ is a $\sigma$-Lebesgue point of $g_\nu:=d\nu_{12}^c/d\sigma$ and $\sigma(B_{r_k}(x_0))\le C_d\sigma(B_{r_k/2}(x_0))$,
\[
\frac{|\int\zeta_k(g_\nu-g_\nu(x_0))\,d\sigma|}{\int\zeta_k\,d\sigma}\le\frac{\sigma(B_{r_k}(x_0))}{\sigma(B_{r_k/2}(x_0))}\,\frac{1}{\sigma(B_{r_k}(x_0))}\int_{B_{r_k}(x_0)}|g_\nu-g_\nu(x_0)|\,d\sigma\le C_d\cdot o(1)\to 0.
\]
Hence $(d\nu_{12}^c/d\sigma)(x_0)=\lim_{k\to\infty}(\int\zeta_k\,d\nu_{12}^c)/(\int\zeta_k\,d\sigma)\ge 0$ for $\sigma$-a.e. $x_0$. Thus $\nu_{12}^c\ge 0$ and $\mu^\Cantor\ge 0$.

\emph{Step 3.5: Equality on $\Omega_\bad$.}
Suppose $\nu_{12}^c=0$ and $\delta(x_0)>0$. Then~\eqref{eq:cantor-pos} tends to $0$, so $\alpha_k-\beta_k\to 0\pmod{2\pi}$ and
\[
\frac{\lambda_{1,k}}{\tr(A_k)}\sin^2\alpha_k+\frac{\lambda_{2,k}}{\tr(A_k)}\cos^2\alpha_k\to 0.
\]
Since $\sin^2\alpha_k+\cos^2\alpha_k=1$ and $\lambda_{1,k}\ge\lambda_{2,k}\ge 0$, we obtain $\lambda_{2,k}/\tr(A_k)\to 0$, $\lambda_{1,k}/\tr(A_k)\to 1$, and $\sin^2\alpha_k\to 0$. In the diagonalizing eigenbasis $(e'_{1,k},e'_{2,k})$, combining Step~3.3 ($|V_{k,a}-W_{k,a}|=o(\int\zeta_k\,d\sigma)$), Step~3.1(c) (removing the $\ac+\jump$ part from $V_{k,a}$), and Step~3.4, we have
\begin{equation}\label{eq:cantor-vec}
\frac{\int_{B_{r_k}(x_0)}\zeta_k\,d(\partial_a^c G_2)}{\int\zeta_k\,d\sigma}
=\frac{1}{w_1(x_0)}\biggl[(e'_{1,k}{}^*)_a\,\frac{\lambda_{1,k}}{\tr(A_k)}\,v'_{1,k}+(e'_{2,k}{}^*)_a\,\frac{\lambda_{2,k}}{\tr(A_k)}\,v'_{2,k}\biggr]+o(1).
\end{equation}
Since $x_0$ is a $\sigma$-Lebesgue point of $M_{G_2}=d(D^c G_2)/d\sigma$, the left-hand side of~\eqref{eq:cantor-vec} converges to the $a$-th column of $M_{G_2}(x_0)$. On the right-hand side, $\lambda_{2,k}/\tr(A_k)\to 0$ and $v'_{1,k}=\pm f_a+o(1)\in\Span(G_1(x_0),G_2(x_0))$, so $\im(M_{G_2}(x_0))\subset\Span(G_1(x_0),G_2(x_0))$. Meanwhile $\alpha_k-\beta_k\to 0\pmod{2\pi}$ and $\sin^2\alpha_k\to 0$ give $u'_{2,k}=\pm e_\axis+o(1)$ and $v'_{2,k}=\pm e_\axis+o(1)$ with the same sign $\pm$, so $L(d\varphi_1(x_0)^{-1}(e_\axis))=d\varphi_2(y_0)^{-1}(e_\axis)$ for every blow-up linear isometry $L$ along a doubling sequence $r_k\to 0^+$. The symmetric argument applies to $D^c G_1$. This proves (3).
\end{proof}
\section{Elimination of disjoint Gauss images and proof of Theorem~\ref{thm:main1}}\label{sec:uniqueness}

\subsection{Cylinder structure on \texorpdfstring{$\Omega_\bad$}{Omega\_bad}}\label{sec:uniq-cyl}
The equality conditions of Lemma~\ref{lem:mu-parts} constrain the geometry of both surfaces wherever their Gauss images fail to meet.

\begin{lemma}\label{lem:cylinder}
The set $\Omega_\bad:=\{x\in\widetilde S:G_1(x)\cap G_2(x)=\emptyset\}$ is open in $\widetilde S$. On every connected component $U$ of $\Omega_\bad$:
\begin{enumerate}[label=(\arabic*)]
\item the boost axis $e_\axis:=(G_1\times_{2,1} G_2)/\sqrt{\langle G_1,G_2\rangle^2-1}$ is constant, equal to some $u_0\in\dS^2$;
\item both $\varphi_1(U)$ and $\varphi_2(U)$ are flat cylinders ruled by straight segments parallel to $u_0$. In intrinsic Euclidean cylinder coordinates $(t,s)$ for $\varphi_1$ on any open rectangle $R_0=(t_1,t_2)\times(-\eps,\eps)\subset U$ (with $\varphi_1(t,s)=\gamma_1(t)+su_0$ and $\gamma_1$ unit-speed spacelike convex in $u_0^\perp=\R^{1,1}$), the set-valued Gauss images $G_1(t,s)=G_1(t,0)\subset u_0^\perp\cap\Hy^2$ and $G_2(t,s)=G_2(t,0)\subset u_0^\perp\cap\Hy^2$ are independent of $s$ along every maximal segment $\gamma_1(t)+(s_-(t),\eps)u_0\subset\varphi_1(U)$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $x_0\in\Omega_\bad$, the compact convex sets $G_1(x_0)$ and $G_2(x_0)$ in $\Hy^2$ are disjoint, so their hyperbolic distance is $3\delta_0:=d_{\Hy^2}(G_1(x_0),G_2(x_0))>0$. By upper semicontinuity of $G_1,G_2$, we have $d_{\Hy^2}(G_1(x),G_2(x))\ge\delta_0>0$ on a neighborhood of $x_0$, so $\Omega_\bad$ is open.

For (1), on any compact ball $B\Subset\Omega_\bad$ we have $-\langle G_1,G_2\rangle\ge\cosh\delta_B>1$, so $F(n_1,n_2):=(n_1\times_{2,1} n_2)/\sqrt{\langle n_1,n_2\rangle^2-1}$ is smooth on the image of $(G_1,G_2)|_B$ and hence $e_\axis=F(G_1,G_2)\in\BV_{\mathrm{loc}}(\Omega_\bad,\dS^2)\cap L^\infty$. Along any variations $\delta n_1,\delta n_2\in\Span(n_1,n_2)$, we have $\delta(n_1\times_{2,1} n_2)\in\R\cdot(n_1\times_{2,1} n_2)$, so $dF(\delta n_1,\delta n_2)=0$. By Vol'pert's chain rule and Lemma~\ref{lem:mu-parts}(1),(3), both $D^\ac e_\axis=0$ and $D^c e_\axis=0$ on $B$. At $\Haus^1_d$-a.e. $x\in J\cap B$, Lemma~\ref{lem:mu-parts}(2) gives $t_1=t_2=:t_J$, so all four normals $n_1^\pm,n_2^\pm$ lie on the oriented geodesic $\gamma_J:=t_J^\perp\cap\Hy^2$. Since $G_i(x)$ is geodesically convex and contains the closed geodesic segment $[n_i^-,n_i^+]$ on $\gamma_J$, disjointness $G_1(x)\cap G_2(x)=\emptyset$ implies that $[n_1^-,n_1^+]$ and $[n_2^-,n_2^+]$ are disjoint intervals on $\gamma_J$. Thus $n_1^+\times_{2,1} n_2^+$ and $n_1^-\times_{2,1} n_2^-$ share the same strict sign $\pm t_J$, so $e_\axis^+=e_\axis^-$ and $D^j e_\axis=0$. Therefore $De_\axis=0$ on $\Omega_\bad$. On any connected open $U'\Subset U$, the mollification $e_\axis*\eta_\eps$ satisfies $\nabla(e_\axis*\eta_\eps)=(De_\axis)*\eta_\eps=0$ and is therefore constant; as $\eps\to 0$, it follows that $e_\axis=u_0\in\dS^2$ a.e. on $U$.

For (2), apply a fixed Lorentz transformation in $\SO_0(2,1)$ sending $u_0\mapsto(0,0,1)$. Since $G_1(x)\in(0,0,1)^\perp\cap\Hy^2$ for $\Leb^2$-a.e. $x\in U$, in the coordinates $(x_1,x_2)$ of $\widetilde S_1$ given by horizontal projection we have $\partial_2 f_1(x_1,x_2)=0$ for $\Leb^2$-a.e. $(x_1,x_2)\in U_D:=\pi_1(\varphi_1(U))$. Since $f_1$ is locally Lipschitz, Fubini's theorem implies that $x_2\mapsto f_1(x_1,x_2)$ is constant on every vertical segment inside $U_D$, so $f_1(x_1,x_2)=g_1(x_1)$ locally. Introducing intrinsic arc-length $t(x_1):=\int\sqrt{1-g_1'(u)^2}\,du$ (strictly increasing and bi-Lipschitz) and $s:=x_2$, we obtain $\varphi_1(t,s)=\gamma_1(t)+su_0$ with flat Euclidean metric $\tilde d^2=dt^2+ds^2$ on $U$. At every $(t,s)$ along a vertical segment in $U_D$, the supporting planes of $f_1$ depend only on $x_1(t)$ because $f_1(x_1,\cdot)$ is locally constant in $x_2$, so the set-valued Gauss image satisfies $G_1(t,s)=G_1(t,0)\subset u_0^\perp\cap\Hy^2$ independently of $s$. The same holds at crease values of $t$.

The same argument shows that $\varphi_2(U)$ is a flat cylinder ruled by $u_0$. Let $V_1:=d\varphi_1^{-1}(u_0)$ and $V_2:=d\varphi_2^{-1}(u_0)$ be the two unit ruling vector fields on the connected locally Euclidean open set $(U,\tilde d)$. Both $V_1$ and $V_2$ are parallel on $(U,\tilde d)$, so the oriented angle $\theta$ between $V_1$ and $V_2$ is constant on $U$. If $\theta\in\{0,\pi\}$, then $V_2=\pm V_1$ on $U$, so every $\varphi_1$-ruling $s\mapsto\gamma_1(t)+su_0$ maps under $\varphi_2\circ\varphi_1^{-1}$ to a $u_0$-ruling of $\varphi_2$, and hence $G_2(t,s)=G_2(t,0)\subset u_0^\perp\cap\Hy^2$ is constant in $s$. If instead $\theta\notin\{0,\pi\}$, work on any small connected coordinate neighborhood $U_0\subset U$ with horizontal projections $D_0:=\pi_1(\varphi_1(U_0))$ and $E_0:=\psi(D_0)$ on which $f_1(x_1,x_2)=g_1(x_1)$ and $f_2(y_1,y_2)=g_2(y_1)$, and let $\chi_1(x_1,x_2)=(t_1(x_1),x_2)$ and $\chi_2(y_1,y_2)=(t_2(y_1),y_2)$ be the corresponding intrinsic Euclidean cylinder coordinates for $\varphi_1$ and $\varphi_2$. Since both $\chi_1$ and $\chi_2$ send the respective ruling fields $V_1$ and $V_2$ to $e_2=(0,1)$, the transition map $\Psi_{\mathrm{intr}}:=\chi_2\circ\psi\circ\chi_1^{-1}$ is an orientation-preserving local Euclidean isometry with constant rotational part $R_\theta\neq\pm I$, so $R_\theta(e_2)\neq\pm e_2$. At every $x_0\in D_0\setminus(N_1\cup\psi^{-1}(N_2))$ (which has full $\Leb^2$- and $|D^c G_i|$-measure), $g_1'$ is continuous at $x_{0,1}$ and $g_2'$ is continuous at $y_{0,1}$~\cite[Theorem~25.5]{Roc70}, where $y_0:=\psi(x_0)$. By the Fundamental Theorem of Calculus, $\chi_1$ is differentiable at $x_0$ with $d\chi_1(x_0)=\mathrm{diag}(w_1(x_0),1)$ and $\chi_2$ is differentiable at $y_0$ with $d\chi_2(y_0)=\mathrm{diag}(w_2(y_0),1)$. Hence $\psi=\chi_2^{-1}\circ\Psi_{\mathrm{intr}}\circ\chi_1$ is differentiable at $x_0$ with unique blow-up linear isometry $L=d\psi(x_0)=d\chi_2(y_0)^{-1}\circ R_\theta\circ d\chi_1(x_0)$, and $L(d\varphi_1(x_0)^{-1}(u_0))=d\varphi_2(y_0)^{-1}(u_0)$ is equivalent to $R_\theta(e_2)=e_2$, i.e., $\theta=0$. By Lemma~\ref{lem:mu-parts}(1),(3), this implies $D^\ac G_i=0$ and $D^c G_i=0$ on $U_0$. Likewise, any crease of $\varphi_1(U_0)$ is a segment parallel to $V_1$; since $\theta\notin\{0,\pi\}$, it meets the at most countably many $V_2$-creases comprising $N_2\cap E_0$ in at most countably many points. Thus, at $\Haus^1_d$-a.e. $x\in J_1\cap U_0$, the map $\varphi_2$ is differentiable at $x$ and Lemma~\ref{lem:mu-parts}(2) gives $\pm u_0=t_1=t_2=\pm d\varphi_2(V_1)$ with the same sign, hence $d\varphi_2(V_1)=u_0=d\varphi_2(V_2)$ and $V_1=V_2$, contradicting $\theta\notin\{0,\pi\}$. Symmetrically $J_2\cap U_0=\emptyset$, so $D^j G_i=0$ on $U_0$. Since such neighborhoods cover $U$, it follows that $DG_1=0$ and $DG_2=0$ on $U$. Thus $G_1$ and $G_2$ are constant singletons on $U$ and remain independent of $s$.
\end{proof}

\subsection{Elimination of disjoint Gauss images}\label{sec:uniq-elim}

\begin{lemma}\label{lem:omega-bad}
We have $\Omega_\bad=\emptyset$; that is, $G_1(x)\cap G_2(x)\neq\emptyset$ for every $x\in\widetilde S$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $\Omega_\bad$ has a non-empty connected component $U$ with constant boost axis $u_0\in\dS^2$, normalized to $u_0=(0,0,1)$. Since $G_1(\widetilde S)=\Hy^2\not\subset u_0^\perp\cap\Hy^2$, we have $U\neq\widetilde S$. Choose a coordinate rectangle $R_0=(t_1,t_2)\times(-\eps,\eps)\subset U$ with $\varphi_1(t,s)=\gamma_1(t)+su_0$.

\emph{Step 1: Finite exit of every ruling.}
The future null vector $N:=(1,0,-1)\in\partial I^+(0)$ (corresponding to $(0,-1)\in\partial B^2$) satisfies $\langle u_0,N\rangle=-1<0$. Since $\widetilde\Omega^+(\rho,\tau_1)$ lies in the future of every supporting null plane $\{\langle x,N\rangle\le r_{\rho,\tau_1}(N)\}$~\cite[Proposition~3.7]{BF17} and~\cite[Lemma~2.4]{FP25}, for any $p\in\widetilde S_1$ we have $\langle p+su_0,N\rangle=\langle p,N\rangle-s\to+\infty$ as $s\to-\infty$. Hence
\[
s_-(t):=\inf\{s<0:\gamma_1(t)+[s,0]u_0\subset\varphi_1(U)\}\in(-\infty,0)
\]
is finite for every $t\in(t_1,t_2)$.

\emph{Step 2: The exit set $E_-$.}
In horizontal coordinates $U_D:=\pi_1(\varphi_1(U))$ (open in $\R^2$), the equation $\partial_2 f_1=0$ a.e. on $U_D$ implies $f_1(x_1,\sigma)=g_1(x_1)$ on every vertical segment $\{x_1\}\times[s,0]\subset U_D$ meeting $\pi_1(\varphi_1(R_0))$. For any $a<0$, the set $\{t\in(t_1,t_2):s_-(t)<a\}=\{t\in(t_1,t_2):\{x_1(t)\}\times[a,0]\subset U_D\}$ is open by openness of $U_D$ and compactness of $[a,0]$. Thus $s_-$ is upper semicontinuous and Borel measurable. Since $\widetilde S_1$ is closed, $\lim_{s\downarrow s_-(t)}\varphi_1(t,s)=\gamma_1(t)+s_-(t)u_0\in\widetilde S_1$ defines an injective Borel map $p\colon(t_1,t_2)\to\partial U\subset\widetilde S\setminus\Omega_\bad$, $p(t):=\varphi_1^{-1}(\gamma_1(t)+s_-(t)u_0)$. By the Lusin--Suslin theorem, $E_-:=p((t_1,t_2))$ is a Borel subset of $\widetilde S$. For each $t\in(t_1,t_2)$, pick $n_1(t)\in G_1(t,0)\subset u_0^\perp\cap\Hy^2$ and $n_2(t)\in G_2(t,0)\subset u_0^\perp\cap\Hy^2$; since $(t,0)\in\Omega_\bad$, we have $n_1(t)\neq n_2(t)$. By Lemma~\ref{lem:cylinder}(2) and upper semicontinuity of $G_1,G_2$ as $s\downarrow s_-(t)$, we have $n_1(t)\in G_1(p(t))$ and $n_2(t)\in G_2(p(t))$. Since $p(t)\notin\Omega_\bad$, there exists $n_*\in G_1(p(t))\cap G_2(p(t))$; then either $n_*\neq n_1(t)$, in which case $p(t)\in N_1$, or $n_*\neq n_2(t)$, in which case $p(t)\in N_2$. This shows $E_-\subset N_1\cup N_2$.

\emph{Step 3: $N_f=S_{\nabla f}$ for convex $f\colon D\to\R$.}
If $x\notin N_f$, then $\nabla f$ is continuous at $x$~\cite[Theorem~25.5]{Roc70}, so $x\notin S_{\nabla f}$~\cite[Definition~3.63]{AFP00}. Conversely, if $x\notin S_{\nabla f}$, then $\nabla f$ has an approximate limit $p_0\in\R^2$ at $x$, i.e.\ $r^{-2}\int_{B_r(x)}|\nabla f(y)-p_0|\,dy\to 0$. For the uniformly Lipschitz convex functions $g_r(v):=(f(x+rv)-f(x)-rp_0\cdot v)/r$ ($g_r(0)=0$), Poincar\'e's inequality gives $\int_{B_1}|g_r-\bar g_r|\,dv\le C\int_{B_1}|\nabla g_r|\,dv\to 0$; by uniform Lipschitzness and $g_r(0)=0$, $g_r\to 0$ uniformly on $\overline B_{1/2}(0)$, so $f$ is differentiable at $x$ ($x\notin N_f$). Thus $N_f=S_{\nabla f}$. By the Federer--Vol'pert theorem~\cite[Theorem~3.78]{AFP00}, $\Haus^1(S_{\nabla f}\setminus J_{\nabla f})=0$, so by bi-Lipschitz invariance of $\Haus^1$-null sets, $\Haus^1_d((N_1\cup N_2)\setminus(J_1\cup J_2))=0$.

\emph{Step 4: Subdifferential at jump points.}
For any $y_0\in J_{\nabla f}$ rotated so $\nu_J=(1,0)$, the rescalings $(f(y_0+rv)-f(y_0))/r$ converge uniformly on $\overline B_1(0)$ to the piecewise-linear support function $h_0(v)=q^+\cdot v$ ($v_1\ge 0$), $q^-\cdot v$ ($v_1\le 0$) with $q_2^+=q_2^-$, so $\partial f(y_0)=\partial h_0(0)=[q^-,q^+]$. Consequently, at every $x_0\in J_1\cup J_2$ outside the $\Haus^1_d$-null set $(N_1\setminus J_1)\cup(N_2\setminus J_2)$, every $n\in G_i(x_0)$ is orthogonal to $t_i=d^J\varphi_i(T_J)$ for $i=1,2$.

\emph{Step 5: Contradiction from Federer's Area Formula.}
Let $\xi(x):=(\varphi_1(x))_1$ be the locally Lipschitz $x_1$-coordinate function on $(\widetilde S,\tilde d)$. Since $\gamma_1(t)=(g_1(x_1(t)),x_1(t),0)$ has strictly increasing bi-Lipschitz $x_1(t)$ and $s_-(t)\in(-\infty,0)$ is finite and Borel for all $t\in(t_1,t_2)$, there exists $M<\infty$ such that $I_M:=\{t\in(t_1,t_2):s_-(t)>-M\}$ satisfies $\Leb^1(x_1(I_M))>0$. By the Lusin--Suslin theorem, $E_{-,M}:=p(I_M)\subset E_-$ is a Borel subset of $\widetilde S$; since $\varphi_1(E_{-,M})$ lies in the bounded set $\gamma_1([t_1,t_2])+[-M,0]u_0$, the set $E_{-,M}$ is precompact in $\widetilde S$. Fix a compact ball $B\subset(\widetilde S,\tilde d)$ containing $\overline{E_{-,M}}$; by uniform strict spacelikeness on $\pi_1(\varphi_1(B))$ (from~\cite[Lemma~2.3]{FP25}), $\xi|_B$ is globally Lipschitz with respect to $\tilde d$. Since $\Haus^1_d(E_{-,M}\setminus(J_1\cup J_2))=0$, the Borel subset $\Gamma_0:=E_{-,M}\cap(J_1\cup J_2)\subset B$ of the countably $1$-rectifiable set $J_1\cup J_2$ satisfies $\Leb^1(\xi(\Gamma_0))=\Leb^1(\xi(E_{-,M}))=\Leb^1(x_1(I_M))>0$. By Federer's Area Formula~\cite[Theorem~2.91]{AFP00} applied to $\xi|_B$,
\[
0<\Leb^1(\xi(\Gamma_0))\le\int_{\Gamma_0}|d^{\Gamma_0}\xi(T_{\Gamma_0})|\,d\Haus^1_d,
\]
so $\Gamma_0^+:=\{x\in\Gamma_0:d^{\Gamma_0}\xi(T_{\Gamma_0})\neq 0\}$ has $\Haus^1_d(\Gamma_0^+)>0$. Pick $x_0=p(t_0)\in\Gamma_0^+$ where Lemma~\ref{lem:mu-parts}(2) and Step~4 hold. Then $t_1=t_2$, and $w:=\Pi_{u_0^\perp}(t_1)=\Pi_{u_0^\perp}(t_2)$ has $x_1$-component $w_1=(t_1)_1=d^{\Gamma_0}\xi(T_{\Gamma_0})\neq 0$, so $w\neq 0$. Since $n_i(t_0)\in G_i(x_0)$ and $n_i(t_0)\in u_0^\perp$, Step~4 gives $\langle w,n_i(t_0)\rangle=\langle t_i-\langle t_i,u_0\rangle u_0,n_i(t_0)\rangle=\langle t_i,n_i(t_0)\rangle=0$ for both $i=1,2$. In the $(1+1)$-plane $u_0^\perp=\R^{1,1}$, the orthogonal complement of a nonzero vector $w$ contains at most one future unit timelike vector, so $n_1(t_0)=n_2(t_0)$, contradicting $n_1(t_0)\neq n_2(t_0)$. Thus $\Omega_\bad=\emptyset$.
\end{proof}

\subsection{Equality of multi-valued Gauss maps}\label{sec:uniq-gauss}

\begin{lemma}\label{lem:gauss-eq}
We have $G_1(x)=G_2(x)$ for every $x\in\widetilde S$.
\end{lemma}

\begin{proof}
On the full-$\Leb^2$-measure set $D_0:=\widetilde S\setminus(N_1\cup N_2)$, both $G_1(x)$ and $G_2(x)$ are singletons, so Lemma~\ref{lem:omega-bad} implies $G_1(x)=G_2(x)$ for all $x\in D_0$. Since the Klein map $B^2\to\Hy^2$ is a homeomorphism carrying Euclidean segments to hyperbolic geodesics, it suffices to prove for any convex $f\colon D\to\R$ on an open set $D\subset\R^2$, any $x_0\in D$, and any full-$\Leb^2$-measure subset $D_0\subset D\setminus N_f$ that
\[
\partial f(x_0)=K:=\cl\conv(E_0), \qquad E_0:=\Bigl\{\lim_{k\to\infty}\nabla f(x_k):x_k\in D_0,\ x_k\to x_0\Bigr\}.
\]
By upper semicontinuity of $\partial f$, we have $E_0\subset\partial f(x_0)$, hence $K\subset\partial f(x_0)$. Suppose for contradiction that $\partial f(x_0)\not\subset K$. By Hahn--Banach separation, there exist $v\in S^1$ and $\eps>0$ with $h_{\partial f(x_0)}(v):=\max_{p\in\partial f(x_0)}(p\cdot v)\ge\max_{q\in K}(q\cdot v)+3\eps$. Since $\lim_{t\downarrow 0}(f(x_0+tv)-f(x_0))/t=h_{\partial f(x_0)}(v)$ and $\partial f$ is locally bounded, choose $t_0>0$ small enough that $(f(x_0+\frac{t_0}{2}v)-f(x_0))/(t_0/2)\ge h_{\partial f(x_0)}(v)-\eps/2$ and $\nabla f(y)\cdot v\le\max_{q\in K}(q\cdot v)+\eps$ for every $y\in D_0\cap B_{t_0}(x_0)$. By Fubini's theorem ($\Leb^2(D\setminus D_0)=0$), for $\Leb^2$-a.e. $u\in B_{t_0/4}(0)$ we have $x_0+u+sv\in D_0$ for $\Leb^1$-a.e. $s\in[0,t_0/2]$, so integration along $[0,t_0/2]$ gives
\[
\frac{f(x_0+u+\frac{t_0}{2}v)-f(x_0+u)}{t_0/2}=\frac{2}{t_0}\int_0^{t_0/2}\nabla f(x_0+u+sv)\cdot v\,ds\le\max_{q\in K}(q\cdot v)+\eps.
\]
Letting $u\to 0$ by continuity of $f$, we obtain $h_{\partial f(x_0)}(v)-\eps/2\le\max_{q\in K}(q\cdot v)+\eps$, contradicting $h_{\partial f(x_0)}(v)\ge\max_{q\in K}(q\cdot v)+3\eps$. Thus $G_1(x)=G_2(x)$ for every $x\in\widetilde S$.
\end{proof}

\subsection{Translation rigidity}\label{sec:uniq-slice}

\begin{lemma}\label{lem:chord}
Let $\widetilde S=\partial\widetilde C\subset\widetilde\Omega^+(\rho,\tau)$ be a future-convex spacelike Cauchy surface.
\begin{enumerate}[label=(\arabic*)]
\item If $o=(0,0,0)\in\widetilde S$ has horizontal supporting plane $\Pi_0=\{x_0=0\}$ ($\widetilde S=\graph(f)$), then along the unique intrinsic $\tilde d$-geodesic $\sigma\colon[0,L]\to\widetilde S$ from $o$ to any $q\in\widetilde S$, both $s\mapsto(\sigma(s))_0=f(\sigma_h(s))$ and $s\mapsto\|\sigma_h(s)\|$ are non-decreasing.
\item For any $p,q\in\widetilde S$ with supporting normals $n_p\in G_S(p)$ and $n_q\in G_S(q)$ at hyperbolic distance $\delta:=d_{\Hy^2}(n_p,n_q)$,
\begin{equation}\label{eq:chord-bound}
(1-\tanh\delta)\|q-p\|_{2,1}\le\tilde d\bigl(\varphi^{-1}(p),\varphi^{-1}(q)\bigr)\le\|q-p\|_{2,1}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), choose nested finite $(1/m)$-nets $V_1\subset V_2\subset\dots$ in $S=\widetilde S/\Gamma$ containing the projection of $o$ ($o\in\widetilde V_1\subset\widetilde V_m$), and set $\widetilde S_m:=\partial\widetilde C_m$ where $\widetilde C_m:=\conv(\widetilde V_m)$~\cite[Lemma~2.7]{FP25}. By nesting, $\widetilde C_1\subset\widetilde C_m\subset\widetilde C$, so the $\rho_\tau$-invariant convex polyhedral Cauchy surfaces $\widetilde S_m$ satisfy $\widetilde L_\alpha\le\widetilde S\le\widetilde S_m\le\widetilde S_1\le\widetilde L_{\beta'}$, where $\alpha:=\inf_S\ct>0$ and $\beta':=\sup_{\widetilde S_1}\ct<\infty$~\cite[Lemma~2.2]{FP25}. For every $m$, we have $o\in\widetilde S_m$, $\Pi_0$ supports $\widetilde C_m$ at $o$, $f\le f_m$, and $f_m\to f$ uniformly on compact subsets of $\R^2$, with uniform strict spacelikeness $\|\partial f_m\|\le 1-\eps_R<1$ on every ball $B_R(0)$ by the argument of Proposition~\ref{prop:compact}, Step~3.

Set $q_m:=(f_m(q_h),q_h)\to q$, and let $\sigma_m\colon[0,1]\to\widetilde S_m$, $\sigma_m(t)=(f_m(\sigma_{h,m}(t)),\sigma_{h,m}(t))$, be the constant-speed $d_{f_m}$-geodesic from $o$ to $q_m$. By~\cite[Lemmas~3.15--3.17]{FP25} applied to the polyhedron $\widetilde S_m$, both $t\mapsto f_m(\sigma_{h,m}(t))$ and $t\mapsto\|\sigma_{h,m}(t)\|$ are non-decreasing on $[0,1]$. In particular, $\sigma_{h,m}([0,1])\subset\overline B_{\|q_h\|}(0)$, so uniform strict spacelikeness on $\overline B_{\|q_h\|}(0)$ and Arzel\`a--Ascoli give a subsequence with $\sigma_{h,m}\to\sigma_{h,\infty}$ uniformly on $[0,1]$, hence $\sigma_m(t)\to\gamma_\infty(t):=(f(\sigma_{h,\infty}(t)),\sigma_{h,\infty}(t))$ uniformly from $o$ to $q$.

For the upper bound, take any $\eps>0$ and a Lipschitz curve $c\colon[0,1]\to\R^2$ from $0$ to $q_h$ with $L_f(c)\le d_f(o,q)+\eps$. By monotonicity of one-dimensional convex difference quotients along $c$, $(f_m\circ c)'(t)\to(f\circ c)'(t)$ a.e., so dominated convergence implies $L_{f_m}(c)\to L_f(c)$. Since $L_{f_m}(\sigma_m)=d_{f_m}(o,q_m)\le L_{f_m}(c)$, we obtain $\limsup_m L_{f_m}(\sigma_m)\le d_f(o,q)$.

For the lower bound, pass to a further subsequence achieving $\liminf_m L_{f_m}(\sigma_m)$ along which the geodesic arc-length Radon measures $\nu_m([a,b]):=L_{f_m}(\sigma_{h,m}|_{[a,b]})=d_{f_m}(\sigma_m(a),\sigma_m(b))$ on $[0,1]$ converge weakly-* to a finite Radon measure $\nu$ with $\nu([0,1])=\liminf_m L_{f_m}(\sigma_m)$. Let $t_0\in(0,1)$ be any point (of full $\Leb^1$-measure) where $\gamma_\infty$ is differentiable, $\nu(\{t_0\})=0$, and $(d\nu/d\Leb^1)(t_0)=\lim_{s_0\downarrow 0}\nu([t_0,t_0+s_0])/s_0<\infty$. Pick supporting normals $n_m\in G_{\widetilde S_m}(\sigma_m(t_0))$; passing to a subsequence depending only on $t_0$, we have $n_m\to n_*\in G_S(\gamma_\infty(t_0))$, and boosts $B_m\in\SO_0(2,1)$ sending $n_m\mapsto(1,0,0)$ converge to $B_*\in\SO_0(2,1)$ sending $n_*\mapsto(1,0,0)$. Applying~\cite[Lemma~3.17]{FP25} to the polyhedron $\widetilde S_m$ in $B_m$-boosted coordinates centered at $\sigma_m(t_0)$, the boosted height $z_m(u):=(B_m(\sigma_m-\sigma_m(t_0)))_0$ is non-decreasing along $\sigma_m|_{[t_0,t_0+s_0]}$, so $0\le z_m'(u)<1$ a.e. in boosted horizontal arc-length $u\in[0,\ell_m]$ with $\ell_m\ge\|(B_m(\sigma_m(t_0+s_0)-\sigma_m(t_0)))_h\|$. Since $\sqrt{1-t^2}\ge 1-t$ on $[0,1]$, we have
\begin{align*}
\nu_m([t_0,t_0+s_0]) &= \int_0^{\ell_m}\sqrt{1-z_m'(u)^2}\,du\ge\ell_m-(B_m(\sigma_m(t_0+s_0)-\sigma_m(t_0)))_0 \\
&\ge \|(B_m(\sigma_m(t_0+s_0)-\sigma_m(t_0)))_h\|-(B_m(\sigma_m(t_0+s_0)-\sigma_m(t_0)))_0.
\end{align*}
For every co-countable $s_0>0$ with $\nu(\{t_0+s_0\})=0$, letting $m\to\infty$ shows that
\[
\nu([t_0,t_0+s_0])\ge\|(B_*(\gamma_\infty(t_0+s_0)-\gamma_\infty(t_0)))_h\|-(B_*(\gamma_\infty(t_0+s_0)-\gamma_\infty(t_0)))_0.
\]
Division by $s_0$ and passage to the limit $s_0\downarrow 0$ yield $(d\nu/d\Leb^1)(t_0)\ge\|(B_*\gamma_\infty'(t_0))_h\|-(B_*\gamma_\infty'(t_0))_0$. Write $n_*=w_*^{-1}(1,p_*)$ with $p_*\in\partial f(\sigma_{h,\infty}(t_0))$. By convexity of $f$ along $\sigma_{h,\infty}$, $(f\circ\sigma_{h,\infty})'(t_0)=p_*\cdot\sigma_{h,\infty}'(t_0)$, so $(B_*\gamma_\infty'(t_0))_0=-\langle\gamma_\infty'(t_0),n_*\rangle_{2,1}=0$ and $\|(B_*\gamma_\infty'(t_0))_h\|=\|B_*\gamma_\infty'(t_0)\|_{2,1}=\|\gamma_\infty'(t_0)\|_{2,1}$. Integration over $[0,1]$ then implies
\[
d_f(o,q)\le L_f(\sigma_{h,\infty})=\int_0^1\|\gamma_\infty'(t)\|_{2,1}\,dt\le\int_0^1\frac{d\nu}{d\Leb^1}(t)\,dt\le\nu([0,1])=\liminf_{m\to\infty} L_{f_m}(\sigma_m).
\]
Hence $L_f(\sigma_{h,\infty})=d_f(o,q)$. Since $(\widetilde S,\tilde d)$ is $\CAT(0)$, the geodesic from $o$ to $q$ is unique, so $\gamma_\infty$ reparametrizes $\sigma$, and monotonicity of $f\circ\sigma_h$ and $\|\sigma_h\|$ passes to $\sigma$.

For (2), normalize by an ambient Lorentzian isometry so $p=o$ and $n_p=(1,0,0)$. Along the vertical slice curve $c(t):=(f(tq_h),tq_h)$ ($t\in[0,1]$) on $\widetilde S$ from $o$ to $q$, Jensen's inequality for the concave function $u\mapsto\sqrt{\|q_h\|^2-u^2}$ gives
\begin{align*}
\tilde d\bigl(\varphi^{-1}(p),\varphi^{-1}(q)\bigr) &\le L_f(c)=\int_0^1\sqrt{\|q_h\|^2-\Bigl(\frac{d}{dt}f(tq_h)\Bigr)^2}\,dt \\
&\le \sqrt{\|q_h\|^2-(f(q_h)-f(0))^2}=\sqrt{\|q_h\|^2-q_0^2}=\|q-p\|_{2,1}.
\end{align*}
For the lower bound, write $n_q=(\cosh\delta,\sinh\delta\cdot e)$ with $e\in S^1$. Since $o\in\widetilde C$ lies in the future of the supporting plane at $q$, we have $\langle o-q,n_q\rangle\le 0$, so $q_0\cosh\delta\le(q_h\cdot e)\sinh\delta\le\|q_h\|\sinh\delta$, hence $0\le q_0\le\|q_h\|\tanh\delta$. Parametrize the horizontal projection $\sigma_h$ of the $\tilde d$-geodesic $\sigma$ from $o$ to $q$ by Euclidean arc-length $u\in[0,\ell_h]$ ($\ell_h\ge\|q_h\|$) and set $z(u):=f(\sigma_h(u))$. By (1), $0\le z'(u)<1$ a.e. As in the proof of~(1),
\begin{align*}
\tilde d\bigl(\varphi^{-1}(p),\varphi^{-1}(q)\bigr)
&= \int_0^{\ell_h}\sqrt{1-z'(u)^2}\,du\ge\int_0^{\ell_h}\bigl(1-z'(u)\bigr)\,du \\
&= \ell_h-q_0\ge\|q_h\|(1-\tanh\delta)\ge(1-\tanh\delta)\|q-p\|_{2,1}. \qedhere
\end{align*}
\end{proof}

\begin{lemma}\label{lem:slicing}
There exists a constant vector $v_0\in\R^{2,1}$ such that $\varphi_1(x)=\varphi_2(x)+v_0$ for every $x\in\widetilde S$. Consequently $\widetilde S_1=\widetilde S_2+v_0$ and $\tau_1-\tau_2=\tau_{-v_0}\in B^1(\rho)$, where $\tau_{-v_0}(\gamma):=(I-\rho(\gamma))v_0$.
\end{lemma}

\begin{proof}
Let $s_1,s_2\colon\Hy^2\to\R$ be the support functions of $\widetilde S_1,\widetilde S_2$, with convex $1$-homogeneous extensions $F_i(\lambda y)=\lambda s_i(y)$ on $I^+(0)$. Fix $\Phi_i\colon\Hy^2\to\R^{2,1}$ to be a Borel selection $\Phi_i(y)\in\partial^{2,1}F_i(y)$ (for example, the unique point of minimal Euclidean norm), which agrees almost everywhere with the Minkowski gradient $\nabla^{2,1}F_i(y)=\nabla^{\Hy^2}s_i(y)-s_i(y)y$. Then $\Phi_i\in\BV_{\mathrm{loc}}(\Hy^2,\R^{2,1})$ with distributional derivative $D\Phi_i=A_i:=\nabla^2 s_i-s_i h\ge 0$~\cite[eqs.~(22)--(23)]{FP25}, taking values in $T_y\Hy^2=y^\perp$.

Let $\mathcal{D}:=\{y\in\Hy^2:\text{both }s_1\text{ and }s_2\text{ are differentiable at }y\}$, which has full $\Area_{\Hy^2}$-measure. For every $y\in\mathcal{D}$, $\Phi_i(y)=\varphi_i(x_i)$ is the unique contact point of $\widetilde S_i$ with normal $y$, so $y\in G_1(x_1)$. By Lemma~\ref{lem:gauss-eq}, $y\in G_2(x_1)$, hence $\varphi_2(x_1)\in\partial^{2,1}F_2(y)=\{\Phi_2(y)\}=\{\varphi_2(x_2)\}$ and $x_1=x_2=:x(y)$. By upper semicontinuity of $\partial^{2,1}F_i$~\cite[Theorems~24.5 and~25.5]{Roc70}, $\Phi_1$ and $\Phi_2$ are continuous at every $y\in\mathcal{D}$, and $\tilde d_1(\Phi_1(y),\Phi_1(y'))=\tilde d(x(y),x(y'))=\tilde d_2(\Phi_2(y),\Phi_2(y'))$ for all $y,y'\in\mathcal{D}$.

\emph{Step 1: Comparison of total variations.}
Let $\Omega\subset\Hy^2$ be a small chart foliated by unit-speed hyperbolic geodesics $c_\xi\colon[a,b]\to\Omega$ ($\xi\in(-r,r)$) with smooth unit tangent field $V(y):=c_\xi'(t)$, $c(t,\xi):=c_\xi(t)$, and $dA_h=J(t,\xi)\,dt\,d\xi$ ($J>0$ smooth). By the BV Slicing Theorem~\cite[Theorems~3.107 and~3.108]{AFP00}, for $\Leb^1$-a.e. $\xi\in(-r,r)$, both $\Phi_i\circ c_\xi\in\BV((a,b),\R^{2,1})$, and $D_\xi:=\{t\in(a,b):c_\xi(t)\in\mathcal{D}\}$ has full $\Leb^1$-measure in $(a,b)$ and consists of continuity points of both $\Phi_i\circ c_\xi$ (agreeing with their good representatives and hence non-atoms of $|D_t(\Phi_i\circ c_\xi)|_h$).

Fix an open subinterval $(\alpha,\beta)\subset(a,b)$ of length at most $\eta$ centered at $t_*$, set $y_*:=c_\xi(t_*)$, and apply a boost $B\in\SO_0(2,1)$ sending $y_*\mapsto(1,0,0)$, so $T_{y_*}\Hy^2=\{x_0=0\}$ with $\|\cdot\|_{h(y_*)}=\|\cdot\|_\Euc$. Take any partition $P=\{\alpha<t_0<\dots<t_N<\beta\}\subset D_\xi$ with $\mesh(P)=\max_k(t_{k+1}-t_k)\le\eps$. Writing $\Delta_k\Phi_i:=\Phi_i(c_\xi(t_{k+1}))-\Phi_i(c_\xi(t_k))$, the hyperbolic normal distance across each subinterval is $\delta_k=d_{\Hy^2}(c_\xi(t_k),c_\xi(t_{k+1}))=t_{k+1}-t_k\le\eps$ for every $k$. Applying Lemma~\ref{lem:chord}(2) (eq.~\eqref{eq:chord-bound}) to both $i=1,2$ with the identical middle term $\tilde d(x(c_\xi(t_k)),x(c_\xi(t_{k+1})))$, we obtain
\[
(1-\tanh\eps)\|\Delta_k\Phi_1\|_{2,1}\le\|\Delta_k\Phi_2\|_{2,1}\le(1-\tanh\eps)^{-1}\|\Delta_k\Phi_1\|_{2,1}.
\]
Since $c_\xi(t_k),c_\xi(t_{k+1})\in B_\eta(y_*)$, every supporting plane along $(\alpha,\beta)$ has slope at most $\tanh\eta$ relative to $y_*^\perp$, so $|(B\Delta_k\Phi_i)_0|\le\tanh(\eta)\|(B\Delta_k\Phi_i)_h\|$. For $g_i(t):=(B(\Phi_i\circ c_\xi)(t))_h\in\BV((\alpha,\beta),\R^2)$, this gives $(\cosh\eta)^{-1}\|\Delta_k g_i\|_\Euc\le\|\Delta_k\Phi_i\|_{2,1}\le\|\Delta_k g_i\|_\Euc$. Since $D_\xi$ is dense in $(\alpha,\beta)$ and consists of continuity points of $g_i$, the essential total variation $|D_t g_i|_\Euc((\alpha,\beta))$ equals $\sup_{P\subset D_\xi,\ \mesh(P)\le\eps}\sum_k\|\Delta_k g_i\|_\Euc$ for every $\eps>0$~\cite[Theorem~3.27 and Proposition~3.28]{AFP00}. Taking the supremum over partitions with $\mesh(P)\le\eps$ and letting $\eps\to 0$, we obtain
\[
(\cosh\eta)^{-1}|D_t g_1|_\Euc((\alpha,\beta))\le|D_t g_2|_\Euc((\alpha,\beta))\le(\cosh\eta)|D_t g_1|_\Euc((\alpha,\beta)).
\]
Since $D_t(\Phi_i\circ c_\xi)$ takes values in $T_{c_\xi(t)}\Hy^2$ with $d_{\Hy^2}(c_\xi(t),y_*)\le\eta$, we also have
\[
(\cosh\eta)^{-1}|D_t g_i|_\Euc((\alpha,\beta))\le|D_t(\Phi_i\circ c_\xi)|_h((\alpha,\beta))\le(\cosh\eta)|D_t g_i|_\Euc((\alpha,\beta)).
\]
For any open subinterval $(a',b')\subset(a,b)$ and any $\eta>0$, subdivide $(a',b')$ into open subintervals $(s_k,s_{k+1})$ of length at most $\eta$ with interior nodes $s_1,\dots,s_{M-1}\in D_\xi$, which are non-atoms of both $|D_t(\Phi_i\circ c_\xi)|_h$ so that all flat-face jump atoms lie in the open subintervals. We sum over $k$ and let $\eta\to 0$; then $|D_t(\Phi_1\circ c_\xi)|_h((a',b'))=|D_t(\Phi_2\circ c_\xi)|_h((a',b'))$, so $|D_t(\Phi_1\circ c_\xi)|_h=|D_t(\Phi_2\circ c_\xi)|_h$ as Borel measures on $(a,b)$ for $\Leb^1$-a.e. $\xi$.

\emph{Step 2: Positive-semidefinite square root and elliptic regularity.}
Set $\mu_A:=\tr_h(A_1)+\tr_h(A_2)$ and write $A_i=M_i\mu_A$ with symmetric positive-semidefinite $(1,1)$-tensors $M_i(y)\ge 0$ on $T_y\Hy^2$. For every $\zeta\in C^\infty_c(\Omega)$, we have $\Div_h(\zeta V)\,dA_h=\partial_t(\zeta(c_\xi(t))J(t,\xi))\,dt\,d\xi$, so the distributional directional derivative $D_V\Phi_i$ satisfies
\[
\int_\Omega\zeta\,d(D_V\Phi_i)=-\int_\Omega\Phi_i\Div_h(\zeta V)\,dA_h=\int d\xi\int\zeta(c_\xi(t))J(t,\xi)\,d(\partial_t(\Phi_i\circ c_\xi))(t),
\]
that is, $D_V\Phi_i=c_*(J\cdot\partial_t(\Phi_i\circ c))$. By~\cite[Theorems~3.107 and~3.108]{AFP00}, freezing the metric on balls of radius $\eta\to 0$ and passing to total variations yields, for every non-negative $\zeta\in C^0_c(\Omega)$,
\begin{align*}
\int_\Omega\zeta(y)\|M_1(y)V(y)\|_h\,d\mu_A(y)
&=\int d\xi\int\zeta(c_\xi(t))J(t,\xi)\,d|D_t(\Phi_1\circ c_\xi)|_h(t) \\
&=\int d\xi\int\zeta(c_\xi(t))J(t,\xi)\,d|D_t(\Phi_2\circ c_\xi)|_h(t) \\
&=\int_\Omega\zeta(y)\|M_2(y)V(y)\|_h\,d\mu_A(y).
\end{align*}
Hence $\|M_1(y)V(y)\|_h=\|M_2(y)V(y)\|_h$ for $\mu_A$-a.e. $y\in\Omega$. Choosing three geodesic foliations whose unit tangent vectors are pairwise non-collinear at every $y\in\Omega$ determines the symmetric $2\times 2$ matrix $M_i(y)^2$ from $h(M_i^2 v,v)=\|M_i v\|_h^2$, so $M_1(y)^2=M_2(y)^2$ $\mu_A$-a.e. By uniqueness of the symmetric positive-semidefinite square root, $M_1=M_2$ $\mu_A$-a.e., hence
\[
\nabla^2(s_1-s_2)-(s_1-s_2)h=A_1-A_2=0 \qquad \text{in }\mathcal{D}'(\Hy^2).
\]
Set $f:=s_1-s_2\in C^0(\Hy^2)$. Taking the $h$-trace shows $(\Delta_h-2)f=0$ in $\mathcal{D}'(\Hy^2)$; by Weyl's lemma, $f\in C^\infty(\Hy^2)$, so $\nabla^2 f-fh=0$ classically on $\Hy^2$. Its smooth $1$-homogeneous extension $F(\lambda y):=\lambda f(y)$ to the connected open cone $I^+(0)$ satisfies $\Hess_{2,1}F=0$~\cite[eq.~(23)]{FP25}, so $\nabla^{2,1}F=v_0$ is constant and $F(X)=\langle v_0,X\rangle_{2,1}$. Thus $s_1(y)-s_2(y)=\langle v_0,y\rangle_{2,1}$ for all $y\in\Hy^2$, so $\widetilde C_1=\widetilde C_2+v_0$ and $\widetilde S_1=\widetilde S_2+v_0$. By~\eqref{eq:support-equiv} applied to $s_1$ and $s_2$, we conclude that $\tau_1(\gamma)-\tau_2(\gamma)=(I-\rho(\gamma))v_0=\tau_{-v_0}(\gamma)\in B^1(\rho)$.

\emph{Step 3: $\varphi_1=\varphi_2+v_0$ on $\widetilde S$.}
Set $\psi_0:=\varphi_2^{-1}\circ(\varphi_1-v_0)\colon(\widetilde S,\tilde d)\to(\widetilde S,\tilde d)$. For every $y\in\mathcal{D}$, $\Phi_1(y)=\Phi_2(y)+v_0$ and $x_1(y)=x_2(y)=x(y)$ already give $\psi_0(x(y))=x(y)$. Every contact face $Q=\partial^{2,1}F_2(y)\subset\widetilde S_2$ ($y\in\Hy^2$) is compact: in boosted coordinates with $y=(1,0,0)$, $Q$ lies at constant height $q_0=c$ inside every supporting null half-space $\{\langle q,(1,e)\rangle\le r_{\rho,\tau_2}(1,e)\}$ ($e\in S^1$), so $\|q_h\|\le c+\max_{e\in S^1}r_{\rho,\tau_2}(1,e)<\infty$. Moreover, $\psi_0$ preserves $\varphi_2^{-1}(Q)$: if $x\in\varphi_2^{-1}(Q)$, then $y\in G_2(x)=G_1(x)$ by Lemma~\ref{lem:gauss-eq}, so $\varphi_1(x)-v_0\in\partial^{2,1}F_1(y)-v_0=\partial^{2,1}F_2(y)=Q$ and $\psi_0(x)\in\varphi_2^{-1}(Q)$.

Since $\widetilde C_2$ is the epigraph of a $1$-Lipschitz function $f_2\colon\R^2\to\R$, every supporting hyperplane has slope at most $1$ and cannot be timelike; since $\inf_{\widetilde S_2}\ct>0$, $\widetilde C_2$ also has no lightlike supporting hyperplanes~\cite[Lemma~2.3]{FP25}. Every exposed point $p$ of $\widetilde C_2$ is therefore exposed by a spacelike hyperplane with normal $y_0\in\Hy^2$, so $\partial^{2,1}F_2(y_0)=\{p\}$ is a singleton. By~\cite[Theorem~25.1]{Roc70}, $s_2$ and $s_1=s_2+\langle v_0,\cdot\rangle$ are differentiable at $y_0$, so $y_0\in\mathcal{D}$ and $\psi_0(\varphi_2^{-1}(p))=\varphi_2^{-1}(p)$. By Straszewicz's theorem~\cite[Theorem~18.6]{Roc70}, every extreme point of a compact convex flat face $Q\subset\widetilde S_2$ is an extreme point of $\widetilde C_2$, hence a limit of exposed points of $\widetilde C_2$, so $\psi_0$ fixes every extreme point of $Q$. For all $p,q\in Q$, we have $y\in G_2(\varphi_2^{-1}(p))\cap G_2(\varphi_2^{-1}(q))$, so Lemma~\ref{lem:chord}(2) with $\delta=0$ gives $\tilde d(\varphi_2^{-1}(p),\varphi_2^{-1}(q))=\|q-p\|_{2,1}=\|q-p\|_{\Euc(y^\perp)}$. Thus $\varphi_2\circ\psi_0\circ\varphi_2^{-1}|_Q$ is a Euclidean isometry of the compact convex set $Q=\cl\conv(\ext Q)$ fixing $\ext Q$, hence the identity on $Q$. Therefore $\psi_0=\id_{\widetilde S}$, that is, $\varphi_1(x)=\varphi_2(x)+v_0$ for every $x\in\widetilde S$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main1}}\label{sec:uniq-thm1}

\begin{proof}[Proof of Theorem~\ref{thm:main1}]
Existence is Corollary~\ref{cor:existence}(1). For uniqueness, let $S_1\subset\Omega^+(\rho_h,\tau_1)$ and $S_2\subset\Omega^+(\rho_h,\tau_2)$ be two future-convex spacelike Cauchy surfaces marked isometric to $(S_g,d)$ with linear holonomy $\rho_h\colon\Gamma\to\SO_0(2,1)$. By Lemmas~\ref{lem:div-W}, \ref{lem:mu-parts}, \ref{lem:cylinder}, \ref{lem:omega-bad}, \ref{lem:gauss-eq}, \ref{lem:chord}, and~\ref{lem:slicing}, there is a constant vector $v_0\in\R^{2,1}$ such that $\varphi_1(x)=\varphi_2(x)+v_0$ for all $x\in\widetilde S$ and $\tau_1-\tau_2=\tau_{-v_0}\in B^1(\rho_h)$. Thus $[\tau_1]=[\tau_2]\in H^1(\rho_h)$, and the translation $x\mapsto x+v_0$ in $\SO_0(2,1)\ltimes\R^{2,1}$ intertwines $\rho_{h,\tau_2}$ with $\rho_{h,\tau_1}$ and carries $S_2$ onto $S_1$ in the marking isotopy class. Moreover, when $\tau_1=\tau_2$, the coboundary relation $(I-\rho_h(\gamma))v_0=0$ for every $\gamma\in\Gamma$ implies $v_0=0$, because a cocompact Fuchsian group fixes no nonzero vector in $\R^{2,1}$; hence $S_1=S_2$ identically in $\Omega^+(\rho_h,\tau_1)$.
\end{proof}
\section{Proofs of Theorem~\ref{thm:main2} and Corollaries~\ref{cor:unmarked}--\ref{cor:fuchsian}}\label{sec:corollaries}

\begin{proof}[Proof of Theorem~\ref{thm:main2}]
Combining Theorem~\ref{thm:main1} (proved in Section~\ref{sec:uniq-thm1}) with Proposition~\ref{prop:reduction} proves Theorem~\ref{thm:main2}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:unmarked}]
Fix unmarked metrics $(h,d)$ (respectively $(d_+,d_-)$) on $S_g$ ($g\ge 2$). Choosing an orientation-preserving homotopy class $[f]\colon(S_g,d)\to(S_g,h)$ (respectively $(S_g,d_+)\to(S_g,d_-)$) fixes a pair of markings of the two metrics up to the simultaneous diagonal action of $\Mod^+(S_g)$. By Theorem~\ref{thm:main1} (respectively Theorem~\ref{thm:main2}), this determines a unique ambient isometry class in $\SO_0(2,1)\ltimes\R^{2,1}$ of future-complete flat GHMC spacetime $\Omega^+$ (respectively paired spacetimes $\Omega^\pm$) realizing the metric(s) by convex spacelike Cauchy surface(s) in the homotopy class $[f]$.

Fix any $h_0\in\Teich(S_g)$ and a marked realization $\varphi\colon(\widetilde S,\tilde d)\to\widetilde\Omega^+(\rho_{h_0},\tau)$ from Theorem~\ref{thm:main1}. If a self-isometry $\psi\in\Isom^\pm(S_g,d)$ is homotopic to $\id_{S_g}$, then its lift $\tilde\psi$ obtained by lifting a homotopy from $\id_{S_g}$ to $\psi$ commutes with every $\gamma\in\Gamma$, so $\varphi\circ\tilde\psi$ is another marked $\rho_{h_0,\tau}$-equivariant realization of $(\widetilde S,\tilde d)$. Lemma~\ref{lem:slicing} gives $\varphi(\tilde\psi(x))=\varphi(x)+v_0$ with $(I-\rho_{h_0}(\gamma))v_0=0$ for all $\gamma\in\Gamma$; as at the end of the proof of Theorem~\ref{thm:main1}, $v_0=0$, so $\psi=\id_{S_g}$. Thus $\Isom^\pm(S_g,d)$ injects into $\Mod^\pm(S_g)$ (and the same holds for $h$, $d_+$, and $d_-$).

Without fixing $[f]$, two orientation-preserving homotopy classes $[f],[f']\in\Mod^+(S_g)$ determine the same oriented unmarked realization (using orientation-preserving isometries) up to ambient isometry in $\SO_0(2,1)\ltimes\R^{2,1}$ preserving orientation and time orientation if and only if there exist $\phi\in\Isom^+(S_g,h)$ (respectively $\Isom^+(S_g,d_-)$) and $\psi\in\Isom^+(S_g,d)$ (respectively $\Isom^+(S_g,d_+)$) such that $[f']=[\phi\circ f\circ\psi]$. Indeed, composing the markings with $\phi$ and $\psi$ leaves the unmarked spacetime and embedded surface(s) unchanged; conversely, any ambient isometry in $\SO_0(2,1)\ltimes\R^{2,1}$ between two oriented unmarked realizations induces orientation-preserving self-isometries of the underlying metric(s) intertwining the markings. Hence oriented unmarked realizations up to $\SO_0(2,1)\ltimes\R^{2,1}$ correspond bijectively to the double-coset space
\begin{align*}
&\Isom^+(S_g,h)\backslash\Mod^+(S_g)/\Isom^+(S_g,d) \\
&\qquad\bigl(\text{respectively }\Isom^+(S_g,d_-)\backslash\Mod^+(S_g)/\Isom^+(S_g,d_+)\bigr).
\end{align*}

Now drop the orientation restrictions on the metric identifications and pass to time-orientation-preserving ambient isometries in $\OO^+(2,1)\ltimes\R^{2,1}$. Fix a reference orientation on $S_g$. Given an unmarked realization, choose arbitrary isometries $i_1$ identifying $(S_g,d)$ or $(S_g,d_+)$ and $i_2$ identifying $(S_g,h)$ or $(S_g,d_-)$, with orientation signs $(\eps_1,\eps_2)\in\{\pm 1\}^2$ relative to the future-normal orientations. Letting $c$ denote the orientation-preserving marking homotopy equivalence induced by the holonomy isomorphism, the mapping class $[f]:=[i_2^{-1}\circ c\circ i_1]\in\Mod^\pm(S_g)$ has orientation sign $\eps(f)=\eps_1\eps_2$. Varying $(i_1,i_2)$ by $\Isom^\pm$ acts by left and right multiplication on $[f]$, while any element of $\OO^+(2,1)\ltimes\R^{2,1}$ intertwines the marking homotopy equivalences and leaves $[f]$ unchanged; hence the double coset in $\Isom^\pm(S_g,h)\backslash\Mod^\pm(S_g)/\Isom^\pm(S_g,d)$ (respectively $\Isom^\pm(S_g,d_-)\backslash\Mod^\pm(S_g)/\Isom^\pm(S_g,d_+)$) is well-defined.

For surjectivity onto $[f]\in\Mod^\pm(S_g)\setminus\Mod^+(S_g)$, fix an orientation-reversing diffeomorphism $r\colon S_g\to S_g$, so $[r^{-1}\circ f]\in\Mod^+(S_g)$. Applying the oriented construction above to $(r^*h,d)$ (respectively $(d_+,r^*d_-)$) with $[r^{-1}\circ f]$, we obtain orientation-preserving isometries $i_1$ and $\tilde\imath_2$; setting $i_2:=\tilde\imath_2\circ r^{-1}$ then produces an unoriented realization with $(\eps_1,\eps_2)=(+1,-1)$ and $[i_2^{-1}\circ c\circ i_1]=[r\circ r^{-1}\circ f]=[f]$. For injectivity, suppose two unoriented realizations determine the same double coset. Adjusting $(i_1',i_2')$ by $\Isom^\pm$, we may assume both realize the same class $[f]\in\Mod^\pm(S_g)$. Since $\eps_1\eps_2=\eps(f)=\eps_1'\eps_2'$, either $(\eps_1',\eps_2')=(\eps_1,\eps_2)$ or $(\eps_1',\eps_2')=(-\eps_1,-\eps_2)$. In the second case, apply the spatial reflection $R:=\mathrm{diag}(1,1,-1)\in\OO^+(2,1)\setminus\SO_0(2,1)$ to the second realization; $R$ preserves time orientation while reversing surface orientation on both identifications simultaneously, flipping $(\eps_1',\eps_2')$ to $(\eps_1,\eps_2)$ and preserving $[f]$. Applying $R$ to both realizations if $\eps_1=-1$, we arrange $\eps_1=\eps_1'=+1$ and $\eps_2=\eps_2'=\eps(f)$. If $\eps(f)=+1$, oriented uniqueness supplies an intertwining element of $\SO_0(2,1)\ltimes\R^{2,1}$. If $\eps(f)=-1$, replacing $(i_2,i_2')$ by $(i_2\circ r,i_2'\circ r)$ produces two oriented realizations of $(r^*h,d)$ (respectively $(d_+,r^*d_-)$) with class $[r^{-1}\circ f]\in\Mod^+(S_g)$, and oriented uniqueness again gives an intertwining element of $\SO_0(2,1)\ltimes\R^{2,1}$. Composing with any reflections $R$ applied above shows equivalence under $\OO^+(2,1)\ltimes\R^{2,1}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:polyhedral}]
If $d$ is polyhedral with polyhedral realization $P_1\subset\Omega^+(\rho_h,\tau_1)$~\cite[Theorem~$\mathrm{I}'$]{FP25} and $S_2\subset\Omega^+(\rho_h,\tau_2)$ is a future-convex spacelike Cauchy surface marked isometric to $(S_g,d)$ with linear holonomy $\rho_h$, then Theorem~\ref{thm:main1} implies $\widetilde S_2=\widetilde P_1+v_0$, so $S_2$ is polyhedral and a translate of $P_1$ in $\R^{2,1}$.

When both $P_1$ and $P_2$ are polyhedral, let $\widetilde{\mathcal{C}}_1$ and $\widetilde{\mathcal{C}}_2$ be their maximal flat face cellulations in the globally $\CAT(0)$ simply connected cover $(\widetilde S,\tilde d)$. Intersecting $\widetilde{\mathcal{C}}_1$ and $\widetilde{\mathcal{C}}_2$ in $(\widetilde S,\tilde d)$ and descending to $S_g$ defines their common convex polygonal refinement $\mathcal{C}_{12}$, whose cells lift to compact geodesically convex polygons by $\CAT(0)$ convexity. Every edge $e$ of $\mathcal{C}_{12}$ is a crease of $P_1$ or $P_2$ ($\theta_1+\theta_2>0$), and the measure $\mu$ of Section~\ref{sec:bv} is purely jump ($\mu=\mu^\jump$, with vanishing absolutely continuous and Cantor parts). For each flat face $Q\in\mathcal{C}_{12}$, $\int_{\partial Q}(\omega_{12}+\omega_{21})(\nu_Q)\,d\Haus^1_d=0$; summing over $Q$ and using~\eqref{eq:mu-jump} yields
\[
\sum_{e\in E(\mathcal{C}_{12})} 2\,\ell_d(e)\,\sinh\Bigl(\frac{\theta_1+\theta_2}{2}\Bigr)\bigl(\cosh\bar\delta-\langle\bar u_\perp,\bar v_\perp\rangle_{2,1}\bigr)=0,
\]
where $\ell_d(e)$ denotes the intrinsic $d$-length of the edge $e$. Hence Lemma~\ref{lem:mu-parts}(2) gives $d\varphi_1(T_e)=d\varphi_2(T_e)$ along every edge $e$ of $\mathcal{C}_{12}$. Since every compact convex polygon $Q\in\mathcal{C}_{12}$ has at least two linearly independent boundary edges, $d\varphi_1|_Q=d\varphi_2|_Q$ on every cell $Q\in\mathcal{C}_{12}$, so $\varphi_1-\varphi_2=v_0$ is constant on connected $\widetilde S$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fuchsian}]
For existence, Proposition~\ref{prop:reduction} shows that $L_d\in C^1(\Teich(S_g))$ is proper with $dL_d=-\omega_\WP(\cdot,X_d)$, so $L_d$ attains a global minimum $h_*\in\Teich(S_g)$ where $0=dL_d(h_*)=-\omega_\WP(\cdot,X_d(h_*))$. Thus $X_d(h_*)=0$, and hence $S(h_*,d)\subset I^+(0)/\rho_{h_*}$ is a Fuchsian realization. Equivalently, applying Theorem~\ref{thm:main2} to $d_+=d_-=d$, we obtain $[\tau_*]=[-\tau_*]$ by uniqueness under antipodal time-reversal, so $[\tau_*]=0$.

For uniqueness, suppose $S_1\subset I^+(0)/\rho_{h_1}$ and $S_2\subset I^+(0)/\rho_{h_2}$ are two Fuchsian ($\tau=0$) future-convex spacelike Cauchy surfaces marked isometric to $(S_g,d)$. By Theorem~\ref{thm:main1}, $X_d(h_1)=X_d(h_2)=0$. By Proposition~\ref{prop:reduction}, $L_d\in C^1(\Teich(S_g))$ is strictly Weil--Petersson convex with $\nabla^\WP_\symp L_d=-X_d$, so its critical points $h_1$ and $h_2$ coincide: $h_1=h_2$, and after conjugation in $\SO_0(2,1)$ (which preserves $I^+(0)$) we may assume $\rho_{h_1}=\rho_{h_2}=:\rho$. Theorem~\ref{thm:main1} at $h_1=h_2$ gives $\widetilde S_1=\widetilde S_2+v_0$ with $(I-\rho(\gamma))v_0=\tau_1(\gamma)-\tau_2(\gamma)=0$ for all $\gamma\in\Gamma$. As at the end of the proof of Theorem~\ref{thm:main1}, $v_0=0$, hence $\widetilde S_1=\widetilde S_2$.
\end{proof}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{Alb94}
G.~Alberti, \emph{On the structure of singular sets of convex functions}, Calc.
  Var. Partial Differential Equations \textbf{2} (1994), 17--27.

\bibitem{AB06}
S.~B. Alexander and R.~L. Bishop, \emph{Gauss equation and injectivity radii
  for subspaces in spaces of curvature bounded above}, Geom. Dedicata
  \textbf{117} (2006), 65--84.

\bibitem{AZ67}
A.~D. Alexandrov and V.~A. Zalgaller, \emph{Intrinsic geometry of surfaces},
  Translations of Mathematical Monographs, vol.~15, Amer. Math. Soc.,
  Providence, RI, 1967.

\bibitem{AFP00}
L.~Ambrosio, N.~Fusco, and D.~Pallara, \emph{Functions of bounded variation and
  free discontinuity problems}, Oxford Mathematical Monographs, Clarendon
  Press, Oxford, 2000.

\bibitem{ABB07}
L.~Andersson, T.~Barbot, R.~Benedetti, F.~Bonsante, W.~M. Goldman, F.~Labourie,
  K.~P. Scannell, and J.-M. Schlenker, \emph{Notes on: ``{L}orentz spacetimes
  of constant curvature'' by {G}. {M}ess}, Geom. Dedicata \textbf{126} (2007),
  47--70.

\bibitem{BBZ11}
T.~Barbot, F.~B\'eguin, and A.~Zeghib, \emph{Prescribing {G}auss curvature of
  surfaces in 3-dimensional spacetimes: application to the {M}inkowski problem
  in the {M}inkowski space}, Ann. Inst. Fourier (Grenoble) \textbf{61} (2011),
  no.~2, 511--591, doi:10.5802/aif.2622; arXiv:0804.1053.

\bibitem{BF20}
T.~Barbot and F.~Fillastre, \emph{Quasi-{F}uchsian co-{M}inkowski manifolds},
  In the Tradition of {T}hurston---Geometry and Topology, Springer, Cham, 2020,
  pp.~645--703.

\bibitem{Bon05b}
F.~Bonsante, \emph{Flat spacetimes with compact hyperbolic {C}auchy surfaces},
  J. Differential Geom. \textbf{69} (2005), no.~3, 441--521,
  doi:10.4310/jdg/1122493997.

\bibitem{BF17}
F.~Bonsante and F.~Fillastre, \emph{The equivariant {M}inkowski problem in
  {M}inkowski space}, Ann. Inst. Fourier (Grenoble) \textbf{67} (2017), no.~3,
  1035--1113, doi:10.5802/aif.3105; arXiv:1405.4376.

\bibitem{BS16}
F.~Bonsante and A.~Seppi, \emph{On {C}odazzi tensors on a hyperbolic surface
  and flat {L}orentzian geometry}, Int. Math. Res. Not. IMRN (2016), no.~2,
  343--417, doi:10.1093/imrn/rnv144; arXiv:1501.04922.

\bibitem{Bus92}
P.~Buser, \emph{Geometry and spectra of compact {R}iemann surfaces}, Progress
  in Mathematics, vol. 106, Birkh\"auser, Boston, 1992.

\bibitem{FM12}
B.~Farb and D.~Margalit, \emph{A primer on mapping class groups}, Princeton
  Mathematical Series, vol.~49, Princeton University Press, Princeton, NJ,
  2012.

\bibitem{Fil11}
F.~Fillastre, \emph{Fuchsian polyhedra in {L}orentzian space-forms}, Math. Ann.
  \textbf{350} (2011), no.~2, 417--453.

\bibitem{Fil13}
\bysame, \emph{Fuchsian convex bodies: basics of {B}runn--{M}inkowski theory},
  Geom. Funct. Anal. \textbf{23} (2013), no.~1, 295--333.

\bibitem{FP25}
F.~Fillastre and R.~Prosanov, \emph{Polyhedral surfaces in flat
  {$(2+1)$}-spacetimes and balanced cellulations on hyperbolic surfaces}, J.
  Reine Angew. Math. \textbf{822} (2025), 259--316,
  doi:10.1515/crelle-2025-0010; arXiv:2312.14266v2; Zbl 1568.52011.

\bibitem{FS19}
F.~Fillastre and D.~Slutskiy, \emph{Embeddings of non-positively curved compact
  surfaces in flat {L}orentzian manifolds}, Math. Z. \textbf{291} (2019),
  no.~1--2, 149--178, doi:10.1007/s00209-018-2076-3; arXiv:1703.07253v2.

\bibitem{FV16}
F.~Fillastre and G.~Veronelli, \emph{Lorentzian area measures and the
  {C}hristoffel problem}, Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{16}
  (2016), no.~2, 383--467, doi:10.2422/2036-2145.201405\_010; arXiv:1302.6169.

\bibitem{LS00}
F.~Labourie and J.-M. Schlenker, \emph{Surfaces convexes fuchsiennes dans les
  espaces lorentziens \`a courbure constante}, Math. Ann. \textbf{316} (2000),
  no.~3, 465--483.

\bibitem{Mes07}
G.~Mess, \emph{Lorentz spacetimes of constant curvature}, Geom. Dedicata
  \textbf{126} (2007), 3--45.

\bibitem{Roc70}
R.~T. Rockafellar, \emph{Convex analysis}, Princeton Mathematical Series,
  vol.~28, Princeton University Press, Princeton, NJ, 1970.

\bibitem{Smi22}
G.~Smith, \emph{On the {W}eyl problem in {M}inkowski space}, Int. Math. Res.
  Not. IMRN (2022), no.~19, 15187--15239, doi:10.1093/imrn/rnab121;
  arXiv:2005.01137.

\bibitem{Tom26}
T.~S. Tomar, \emph{Rigidity of {F}uchsian convex surfaces in {M}inkowski and
  anti-de {S}itter 3-space for general metrics}, 2026, Version 2, Zenodo,
  doi:10.5281/zenodo.25533639; aiXiv:2612.07853.

\bibitem{TV95}
S.~Trapani and G.~Valli, \emph{One-harmonic maps on {R}iemann surfaces}, Comm.
  Anal. Geom. \textbf{3} (1995), no.~3--4, 645--681,
  doi:10.4310/cag.1995.v3.n4.a4.

\bibitem{Wol87}
S.~A. Wolpert, \emph{Geodesic length functions and the {N}ielsen problem}, J.
  Differential Geom. \textbf{25} (1987), no.~2, 275--296.

\bibitem{Zaj79}
L.~Zaj\'i\v{c}ek, \emph{On the differentiation of convex functions in finite
  and infinite dimensional spaces}, Czechoslovak Math. J. \textbf{29(104)}
  (1979), 340--348.

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}